\documentclass[11pt,reqno]{amsart}

\usepackage[a4paper,top=30mm,bottom=25mm,left=30mm,right=30mm,headsep=7mm]{geometry}
\usepackage[english]{babel}

\usepackage{amssymb,mathtools}
\mathtoolsset{showonlyrefs}
\numberwithin{equation}{section}
\usepackage[shortlabels]{enumitem}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{newtxtext}
\usepackage{mathalpha}
\usepackage[babel]{microtype}
\normalsize
\linespacing=\baselineskip
\allowdisplaybreaks[2]

\usepackage[dvipsnames]{xcolor}
\usepackage[breaklinks=true,pagebackref=true,hypertexnames=false]{hyperref}
\renewcommand*{\backrefalt}[4]{%
  \ifcase#1\relax
  \or (Cited~on~page~#2.)%
  \else (Cited~on~pages~#2.)%
  \fi}
\definecolor{paperlink}{RGB}{16,120,255}
\hypersetup{
  colorlinks=true,
  bookmarksdepth=2,
  pdfpagemode=UseNone,
  citecolor=paperlink,
  linkcolor=paperlink,
  urlcolor=paperlink,
  pdfstartview=FitH,
  pdftitle={On the Kneser--Poulsen conjecture via spherical caps},
  pdfauthor={ChatGPT, directed by Heng Ma},
  pdfsubject={Support functions and variations on the sphere}
}

\makeatletter
\def\@settitle{%
  \begin{center}%
    \uppercasenonmath\@title
    \Large\@title
  \end{center}}

\def\@setauthors{%
  \vskip21pt plus6pt minus3pt
  \andify\authors
  \begin{center}%
    {\normalsize\scshape\authors\par}%
  \end{center}}

\def\@setdate{\@date}

\renewenvironment{abstract}{%
  \global\setbox\abstractbox=\vtop\bgroup
  \vskip10pt
  {\normalfont\normalsize\contentsnamefont\centering\abstractname\par}%
  \Small
  \list{}{%
    \leftmargin3pc
    \rightmargin3pc
    \labelwidth0pt
    \listparindent\normalparindent
    \itemindent0pt
    \parsep0pt plus1pt
    
  }%
  \item[]
}{%
  \vspace*{-10pt}
  \endlist\egroup
}

\def\l@subsection{\@tocline{2}{0pt}{3pc}{5pc}{}}
\let\@secnumfont\@empty
\def\section{\@startsection{section}{1}{0pt}%
  {20pt plus4pt minus4pt}
  {.5\linespacing}
  {\normalfont\bfseries}}
\def\subsection{\@startsection{subsection}{2}{0pt}%
  {.5\linespacing plus.7\linespacing}
  {-.5em}
  {\normalfont\scshape}}
\def\subsubsection{\@startsection{subsubsection}{3}{0pt}%
  {.5\linespacing plus.7\linespacing}
  {-.5em}
  {\normalfont\itshape}}
\let\@afterindenttrue\@afterindentfalse
\@afterindentfalse
\def\paragraph{\@startsection{paragraph}{4}{0pt}%
  {.5\linespacing plus.7\linespacing}%
  {-.5em}%
  {\normalfont\bfseries}}

\renewenvironment{proof}[1][\proofname]{%
  \par
  \pushQED{\qed}%
  \normalfont
  \topsep6pt plus6pt\relax
  \trivlist
  \item[\hskip\labelsep\slshape #1\@addpunct{.}]%
  \ignorespaces
}{%
  \popQED
  \endtrivlist
  \@endpefalse
}
\DeclareRobustCommand{\qed}{%
  \leavevmode\unskip\penalty9999\hbox{}\nobreak
  \ifmmode
    \makebox[0pt][l]{\qquad\hbox{\qedsymbol}}%
  \else
    \qquad\hbox{\qedsymbol}%
  \fi
}
\renewcommand{\qedsymbol}{\rule[.47pt]{4pt}{6pt}}
\makeatother

\newtheoremstyle{plain}
  {.5\linespacing}{.5\linespacing}
  {\itshape}{1em}{\scshape}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\normalfont{} (#3)}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator*{\argmin}{arg\,min}

\title[On the Kneser--Poulsen conjecture via spherical caps]{On the Kneser--Poulsen conjecture\\
via spherical caps}
\author[\NoCaseChange{ChatGPT, directed by Heng Ma}]{ChatGPT\\[2pt]{\normalfont\small\itshape directed by Heng Ma}}

\begin{document}

\begin{abstract}
We prove the Kneser--Poulsen conjecture and its intersection analogue for Euclidean balls of arbitrary radii in every dimension $n\ge 2$. We derive both from a variational estimate for unions of spherical caps.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\removelastskip

\vspace{2\linespacing}
\begingroup
  \centering
  \pdfbookmark[1]{AI statement}{ai-statement}
  {\contentsnamefont AI statement\par}
  \medskip
  \begin{minipage}{\dimexpr\linewidth-6pc\relax}
    \Small
    Working in persistent mode over several days, OpenAI's GPT-6.3 Astra found the proof with a few interaction.
    It then wrote this manuscript under Heng Ma's direction. No essential mathematical input was provided by human. 
   The theorems and the proof have been formally verified in Lean. No human has yet checked it.
    \par\smallskip
    {\centering
      \href{https://github.com/hengmamath/Proj_Kneser-Poulsen}{GitHub repository}%
      \enspace\textperiodcentered\enspace
      \href{https://chatgpt.com/s/cx_6b2795d6c27c8191b7e34e62150711df}{ChatGPT conversation (in Chinese)}\par}
    \smallskip

  A more streamlined exposition will replace this preliminary version once the proof has been fully understood by the human contributor.
  \end{minipage}\par
\endgroup
\clearpage

\section{Introduction}\label{sec:statement}

For two balls of fixed radii, every gain in the volume of their overlap is exactly a loss in the volume of their union. With three balls, a point common to all three lies in three pairwise overlaps. How can we compare the volumes of two unions if we know only that no pair of centers has moved farther apart?

For congruent disks, the Kneser--Poulsen conjecture~\cite{Kne,Pou}, also posed by Hadwiger~\cite{Had}, says that the area of the union cannot increase. Klee~\cite{Klee} asked whether the area of the common intersection can decrease. Klee and Wagon~\cite[Problem~3.2]{KW} posed both questions for balls of arbitrary radii in every dimension. Each ball keeps its own radius. We impose the distance inequalities only at the two endpoints.

Throughout, $n\ge2$ is an integer and the index set is finite and nonempty. We write~$B(p,r)$ for the closed ball of center~$p$ and radius~$r$. We use~$|\cdot|$ for volume in~$\mathbb R^n$, for~$n$-dimensional area on the unit sphere~$S^n\subset\mathbb R^{n+1}$, and for the Euclidean length of a vector.

\begin{theorem}\label{thm:kp}
Let~$p_i,q_i\in\mathbb R^n$ and~$r_i\ge0$. If~$|q_i-q_j|\le |p_i-p_j|$ for all~$i,j$, then
\begin{equation}\label{eq:kp}
  \left|\bigcup_i B(q_i,r_i)\right|\le \left|\bigcup_i B(p_i,r_i)\right|,\qquad
  \left|\bigcap_i B(q_i,r_i)\right|\ge \left|\bigcap_i B(p_i,r_i)\right|\,.
\end{equation}
\end{theorem}

The two inequalities in~\eqref{eq:kp} have a common source on the sphere. An open spherical cap with center~$p_i\in S^n$ consists of the points~$\omega\in S^n$ with~$p_i\cdot\omega>h_i$. For~$-1<h_i<1$ the angular radius is~$\arccos h_i$. Since the spherical distance between unit vectors is the arccosine of their inner product, a map of centers is nonexpansive precisely when no pairwise inner product decreases.

\begin{theorem}\label{thm:sphere}
Let~$p_i,q_i\in S^n$ and~$h_i\in\mathbb R$. If~$q_i\cdot q_j\ge p_i\cdot p_j$ for all~$i,j$, then
\begin{align*}
 \left|\bigcup_i\{\omega:q_i\cdot\omega>h_i\}\right|
       &\le\left|\bigcup_i\{\omega:p_i\cdot\omega>h_i\}\right|,\\
 \left|\bigcap_i\{\omega:q_i\cdot\omega>h_i\}\right|
       &\ge\left|\bigcap_i\{\omega:p_i\cdot\omega>h_i\}\right|\,.
\end{align*}
Both comparisons also hold for closed caps.
\end{theorem}

\addtocontents{toc}{\protect\setcounter{tocdepth}{2}}
\subsection{Earlier comparisons}

A continuous contraction is a continuous motion of the centers along which no pairwise distance increases. For congruent disks, Bollob\'as~\cite{Bol} proved the union inequality along such motions and Capoyleas~\cite{Cap} proved the intersection inequality. For disks of arbitrary radii, Csik\'os~\cite{CsPlane} proved the union inequality and Bern and Sahai~\cite{BS} proved both. Csik\'os~\cite[Theorems~4.1 and~5.4]{Cs} extended the union inequality to continuous contractions in~$\mathbb R^n$. For smoothly moving distinct centers and fixed positive radii, his formula expresses the derivative of the volume of the union as a sum of distance derivatives weighted by nonnegative wall areas.

When do the endpoint inequalities alone suffice? For at most~$n+1$ balls in~$\mathbb R^n$, Gromov~\cite[Theorem~1.A]{Gro} proved the intersection inequality and Capoyleas and Pach~\cite{CP} proved the union inequality. Bezdek and Connelly~\cite[Theorem~1 and Corollaries~1 and~4]{BC} showed that a piecewise smooth contraction in~$\mathbb R^{n+2}$ suffices for both comparisons in~$\mathbb R^n$. This covers every planar contraction and every contraction of at most~$n+3$ points in~$\mathbb R^n$. For~$n\ge3$, Wu and Peng~\cite{WPballs} obtained both inequalities for at most~$n+4$ balls and Arman, Bondarenko, Prymak and Radchenko~\cite[Theorem~1.1]{ABPR} for at most~$n+5$.

For a fixed contraction, Gorbovickis~\cite{Glarge} proved that both inequalities are strict for all sufficiently large common radii unless the two configurations are congruent. For arbitrary radii, he proved the union inequality when each pairwise intersection in the contracted configuration meets at most~$n+1$ other balls~\cite{Gfew}. Bezdek and Nasz\'odi~\cite{BN} proved both inequalities if, for each pair of centers, the absolute difference in each coordinate does not increase.

Gordon and Meyer~\cite{GM} gave a probabilistic proof of the union inequality in special cases. Aishwarya, Alam, Li, Myroshnychenko and Zatarain-Vera~\cite{AALMZ} related the problem to R\'enyi entropy. From a family of congruent balls of positive radius, choose a ball uniformly at random and then a point uniformly in that ball. The R\'enyi entropy of order zero of the resulting distribution is the logarithm of the volume of the union. For mixtures of translates of the standard Gaussian, Aishwarya and Li~\cite{AL} proved that contracting the centers with the weights fixed cannot increase the R\'enyi entropy. They later used heat flow~\cite[Corollary~1.10(i) and~(iii)]{ALheat} to recover the union inequality for arbitrary radii under continuous contractions in every dimension and under all contractions in the plane.

On~$S^n$, Csik\'os~\cite{CsF} proved both inequalities for continuous contractions and Bezdek and Connelly~\cite[Theorem~1 and Corollary~1]{BCS} proved both for hemispheres. On~$S^2$, Gorbovickis~\cite[Theorem~1.2 and Corollary~1.3]{Gcentral} proved the union inequality when the initial union of closed disks has simply connected interior and the intersection inequality when their initial intersection is connected. Csik\'os and Horv\'ath~\cite{CH} used a dual form of his method to prove the intersection inequality in the Euclidean and hyperbolic planes. For a survey, see Bezdek, L\'angi and Nasz\'odi~\cite{BLN}.

Our argument treats any finite number of centers and uses no motion joining the two configurations.

\subsection{Proof strategy}

Why start with caps when we want to compare volumes of balls? The complement of a closed cap is an open cap with the opposite center, and reversing all centers preserves their mutual distances. Thus the union inequality on the sphere gives the intersection inequality as well. In a small neighborhood of one point both spherical comparisons reduce, after rescaling, to the Euclidean ones. Gromov~\cite[Remark~1.B$''$]{Gro} observed this passage to the limit for intersections, and Gorbovickis~\cite[Corollary~1.5]{Gcentral} used it for disks in the plane. To preserve the distance inequalities under the distortion of the chart, we first contract the final Euclidean configuration slightly, as in Section~\ref{sec:euclid}.

We are left with the union of the final caps. A direction~$\omega$ belongs to the union as soon as one cap contains it. How can we use information from just one cap at a time, count a direction covered many times only once, and still obtain a bound in terms of the area covered at the start?

\emph{What one cap can tell us.}
Imagine looking at a single cap from inside the sphere. We would like to see the cap's area fraction at the center and its indicator as we approach the sphere. If the average over directions of approach stays constant, we can recover the area from either description. For a cap of center~$q$ and threshold~$-1<h<1$, write~$Q\cdot\omega>a$ with
\begin{equation*}
       Q=\frac{q}{\sqrt{1-h^2}},\qquad
       a=\frac{h}{\sqrt{1-h^2}},\qquad |Q|^2-a^2=1\,.
\end{equation*}
The number~$a$ is the cotangent of the angular radius. To test the sign of~$a-Q\cdot\omega$ while starting at~$a$, take an observer~$w=(v,\kappa)$ in hyperbolic space~$\kappa^2-|v|^2=1$, $\kappa>0$, and use the height~$X(w)=\kappa a-v\cdot Q$. Along a ray,
\begin{equation*}
 2e^{-\rho} X(\sinh\rho\,\omega,\cosh\rho)
       =a-Q\cdot\omega+e^{-2\rho}(a+Q\cdot\omega)\,.
\end{equation*}
At the center~$(0,1)$ the height is~$a$. Far out on the ray the height tends to~$-\infty$ inside the cap and to~$+\infty$ outside its closure. Consequently the fraction of the sphere occupied by a cap of angular radius~$\operatorname{arccot}X(w)$ starts at the area fraction of the given cap and converges almost everywhere to its indicator.

Why is the average independent of~$\rho$? The area fraction is harmonic in~$w$. As a function of~$X$ the fraction has derivative proportional to~$-(1+X^2)^{-(n+1)/2}$ by polar integration. The identities~$|\nabla_{\mathbb H}X|^2=1+X^2$ and~$\Delta_{\mathbb H}X=(n+1)X$ from the calculation in Section~\ref{sub:trial} give zero Laplacian by the chain rule. Thus the mean over every sphere about~$(0,1)$ equals the original fraction.

For a union, take the maximum of the fractions. On any ray ending inside even one cap the maximum tends to one. At the center the maximum gives only the fraction covered by the largest cap. For two disjoint caps of equal size the limiting mean is twice the center value. We need a \emph{majorant} of the maximum whose mean on each sphere about~$(0,1)$ is at most its center value. If we can keep that value down to the fraction covered by the initial caps, the desired comparison follows. We use auxiliary caps whose limits contain the final caps and allow an error in the mean bound that vanishes at each fixed observation radius.

\emph{What the initial caps determine.}
A majorant built from the individual cap areas alone could never distinguish two coincident caps from two disjoint ones of the same size. We need to retain the positions of the initial caps. Discard caps of zero area. If none remain, or if the initial union has full area, the claim is immediate. We can thus assume~$-1<h_i<1$ for all~$i$ and that the initial closed caps leave a point uncovered. Intersect the half-spaces~$p_i\cdot\xi\le h_i$ with the closed unit ball to form~$K$. The support function~$u_0(\theta)=\max_{\xi\in K}\theta\cdot\xi$ records exactly which directions are covered. Since the unit ball has just one point of support in direction~$\theta$,
\begin{equation*}
  u_0(\theta)=1\quad\Longleftrightarrow\quad \theta\in K
       \quad\Longleftrightarrow\quad
                 \theta\text{ lies outside every initial open cap}\,.
\end{equation*}
We also have~$u_0(p_i)\le h_i$. Thus a bound for the final union with thresholds lowered to~$u_0(p_i)$ will suffice, even when some of the original inequalities defining~$K$ were redundant.

Passing from finitely many planes to one plane for \emph{every} normal lets us use the contraction in differential form. Suppose for the moment that~$q_i=f(p_i)$ for a smooth nonexpansive map~$f:S^n\to S^n$. Section~\ref{sec:finite} shows how to approximate the prescribed images by such maps. Write~$\sigma$ for the round metric, so~$|df|^2\le\sigma$. Smooth~$u_0$ to obtain~$u_\eta$ and then shrink the body slightly to obtain the support function~$u$. The plane~$\theta\cdot\xi=u(\theta)$ gives a cap with cotangent~$Z(\theta)=u(\theta)/\sqrt{1-u(\theta)^2}$. After moving the center to~$f(\theta)$ we use
\begin{equation*}
 Q(\theta)=\sqrt{1+a(\theta)^2}\,f(\theta),\qquad
 X(w)(\theta)=\kappa a(\theta)-v\cdot Q(\theta)\,.
\end{equation*}
If~$a=Z$ the new cap is precisely~$f(\theta)\cdot\omega>u(\theta)$. We take~$a\ge Z$, with equality except where~$Z$ is very large.

\emph{A common bound from a single height.}
Fix the geometry of the supporting planes. For each observer the cap tests now depend on one function~$X(w)$ of the normal. Suppose we could assign a number~$B(s)$ to a height function~$s$ so that, at \emph{any one} normal~$\theta$, $B(s)$ dominates the fraction of area of a cap of angular radius~$\operatorname{arccot}s(\theta)$. Then~$s\le X(w)$ would make~$B(s)$ a common bound for all the tests, since lowering a cotangent enlarges a cap.

We will compare heights by raising one toward another. This suggests prescribing the first variation of~$B$ by a density~$\mathcal M[s]$ that depends on the height, gradient and Hessian. For smooth heights we seek a formula in the metric~$g$ induced by the normalized supporting planes,
\begin{equation*}
      DB(s)[k]=-\int_{S^n} k\,\mathcal M[s]\,dV_g\,,
      \qquad g=(1+Z^2)\sigma-\frac{dZ\otimes dZ}{1+Z^2}\,.
\end{equation*}
On a convex class of second-order data the density is nonnegative and increases with the Hessian. We call a semiconvex height \emph{admissible} if its data lie in this class almost everywhere. Semiconvexity allows corners while keeping a local lower bound on the Hessian. At corners we must interpret~$\mathcal M[s]\,dV_g$ as a measure, including any singular part. We recover~$B$ by integrating along upward shifts as in~\eqref{eq:sphB}. On admissible heights the measure is nonnegative, so~$B$ decreases as we raise a height within the class.

Why should an integral control a cap determined by a value at one point? First take~$s$ smooth. Hold~$s(\theta)$ fixed and raise the height everywhere else. The functional can only decrease along the admissible shifts used in Lemma~\ref{lem:mass}. Rescale an arbitrarily small neighborhood of~$\theta$ as the shifts grow. In the limit the leading Hessian determinant cancels a Jacobian, leaving exactly the integral for the cap fraction as a lower bound. Approximation gives the same bound for semiconvex admissible heights. Thus we may take the infimum
\begin{equation*}
 E(w)=\inf\{B(s):s\text{ is semiconvex and admissible},\ s\le X(w)\}\,.
\end{equation*}
Each fraction is at most one. Thus~$\min(1,E)$ bounds the maximum even where there is no competitor and~$E=+\infty$. At the center~$X(0,1)=a$ is itself admissible, so~$E(0,1)=B(a)$ by monotonicity. Although the bound applies at every normal, we will take the maximum only over the original finitely many~$p_i$ before passing to the limit.

There is a price for adding all the supporting planes. Since~$u<1$ everywhere, \emph{every} direction belongs to the cap with that same center before applying~$f$. Even where the finite family left a region uncovered, shrinking the body has introduced tiny caps. Indeed, Lemma~\ref{lem:primitive} gives~$B(Z)=1$. More importantly, the local area formula~\eqref{eq:normalmass} identifies the contribution of each set of normals to~$B(Z)$. As we undo the shrinkage, the normals with~$u_\eta=1$ contribute exactly their fraction of round area in the limit. On~$\{u_\eta=1\}$ the height~$Z$ tends to infinity. By raising the largest values of~$Z$ still further we can make the contribution from~$\{u_\eta=1\}$ tend to zero. At the finitely many~$p_i$, the values of~$Z$ stay bounded for fixed small~$\eta$ because~$u_0(p_i)\le h_i<1$, so eventually~$a(p_i)=Z(p_i)$. Each interior point of the uncovered set satisfies~$u_\eta=1$ for all sufficiently small~$\eta$. Once we also remove the smoothing, $B(a)$ tends to the initial covered fraction by~\eqref{eq:cost} and~\eqref{eq:uarea}.

\emph{What can we differentiate?}
We still owe the bound on the spherical mean of~$\min(1,E)$. At an observer with~$E(w)<1$ the greatest admissible height~$s\le X(w)$ realizes the infimum. As the observer moves, the set where~$s$ touches~$X(w)$ may change. How can we differentiate twice without following this set?

We can avoid differentiating~$E$ altogether. We prove that~$\min(1,E)$ is continuous. At each point of a fixed ball we then seek a smooth function touching~$\min(1,E)$ locally from above, with a common small upper bound on its Laplacian at contact. Indeed, finite averages over rotations preserve both the Laplacian bound and the value at the center, and can make the boundary values arbitrarily close to the spherical mean. Since~$\Delta_{\mathbb H}\kappa=(n+1)\kappa\ge n+1$, subtracting a small multiple of~$\kappa$ just large enough to dominate the error makes the Laplacians of the upper supports strictly negative at contact. The resulting average must attain its minimum on the boundary. At an interior minimum its upper support would also have a local minimum.

Where~$E(w)\ge1$ the constant one already touches from above. Elsewhere keep the gap~$Y=X(w)-s$ and move only the obstacle. We may also multiply the gap by a positive factor close to one. The ratio of the time coordinates makes the trial height linear in the new observer~$w'=(v',\kappa')$,
\begin{equation*}
             s'=X(w')-\frac{\kappa'}{\kappa}Y\,.
\end{equation*}
The function~$B(s')$ is smooth in~$w'$ and agrees with~$E(w)$ at~$w'=w$. Does~$E(w')\le B(s')$ hold for nearby observers? We have~$s'\le X(w')$, but the trial height may fail the second-order constraint.

For~$w'$ close to~$w$, the trial~$s'$ is a positive multiple of~$s$ plus a small smooth perturbation. Hence~$s'$ satisfies a slightly relaxed constraint. Proposition~\ref{prop:obstacle} then lets us lower~$s'$ to an admissible height without increasing~$B$, provided we have a smooth strictly admissible height below the trial. To understand the sign, keep~$s'$ fixed as obstacle and gradually relax the second-order constraint until~$s'$ itself is allowed. As the greatest permitted height rises, it stays fixed at old contact points. Off contact the density is now \emph{nonpositive}, so the first variation favors an increase of~$B$. Describing the variation measure on a gradient graph preserves the comparison even for mass concentrated at corners.

This leaves a question about the lower height. Why is there still room below~$s$ when the constraint could be tight? The truncation at one is essential here. Proposition~\ref{prop:lower} gives a smooth strictly admissible height strictly below~$s$ whenever~$B(s)<1$. By compactness the same height stays below all nearby trials. We conclude that~$E(w')\le B(s')$ there.

To understand the threshold, ask how small~$B$ can be among heights that cannot be lowered everywhere within the admissible class. For compactness we impose a small positive lower bound~$\epsilon$ on the density. We minimize the corresponding functional~$B_\epsilon$ among heights that cannot be lowered everywhere subject to that same bound. Suppose these minima tend to a limit less than one along a sequence~$\epsilon\downarrow0$. By~\eqref{eq:epsnorm} the correction~$B_\epsilon(s)-B(s)=\epsilon\int_{S^n}s\,dV_g$ tends uniformly to zero on this class. Thus~$B(s)$ has the same limit at the minimizers. The single-cap bound then keeps the minimizing heights uniformly bounded below. At a minimizer~$s$, \eqref{eq:criticalmass} gives~$\mathcal M[s]\,dV_g=\epsilon\,dV_g$. Yet after one fixed upward shift the integral in~\eqref{eq:shallow} stays bounded away from zero.

To compare the two masses we vary~$s$ by rescaling it and by adding linear functions of the normalized supporting planes. In the resulting parameter space we take the Hessian of~$-B_\epsilon$. We choose a basis and take a signed trace, counting the upward shift with a minus sign and the other basis directions with plus signs. In~\eqref{eq:timelike} the shifted mass enters with a positive coefficient and the unshifted mass tends to zero. This gives the uniform positive lower bound~\eqref{eq:rowpos} on mixed variations involving the upward shift. Yet the signed trace tends to zero by~\eqref{eq:smalltrace}. Together these facts force the Hessian to be positive definite on a plane containing the direction of the upward shifts. Lemma~\ref{lem:critical} shows why minimality rules out just such a plane.

\emph{Where contraction enters.}
In computing~$-\Delta_{\mathbb H}B(s')$, the first variation comes with a factor~$n+1$ because~$\Delta_{\mathbb H}s'=(n+1)s'$. To cancel it we need the same factor in the second variation. The density in~\eqref{eq:sphmass} is homogeneous of degree~$-(n+1)$ in two arguments, a normalization of~$\nabla_g^2s+s g$ and the length of~$(1,s,\nabla_g s)$. The signed trace calculation in Lemma~\ref{lem:sphere} turns part of the second variation into a simultaneous dilation of these arguments and gives exactly the required cancellation.

To see the sign of~$-\Delta_{\mathbb H}B(s')$, consider the first term in~\eqref{eq:laplace}. It pairs the derivative of~$\mathcal M$ with respect to the Hessian against a difference of quadratic forms. Where~$a=Z$ we also have~$da=dZ$, since the smooth function~$a-Z\ge0$ has a minimum there. Thus~\eqref{eq:formdiff} gives
\begin{equation*}
          g+da\otimes da-|dQ|^2=(1+Z^2)(\sigma-|df|^2)\ge0\,.
\end{equation*}
For a semiconvex admissible height, the derivative with respect to the Hessian defines a positive semidefinite matrix measure by~\eqref{eq:signs}. Pairing it with this quadratic form gives a nonnegative contribution to~$-\Delta_{\mathbb H}B(s')$. The term quadratic in~$Y$ is nonnegative because varying just the gap factor gives a local minimum of~$B$ at factor one. For the mixed term the key identity is~$Y\mathcal M[s]\,dV_g=0$. The gap vanishes on contact, and the variation measure vanishes off contact by~\eqref{eq:support}. In~\eqref{eq:positive} the only possibly negative term therefore disappears upon multiplication by~$Y$.

Why keep the mixed term? Where we raised~$Z$, the metric comparison has an error with weight~$1+a^2$, whereas~\eqref{eq:weight} controls the integral with weight~$1+s^2$. If~$a$ is large and~$|s|$ small at fixed observation radius, then~$Y=\kappa a-v\cdot Q-s$ must be large since~$\kappa>|v|$ and~$|Q|=\sqrt{1+a^2}$. Since~$d_a=\sqrt{1+a^2+|\nabla_g a|_g^2}\ge |a|$, the mixed term supplies a multiple of~$Yd_a$ in~\eqref{eq:joint}, enough to absorb the excess weight.

The resulting Laplacian bound~\eqref{eq:almost} tends to zero as we undo the shrinkage at each fixed radius. Its dependence on the radius explains the order of limits in Section~\ref{sec:reduction}. Only after removing the shrinkage do we send the observer to infinity. The maximum over the finitely many~$p_i$ then converges almost everywhere to the indicator of the union with centers~$f(p_i)$ and thresholds~$u_\eta(p_i)$. As~$\eta\downarrow0$, the limiting thresholds satisfy~$u_0(p_i)\le h_i$. This gives the desired comparison.

To construct~$B$, we return to the metric term. For which second-order data does the density increase with the Hessian, even where the density vanishes?
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}

\section{A polynomial with an elliptic branch}\label{sec:legendre}

The density in our first variation will depend on a symmetric matrix~$T$ involving the Hessian of a height function and on a positive scalar~$d$ determined by the height and its gradient. We shall need the density to increase when we increase~$T$, even where the density vanishes. In dimension three the relevant polynomial is~$\det T-(d^2/5)\tr T$. At~$T=0$ the polynomial vanishes, yet adding a small positive multiple of~$I$ makes the value negative. We therefore restrict attention to pairs~$(T,d)$ for which the polynomial is positive after \emph{every} positive shift~$T\mapsto T+tI$. Locating the largest root along~$I$ will let us select the increasing branch in every dimension and prove that the constraint is convex.

\subsection{From a polynomial in one variable to a matrix polynomial}

For a real symmetric~$m\times m$ matrix~$T$, $1\le m\le n$, write~$\sigma_j(T)$ for the elementary symmetric polynomial of degree~$j$ in the eigenvalues, with~$\sigma_0=1$. Define
\begin{equation}\label{eq:coef}
 c_0=1,\qquad c_k=-\frac{2k-1}{2n-2k+1}\,c_{k-1}
                             \quad(1\le k\le\lfloor n/2\rfloor)
\end{equation}
and set
\begin{equation}\label{eq:pol}
 \mathcal P_m(T,d)=\sum_{0\le2k\le m}c_k d^{2k}\sigma_{m-2k}(T),\qquad d\in\mathbb R\,.
\end{equation}
For the empty matrix put~$\mathcal P_0=1$. We will differentiate with respect to individual eigenvalues. Each differentiation deletes one variable, so we keep~$n$ fixed in~\eqref{eq:coef} as~$m$ decreases. We also write the vector of diagonal entries of a diagonal matrix as the first argument of~$\mathcal P_m$.

The coefficients in~\eqref{eq:coef} serve two purposes. They give a Legendre polynomial when~$m=n$, $d=1$ and all eigenvalues coincide, and in Section~\ref{sub:div} they will make the linearization of the density self-adjoint.

\begin{lemma}\label{lem:roots}
For~$1\le m\le n$, the polynomial~$\mathcal P_m(xI,1)$ has~$m$ distinct real roots, all in~$(-1,1)$. For every~$T,d$, all~$m$ roots of~$\mathcal P_m(T+tI,d)$ in~$t$ are real, counted with multiplicity.
\end{lemma}

\begin{proof}
\emph{Equal eigenvalues.}
At~$m=n$ the binomial expansion gives the monic Legendre polynomial
\begin{equation}\label{eq:rod}
 \mathcal P_n(xI,1)=\frac{n!}{(2n)!}\frac{d^n}{dx^n}(x^2-1)^n\,.
\end{equation}
Indeed, the coefficient of~$x^{n-2k}$ on the right is
\begin{equation*}
  \frac{n!}{(2n)!}(-1)^k\binom nk\frac{(2n-2k)!}{(n-2k)!}
                          =\binom n{2k}c_k\,,
\end{equation*}
where the equality holds for~$k=0$ and then follows successively from~\eqref{eq:coef}. Before each of the first~$n$ differentiations, the two endpoints~$\pm1$ are still roots. By Rolle's theorem each differentiation therefore adds at least one distinct root in~$(-1,1)$ to the count. The derivative of order~$n$ has degree~$n$, so all its roots are simple and interior. By~\eqref{eq:pol},
\begin{equation}\label{eq:reduce}
  \mathcal P_m(xI,1)=\frac{m!}{n!}
                  \frac{d^{n-m}}{dx^{n-m}}\mathcal P_n(xI,1)\,.
\end{equation}
Another application of Rolle's theorem at each differentiation proves the first assertion. Homogeneity now gives real roots for~$\mathcal P_m(xI,d)$ when~$d\ne0$, and at~$d=0$ the polynomial is~$x^m$.

\emph{Independent eigenvalues.}
To exclude roots with~$\operatorname{Im}t>0$, we will show that~$\mathcal P_m$ cannot vanish when all its diagonal variables lie in the open upper half-plane. We know this when the variables coincide. We can let them vary independently, one at a time, because~\eqref{eq:pol} is symmetric and affine in each variable.

Fix the variables already separated in the upper half-plane. Suppose that the remaining~$r$ variables all equal~$z$ and that the resulting polynomial~$p(z)$ has no root in the upper half-plane. Each of the last~$r$ variables contributes~$p'(z)/r$ to the derivative along the diagonal. Replacing one of them by~$w$ therefore gives exactly
\begin{equation}\label{eq:polarize}
                            p(z)+\frac{w-z}{r}p'(z)\,.
\end{equation}
For constant~$p$ the expression in~\eqref{eq:polarize} never vanishes. Otherwise, let~$z_j$ run through the roots of~$p$, at most~$r$ in number with multiplicities. Since~$\operatorname{Im}z_j\le0$, for~$\operatorname{Im}z>0$ the logarithmic derivative satisfies
\begin{align*}
 -\operatorname{Im}\frac{p'(z)}{p(z)}
 &=\sum_j\frac{\operatorname{Im}(z-z_j)}{|z-z_j|^2}
  \ge(\operatorname{Im}z)\sum_j\frac1{|z-z_j|^2}\\
 &\ge\frac{\operatorname{Im}z}{r}
                    \left|\frac{p'(z)}{p(z)}\right|^2\,.
\end{align*}
The last inequality is Cauchy--Schwarz. The first sum is strictly positive, so~$p'(z)\ne0$ and~$\operatorname{Im}(r p(z)/p'(z))\ge\operatorname{Im}z$. A zero of~\eqref{eq:polarize} would require~$w=z-r p(z)/p'(z)$, hence~$\operatorname{Im}w\le0$. Induction proves nonvanishing with all variables independent.

Adding~$t$ to each real eigenvalue of~$T$ puts every variable in the upper half-plane when~$\operatorname{Im}t>0$. Since~$\mathcal P_m(T+tI,d)$ has real coefficients, conjugation also excludes roots in the lower half-plane. The leading term is~$t^m$.
\end{proof}

\subsection{Choosing the branch by translation along the identity}\label{sub:cone}

Since~$\mathcal P_m(T+tI,d)$ is monic in~$t$, positivity for every~$t>0$ is equivalent to membership in
\begin{equation}\label{eq:cone}
 \Gamma_m=\{(T,d):\ \mathcal P_m(T+tI,d)\text{ has no positive root in }t\}\,.
\end{equation}
All roots are real. Continuity of the roots makes~$\Gamma_m$ closed, and adding~$sI$ to~$T$ moves every root to the left by~$s$. Thus the interior~$\Gamma_m^\circ$ consists precisely of the pairs with all roots strictly negative, and~$\Gamma_m$ is the closure of~$\Gamma_m^\circ$. In speaking of a cone we scale~$T$ and~$d$ together.

\begin{lemma}\label{lem:cone}
The set~$\Gamma_m$ is a convex cone. On~$\Gamma_m$ the function~$\mathcal P_m^{1/m}$ is nonnegative, homogeneous of degree one and concave. In particular, $\mathcal P_m^{1/m}$ is superadditive on~$\Gamma_m$.
\end{lemma}

\begin{proof}
We give the argument for the form of G{\aa}rding's theorem~\cite{Gar} that we need. Let~$P$ be a homogeneous polynomial of degree~$m$ on a finite-dimensional real vector space, with~$P(e)=1$. Suppose that for every~$x$ all roots of~$P(x+t e)$ are real. We call~$e$ a \emph{direction of hyperbolicity}. For a direction~$v$ with~$P(v)>0$ we use the same definition after dividing~$P$ by~$P(v)$.

\emph{Changing the direction.}
The points~$x$ for which all roots of~$P(x+t e)$ are strictly negative form the component of~$\{P>0\}$ containing~$e$. Indeed, no root can cross zero within the component. Conversely, if all roots are strictly negative, the segment from~$x$ to~$e$ has the same property. Adding a nonnegative multiple of~$e$ shifts the roots to the left, and positive rescaling of~$x$ rescales the roots by the same factor. To join any two points of the component by a segment, we will show that either can play the role of~$e$.

Suppose first that~$P(x+t e)$ has only simple roots for~$x\notin\mathbb R e$. Then~$\partial_e P(x)\ne0$ at each nonzero real zero~$x$ of~$P$. The directions of hyperbolicity form a relatively closed subset of the component by continuity of the roots. To prove relative openness, take such a direction~$v$. We claim that~$P(x+t v)$ also has only simple roots for~$x\notin\mathbb R v$.

If there were a multiple root, we could translate~$x$ along~$v$ to put the root at zero. Write~$c t^k$ for the lowest nonzero term, with~$k\ge2$. Since~$x\ne0$ and~$\partial_e P(x)\ne0$, a displacement along~$e$ changes the constant term to first order. Balancing that change against~$t^k$ gives, for~$\sigma=\pm1$, coefficientwise convergence as~$\delta\downarrow0$,
\begin{equation*}
       \delta^{-k}P(x+\sigma\delta^k e+\delta t v)
                      \longrightarrow \sigma\partial_e P(x)+c t^k\,.
\end{equation*}
For~$k=2$ choose the sign of~$\sigma$ to make the constant term have the sign of~$c$. For~$k>2$ either sign works. In both cases the polynomial on the right has a nonreal root. All roots on the left are real because~$v$ is a direction of hyperbolicity. To see why a drop in degree cannot yield the displayed limit, factor each polynomial on the left into a real constant and~$m$ real linear factors with coefficient vectors of length one. Along a subsequence the factors converge to nonzero linear polynomials or nonzero constants. Their product has a nonzero coefficient in the limit, so the outside constants converge as well. A nonzero limit can thus have only real roots.

Choose an auxiliary Euclidean inner product. For each unit~$x\in v^\perp$ the roots along~$v$ are real and simple. By stability of simple real roots and compactness, the same holds for every such~$x$ and all~$v'$ sufficiently close to~$v$. Decomposing an arbitrary starting point along~$v^\perp$ and~$\mathbb R v'$ and using homogeneity gives hyperbolicity along~$v'$. Thus the directions of hyperbolicity form a relatively open and closed subset containing~$e$, hence the whole component.

\emph{Allowing multiple roots.}
To separate the roots on every line off~$\mathbb R e$, choose finitely many linear forms~$\ell_j$ with common kernel~$\mathbb R e$. Apply to~$P$, in succession, the perturbations of Nuij~\cite{Nuij}
\begin{equation*}
                  (1+\delta\,\ell_j\partial_e)^m,\qquad \delta>0\,.
\end{equation*}
On~$x+t e$, one application of~$1+\delta\,\ell_j\partial_e$ replaces the polynomial~$p$ by~$p+c p'$ with~$c=\delta\ell_j(x)$ independent of~$t$. For~$c\ne0$ each old root loses exactly one in multiplicity. All new roots are real and simple. Indeed, $p'/p$ is the sum of~$1/(t-t_i)$ over the roots with multiplicities. Between consecutive distinct roots the sum decreases strictly from~$+\infty$ to~$-\infty$, with strictly negative derivative. On the left and right exterior intervals the ranges are respectively the negative and positive half-lines. Thus~$p'/p=-1/c$ has one solution in each gap and one more on exactly one exterior interval.

For~$x\notin\mathbb R e$ at least one~$\ell_j(x)$ is nonzero. After the~$m$ repetitions for that~$j$ all roots are simple, and further applications preserve simplicity. The perturbed polynomial is still homogeneous of degree~$m$ with value one at~$e$. As~$\delta\downarrow0$ its coefficients tend to those of~$P$. Given~$v$ in the original component, the roots of~$P(v+t e)$ are strictly negative, so~$v$ lies in the corresponding component for all sufficiently small perturbations. The simple-root case gives hyperbolicity along~$v$ for each of them. Passing to the limit proves hyperbolicity along~$v$ for~$P$.

\emph{Convexity and concavity.}
Using~$v$ in place of~$e$ now gives the same component of~$\{P>0\}$. Thus for any two points~$x,v$ of the component, $x+t v$ belongs to the component for every~$t\ge0$. Homogeneity gives a convex cone. To check concavity there, take~$x$ in the cone and any vector~$w$. Factor~$P(w+\tau x)$ using hyperbolicity along~$x$ and substitute~$\tau=1/t$ to get
\begin{equation*}
              P(x+t w)=P(x)\prod_{i=1}^m(1+\lambda_i t),\qquad
                                 \lambda_i\in\mathbb R\,.
\end{equation*}
The second directional derivative of~$P^{1/m}$ at~$x$ along~$w$, divided by~$P(x)^{1/m}$, is
\begin{equation*}
                   \left(\frac1m\sum_i\lambda_i\right)^2
                              -\frac1m\sum_i\lambda_i^2\le0\,.
\end{equation*}
Concavity extends to the closure by continuity. For~$\mathcal P_m$, Lemma~\ref{lem:roots} gives the direction~$e=(I,0)$, and the closed cone is~$\Gamma_m$. Concavity at the midpoint followed by degree-one homogeneity proves the assertion about sums.
\end{proof}

\subsection{Strict ellipticity up to the boundary}\label{sub:strict}

For the obstacle problem we will have to perturb the Hessian when the density is zero, with no upper bound on the Hessian. Two facts are needed. The matrix derivative must stay positive definite on the boundary of the cone, and the derivative in the identity direction must dominate the lower-order terms created by the perturbation. Write~$\partial_I$ for differentiation at~$t=0$ after adding~$tI$ to the matrix, with~$d$ fixed.

\begin{lemma}\label{lem:strict}
Let~$1\le m\le n$, $(T,d)\in\Gamma_m$ and~$d>0$.
\begin{enumerate}
 \item For~$m\ge2$, deleting any one eigenvalue gives a diagonal matrix which, paired with~$d$, belongs to~$\Gamma_{m-1}$. Every eigenvalue derivative of~$\mathcal P_m$ is strictly positive. For~$m\ge2$, $T$ is positive definite.
 \item There is a constant~$c>0$ depending only on~$n$ such that
\begin{equation}\label{eq:low}
    \partial_I\mathcal P_m(T,d)
                    \ge c\sum_{j=0}^{m-1}d^{m-1-j}\sigma_j(T)\,.
 \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
In an eigenbasis let~$\lambda_i$ denote the eigenvalues, $\partial_i$ differentiation with respect to~$\lambda_i$, and~$\lambda_{\widehat i}$ the vector with entry~$i$ deleted. By~\eqref{eq:pol},
\begin{equation}\label{eq:delete}
 \partial_i\mathcal P_m(\lambda,d)=\mathcal P_{m-1}(\lambda_{\widehat i},d)\,,
 \qquad
 (\partial_i-\partial_j)\mathcal P_m
             =(\lambda_j-\lambda_i)\,\partial_i\partial_j\mathcal P_m\quad(i\ne j)\,.
\end{equation}
The second identity uses symmetry and affinity in each variable. We shall also use~$\tr T\ge0$ on the closed cone, since~$\tr T$ is the coefficient of~$t^{m-1}$ in the monic polynomial~$\mathcal P_m(T+tI,d)$ with nonpositive roots.

\emph{Deleting variables.}
If~$U\ge0$, then~$(U,0)\in\Gamma_m$ because~$\mathcal P_m(U+tI,0)=\det(U+tI)$. Lemma~\ref{lem:cone} now shows that increasing any eigenvalue preserves membership in~$\Gamma_m$ and cannot decrease~$\mathcal P_m$. Thus~$\partial_i\mathcal P_m\ge0$. In the interior, a vanishing derivative would make~$\mathcal P_m$ a positive constant along the entire line on which only~$\lambda_i$ varies. The component characterization in the proof of Lemma~\ref{lem:cone} would put the whole line in~$\Gamma_m^\circ$, contrary to~$\tr T\ge0$.

Starting anywhere in~$\Gamma_m$, adding~$t>0$ to all eigenvalues puts the pair in the interior. By~\eqref{eq:delete}, after deletion the polynomial~$\mathcal P_{m-1}$ is therefore positive for every such shift of the remaining eigenvalues. This is exactly the test for membership in~$\Gamma_{m-1}$. Deleting down to one variable gives~$\lambda_i\ge0$ for each~$i$. Keeping two gives
\begin{equation}\label{eq:pair}
                 \lambda_i\lambda_j\ge\frac{d^2}{2n-1}
                              \qquad (i\ne j)\,.
\end{equation}
Since~$d>0$, the pairwise inequalities give positive definiteness for~$m\ge2$.

\emph{Strict positivity at the boundary.}
We induct on~$m$. For~$m=1$ the eigenvalue derivative is one. Now let~$m\ge2$. At a boundary point with~$d>0$, the root~$t=0$ of~$\mathcal P_m(T+tI,d)$ must be simple. Indeed, a multiple root would give~$\partial_I\mathcal P_m=\sum_i\partial_i\mathcal P_m=0$, forcing each nonnegative derivative to vanish. Deletion and the induction hypothesis give~$\partial_i\partial_j\mathcal P_m>0$ for every~$i\ne j$. The second identity of~\eqref{eq:delete} would make all eigenvalues equal, contradicting simplicity in Lemma~\ref{lem:roots} after rescaling by~$d$.

Suppose now that some~$\partial_i\mathcal P_m$ vanishes at a boundary point. Decrease only~$\lambda_i$. Affinity keeps~$\mathcal P_m$ zero along the entire ray, and closedness and the trace inequality give a last point on the ray in~$\Gamma_m$. At the last point in~$\Gamma_m$, the root~$t=0$ is simple and all other roots are strictly negative. Decreasing~$\lambda_i$ a little further preserves the root zero, while the others remain strictly negative by continuity. This contradicts the choice of the last point.

\emph{A lower bound independent of the largest eigenvalue.}
By homogeneity take~$d=1$. If~\eqref{eq:low} failed, we could fix one of the finitely many sizes~$m$ and choose a sequence on which the ratio of~$\partial_I\mathcal P_m$ to~$\sum_{j=0}^{m-1}\sigma_j$ tends to zero. Pass to a subsequence so that each eigenvalue converges in~$[0,\infty]$. If all limits are finite, the limiting pair lies in~$\Gamma_m$ and strict positivity gives a contradiction.

Suppose exactly~$k$ eigenvalues tend to infinity, with~$0<k<m$. Divide numerator and denominator by the product of those~$k$ eigenvalues. Each variable has degree at most one, so only monomials containing all~$k$ can contribute to the limit. Writing~$\mu$ for the finite limits, we obtain respectively
\begin{equation*}
       \partial_I\mathcal P_{m-k}(\mu,1),\qquad
                         \sum_{j=0}^{m-k-1}\sigma_j(\mu)\,.
\end{equation*}
For the numerator, sum the first identity of~\eqref{eq:delete} over~$i$. Only derivatives with respect to one of the remaining variables contribute, and the coefficients do not change under deletion. By deletion and closedness, $(\mu,1)\in\Gamma_{m-k}$, so the limiting ratio is strictly positive.

If every eigenvalue tends to infinity, both leading terms equal~$\sigma_{m-1}$. Every monomial of smaller degree can be extended to a term of~$\sigma_{m-1}$ by multiplying by eigenvalues at unused indices, all tending to infinity. The ratio then tends to one. This exhausts the possibilities and proves~\eqref{eq:low}.
\end{proof}

With the trace pairing on symmetric matrices, $\partial_T\mathcal P_m$ is therefore positive definite on~$\Gamma_m$ for~$d>0$. Indeed, in an eigenbasis each coordinate reflection fixes the diagonal matrix and preserves the polynomial, so the derivative has zero off-diagonal entries. Its diagonal entries are the derivatives in~\eqref{eq:delete}. The argument also applies at repeated eigenvalues.

\subsection{Perturbations of the matrix and the scalar}\label{sub:rollback}

From now on we use~$m=n$. Let~$\alpha$ be the largest root of~$\mathcal P_n(xI,1)$. By Lemma~\ref{lem:roots}, parity and~$n\ge2$, we have~$0<\alpha<1$. For~$(T,d)\in\Gamma_n$ with~$d>0$, reducing~$d$ to any~$0\le d'<d$ puts the pair in~$\Gamma_n^\circ$ and strictly increases~$\mathcal P_n$. Indeed, Lemma~\ref{lem:strict} gives~$T>0$, so~$(T,0)$ is an interior point. Convexity gives the interior assertion. Since~$\mathcal P_n^{1/n}$ is even and concave in the scalar variable on the segment from~$-d$ to~$d$, the polynomial cannot decrease as we reduce~$d$ toward zero. Equality at two distinct nonnegative arguments would force constancy between them, contradicting the coefficient~$c_1\sigma_{n-2}(T)<0$ of the quadratic term.

Raising a height can change both~$T$ and~$d$. Part~1 of Lemma~\ref{lem:shift} specifies how much~$d$ may change while the polynomial still increases. For a small \emph{decrease} of the matrix we need a different conclusion. Near a pair already on the chosen branch, the sign of the new value alone will suffice to keep us on that branch.

\begin{lemma}\label{lem:shift}
Let~$(T,d)\in\Gamma_n$ with~$d>0$.
\begin{enumerate}
 \item If~$L>0$ and~$|\rho|\le L$, then
\begin{equation}\label{eq:dir}
     L\partial_I\mathcal P_n+\rho\,\partial_d\mathcal P_n
                     \ge (1-\alpha)L\partial_I\mathcal P_n>0\,.
 \end{equation}
 For~$t>0$ and~$0<d'\le d+tL$, we have~$(T+tL I,d')\in\Gamma_n^\circ$.
 \item There is a~$\delta>0$ depending only on~$n$ such that for every symmetric matrix~$0\le U\le\delta d I$,
\begin{equation}\label{eq:rollback}
       \mathcal P_n(T-U,d)\ge0
              \quad\Longrightarrow\quad (T-U,d)\in\Gamma_n\,.
 \end{equation}
 \item If~$d\ge1$ and~$\|V\|+|\rho|\le K$ with~$V$ symmetric, then
\begin{equation}\label{eq:shift}
  \big|\mathcal P_n(T+V,d+\rho)-\mathcal P_n(T,d)\big|
                         \le C_{n,K}\partial_I\mathcal P_n(T,d)\,.
 \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~$|\rho|\le L$, the largest root after shifting~$\alpha L I$ at scalar~$\rho$ is~$\alpha|\rho|-\alpha L\le0$. Thus~$(\alpha L I,\rho)\in\Gamma_n$. Superadditivity in Lemma~\ref{lem:cone} gives a nonnegative derivative along~$(\alpha L I,\rho)$. Adding the derivative along~$((1-\alpha)L I,0)$ gives~\eqref{eq:dir} by Lemma~\ref{lem:strict}. The pair~$(L I,L)$ is interior since~$\alpha<1$. Adding a positive multiple of~$(L I,L)$ and then reducing~$d+tL$ if necessary proves the rest of part~1.

For part~2 take~$d=1$ and diagonalize~$T$. For~$V$ of operator norm~$\|V\|\le1$, we claim that
\begin{equation}\label{eq:pert}
 \big|\partial_I\mathcal P_n(T+V,1)-\partial_I\mathcal P_n(T,1)\big|
                        \le C_n'\|V\|\sum_{j=0}^{n-1}\sigma_j(T)\,.
\end{equation}
Indeed, $\partial_I\sigma_j=(n-j+1)\sigma_{j-1}$ for~$j\ge1$, as one sees by counting the terms in the derivative. Each~$\sigma_j$ is a sum of principal minors of order~$j$. In expanding a difference of minors, every surviving term contains at least one entry of~$V$ and the factors from~$T$ are nonnegative diagonal entries with distinct indices. This proves~\eqref{eq:pert}. By~\eqref{eq:low} we can choose~$0<\delta<1$ depending only on~$n$ so that~$\partial_I\mathcal P_n(T+V,1)>0$ for~$\|V\|\le\delta$.

If~$0\le U\le\delta I$, then~$\|tI-U\|\le\delta$ for~$0\le t\le\delta$. Consequently~$\mathcal P_n(T-U+tI,1)$ is strictly increasing on that interval. If~$\mathcal P_n(T-U,1)\ge0$, the segment except for the initial point lies in~$\{\mathcal P_n>0\}$. The endpoint is in~$\Gamma_n$ since~$\delta I-U\ge0$, and hence in~$\Gamma_n^\circ$ by positivity. The component characterization puts the entire segment except possibly the initial point in~$\Gamma_n^\circ$. Closedness now gives~\eqref{eq:rollback}. For general~$d>0$ divide both matrices by~$d$.

For part~3 expand the difference in~\eqref{eq:shift} in an eigenbasis of~$T$. Every term contains at least one entry of~$V$ or one factor~$\rho$, and every such factor is bounded in absolute value by~$K$. A term containing~$j$ eigenvalues with distinct indices has degree at most~$n-1-j$ in~$d$. Since~$d\ge1$, summing and using~\eqref{eq:low} gives~\eqref{eq:shift}.
\end{proof}

The size allowed for~$U$ in~\eqref{eq:rollback} is independent of the largest eigenvalue of~$T$. This is why a lower bound on~$d$ will suffice when only a lower Hessian bound is available.

\section{Supporting planes and a variational formula}\label{sec:variation}

Suppose that some point of~$S^n$ lies outside all the initial closed caps. Intersect the closed unit ball with the half-spaces~$\xi\cdot p_i\le h_i$. The resulting body has support function~$u_0$ with~$u_0(p_i)\le h_i$. Replacing all~$h_i$ by~$u_0(p_i)$ leaves the intersection unchanged, since every point of the body already satisfies the tighter inequalities. Thus the initial union of open caps is unchanged.

A redundant constraint may give strict inequality in~$u_0(p_i)\le h_i$. Even then, a bound on the union of the caps~$q_i\cdot\omega>u_0(p_i)$ will bound the union we want, since lowering a threshold can only enlarge a cap.

We shall keep the supporting planes of a smooth approximation fixed and vary a real-valued function on their normals, which we call a \emph{height}. The planes determine the differential operator acting on heights. Their points of contact will allow us to normalize the associated integral by spherical area.

\subsection{Supporting planes and their points of contact}\label{sub:lorentz}

Write~$\sigma$ for the round metric on~$S^n$. We work with a smooth function~$u$ on~$S^n$ satisfying, at every~$\theta\in S^n$,
\begin{equation}\label{eq:source}
 \begin{aligned}
  x&=u\theta+\nabla_\sigma u,\qquad
  r=\sqrt{1-u^2}>0,\qquad R=1-|x|^2=r^2-|\nabla_\sigma u|_\sigma^2>0,\\
  A&=\nabla_\sigma^2u+u\sigma>0\,.
 \end{aligned}
\end{equation}
Fix a point~$p$ with~$|p|<1$ such that~$u(\theta)>p\cdot\theta$ for every~$\theta$. Section~\ref{sec:reduction} constructs such data by smoothing the support function of the unit ball cut by the given half-spaces. The plane~$\xi\cdot\theta=u(\theta)$ cuts out a cap of angular radius~$\arccos u(\theta)$, whose sine is~$r(\theta)$.

To identify the point of support, keep~$x(\theta)$ fixed and move the normal along a unit-speed great circle~$\theta(t)$ starting at~$\theta$. The difference~$u(\theta(t))-x(\theta)\cdot\theta(t)$ and its first derivative vanish at~$t=0$. Adding the difference to its second derivative gives~$A(\dot\theta,\dot\theta)$. Thus
\begin{equation}\label{eq:supportgap}
 u(\theta(t))-x(\theta)\cdot\theta(t)
     =\int_0^t\sin(t-\tau)A_{\theta(\tau)}(\dot\theta(\tau),\dot\theta(\tau))\,d\tau>0
                         \quad(0<t\le\pi)\,.
\end{equation}
In particular~$x(\theta)$ belongs to every half-space~$\{\xi:\xi\cdot\theta'\le u(\theta')\}$, with equality only for~$\theta'=\theta$. Conversely, if~$\xi$ belongs to the intersection and~$\xi\cdot\theta=u(\theta)$, then~$u(\theta')-\xi\cdot\theta'$ has a minimum at~$\theta'=\theta$. Differentiation gives~$\xi-u(\theta)\theta=\nabla_\sigma u(\theta)$. Thus the intersection has support function~$u$, and~$x(\theta)$ is the unique point of contact with normal~$\theta$.

We want to vary the point from which the caps are viewed while keeping membership in a cap a linear test. In~$\mathbb R^{n+1,1}$ take the last coordinate as time and use the Lorentz product and hyperboloid
\begin{equation*}
  \langle (v,\kappa),(v',\kappa')\rangle=v\cdot v'-\kappa\kappa'\,,
  \qquad \mathbb H^{n+1}=\{(v,\kappa): |v|^2-\kappa^2=-1,\ \kappa>0\}\,.
\end{equation*}
Hyperbolic space carries the induced metric. We call a vector future timelike if its squared length is negative and its time component is positive. Normalize the supporting plane, its point of contact and the interior point~$p$ by setting
\begin{equation}\label{eq:b}
     b=\frac{(\theta,u)}{r},\qquad N=\frac{(x,1)}{\sqrt R},\qquad
         e_0=\frac{(p,1)}{\sqrt{1-|p|^2}}\,.
\end{equation}
The function~$\langle b,(\omega,1)\rangle=(\theta\cdot\omega-u)/r$ is positive precisely on the cap. The vector~$N$ lies in~$\mathbb H^{n+1}$ and is orthogonal to both~$b$ and~$db$, since~$x\cdot\theta=u$ and~$x\cdot d\theta=du$. We also have~$\langle b,b\rangle=1$ and~$e_0\in\mathbb H^{n+1}$.

Differentiating~\eqref{eq:b} gives the induced metric and second fundamental form of~$b$,
\begin{equation}\label{eq:g}
     g=\langle db,db\rangle=\frac{\sigma}{r^2}-\frac{du\otimes du}{r^4}\,,
        \qquad \mathrm{II}=\langle dN,db\rangle=\frac{A}{r\sqrt R}\,.
\end{equation}
In the second identity the normal components of the two terms in~$dx$ cancel, leaving~$dx=\sigma^{-1}A$. The condition~$|\nabla_\sigma u|_\sigma^2<r^2$ gives~$g>0$, and~$A>0$ gives~$\mathrm{II}>0$. Thus~$b$ is an immersion. Its differentiation formulas are
\begin{equation}\label{eq:II}
       dN=db\circ(g^{-1}\mathrm{II}),\qquad
                    \nabla_g^2 b=-g b+\mathrm{II}\,N\,.
\end{equation}
For the first identity in~\eqref{eq:II}, $dN$ is orthogonal to~$b,N$ and pairs with~$db$ to give~$\mathrm{II}$. For the second identity, the induced connection removes the tangential part of the second derivative of~$b$. Pairing the remaining part with~$b$ and~$N$ gives the two coefficients in~\eqref{eq:II}.

For a fixed ambient vector~$w$, let~$z_w=-\langle b,w\rangle$ and~$L_w=-\langle N,w\rangle$. By~\eqref{eq:II} and the orthogonal decomposition of~$w$ along~$b$, the tangent space and~$N$,
\begin{equation}\label{eq:ambient}
 \nabla_g^2 z_w+z_w g=L_w\mathrm{II},\qquad
 L_w^2=-\langle w,w\rangle+z_w^2+|\nabla_g z_w|_g^2\,.
\end{equation}
The two heights used most often come from the points~$p$ and~$0$ in the unit ball. The interior point gives a strictly positive height~$z=z_{e_0}$, so we can raise any height~$s$ everywhere by replacing~$s$ by~$s+t z$ with~$t>0$. The origin gives the cotangent~$Z=z_{(0,1)}$ of the angular radius of the cap. Explicitly,
\begin{equation}\label{eq:z}
      z=\frac{u-p\cdot\theta}{r\sqrt{1-|p|^2}}>0,\qquad
                              Z=\frac{u}{r}\,.
\end{equation}
The sign of~$Z$ may vary. For~$w\in\mathbb H^{n+1}$ we have~$L_w\ge1$, and in particular~$L_{e_0}^2\ge1+z^2>1$.

\subsection{A density with self-adjoint linearization}\label{sub:div}

We want an integral whose variation with respect to a height~$s$ is local and whose value on the ambient heights~$z_w$ can be computed by changing variables on the sphere. The two identities in~\eqref{eq:ambient} suggest comparing the tensor~$\nabla_g^2s+s g$ with~$\mathrm{II}$. For a smooth height~$s$ set
\begin{align}
    W_s&=\nabla_g^2s+s g,\qquad d_s=\sqrt{1+s^2+|\nabla_g s|_g^2}\,,\label{eq:intr}\\
    T&=\mathrm{II}^{-1/2}W_s\mathrm{II}^{-1/2},\qquad
     \gamma=C_n\det_g\mathrm{II},\qquad
      C_n=\frac{\Gamma(n+1/2)}{\pi^{(n+1)/2}\Gamma(n/2)}\,,\label{eq:Ts}\\
    \mathcal M[s]&=\frac{\gamma}{d_s^{2n+1}}\mathcal P_n(T,d_s)\,.\label{eq:sphmass}
\end{align}
Here~$\Gamma$ denotes the gamma function and we compute matrices in a~$g$-orthonormal frame. For~$s=z_w$ with~$w\in\mathbb H^{n+1}$, both identities in~\eqref{eq:ambient} simplify the arguments of the polynomial to~$T=L_w I$ and~$d_s=L_w$. As a function of~$(T,d_s)$ the density~$\mathcal M$ is homogeneous of degree~$n-(2n+1)=-(n+1)$. This degree will give the factor needed for cancellation in the hyperbolic Laplacian.

For~$-\mathcal M$ to be a first variation density, the two orders of taking a second variation must agree. Write~$\mathcal M'_s[k]$ for the linearization in the direction~$k$. With the trace pairing, its second-order coefficient, the derivative with respect to~$\nabla_g^2s$, is
\begin{equation}\label{eq:div}
      \mathcal A=\frac{\gamma}{d_s^{2n+1}}\,
        \mathrm{II}^{-1/2}\partial_T\mathcal P_n(T,d_s)\,\mathrm{II}^{-1/2}\,.
\end{equation}
Symmetry of the second variations will follow from an integral representation in which the coefficients~$c_k$ are the even moments of a single weight, with alternating signs.

\begin{lemma}\label{lem:div}
For every smooth height~$s$, the operator~$\mathcal M'_s$ is formally self-adjoint with respect to~$dV_g$. For any smooth~$k_1,k_2$,
\begin{equation*}
      \int_{S^n} k_1\mathcal M'_s[k_2]\,dV_g
                  =\int_{S^n} k_2\mathcal M'_s[k_1]\,dV_g\,.
\end{equation*}
\end{lemma}

\begin{proof}
We prove that the one-form~$k\mapsto\int_{S^n}k\,\mathcal M[s]\,dV_g$ has zero integral around each rectangle of heights. To use Stokes' theorem, we first put the entire polynomial into one determinant, introducing an extra real variable~$t$. With~$\mathrm i$ the imaginary unit, we have
\begin{equation}\label{eq:series}
 \int_{\mathbb R}\frac{\det_g(W_s+\mathrm i t\,\mathrm{II})}
                         {(d_s^2+t^2)^{n+1}}\,dt
       =\frac{\mathcal M[s]}{C_n}\int_{\mathbb R}\frac{dt}{(1+t^2)^{n+1}}\,.
\end{equation}
Indeed, factor out~$\det_g\mathrm{II}$ and put~$t=d_s v$. The odd powers of~$v$ integrate to zero. For~$1\le k\le\lfloor n/2\rfloor$, integrate the derivative of~$v^{2k-1}/(1+v^2)^n$ over the real line. The ratio of moments of orders~$2k$ and~$2k-2$ for the weight~$(1+v^2)^{-n-1}$ is~$(2k-1)/(2n-2k+1)$. Including the sign from~$\mathrm i^{2k}$ and dividing by the zeroth moment gives exactly~\eqref{eq:coef}.

\emph{A closed form.}
Vary~$s$ linearly in the directions~$k_1,k_2$ over a rectangle of parameters. To recover the numerator of~\eqref{eq:series} as a Jacobian, we seek a tangential derivative containing both~$W_s$ and~$\mathrm i t\,\mathrm{II}$. The identities for~$db,dN$ in~\eqref{eq:II} suggest the map
\begin{equation*}
                  \zeta=s b+db(\nabla_g s)+\mathrm i t N\,.
\end{equation*}
Extend the Lorentz product complex bilinearly. Orthogonality gives~$1+\langle\zeta,\zeta\rangle=d_s^2+t^2>0$, so in oriented Lorentz orthonormal coordinates we may pull back the form
\begin{equation*}
     \frac{d\zeta_1\wedge\cdots\wedge d\zeta_{n+2}}
                    {(1+\langle\zeta,\zeta\rangle)^{n+1}}\,.
\end{equation*}
The form is closed wherever defined, since the differential of the denominator is a linear combination of the~$d\zeta_j$.

Along one edge let~$k$ be the derivative of the height in the edge parameter. The corresponding derivative of~$\zeta$ is~$kb+db(\nabla_g k)$, and the~$t$ derivative is~$\mathrm i N$. For a tangent vector~$\xi$ on~$S^n$, the~$b$ component from differentiating~$s b$ cancels the~$b$ component from differentiating~$db(\nabla_g s)$ by~\eqref{eq:II}. Thus
\begin{equation*}
        d_\theta\zeta(\xi)=
             db\big(g^{-1}(W_s+\mathrm i t\,\mathrm{II})\xi\big)
                       +\mathrm{II}(\xi,\nabla_g s)N\,.
\end{equation*}
Orient~$S^n$ so that~$b$, the images under~$db$ of a positive orthonormal frame, and~$N$, in that order, form a positive Lorentz orthonormal basis. Evaluate the numerator of the pullback on the edge direction, the frame and the~$t$ direction. Expansion in the~$N$ and~$b$ components gives
\begin{equation*}
                     \mathrm i k\det_g(W_s+\mathrm i t\,\mathrm{II})\,.
\end{equation*}
No invertibility of~$W_s+\mathrm i t\,\mathrm{II}$ is required.

\emph{Circulation in the two height directions.}
Apply Stokes' theorem on the product of the rectangle, $S^n$ and~$[-L,L]$. On the faces~$t=\pm L$ only the~$n$ sphere derivatives grow with~$L$, at most linearly, while the denominator is at least~$L^{2n+2}$. The two face integrals are therefore~$O(L^{-n-2})$. Letting~$L\to\infty$ and using~\eqref{eq:series} on the remaining faces gives zero circulation of~$k\mapsto\int_{S^n}k\,\mathcal M[s]\,dV_g$. Divide by the area of the rectangle and shrink the rectangle to the base point~$s$. The two derivatives of the one-form agree, as claimed.
\end{proof}

\subsection{The functional and its first variation}\label{sub:sphB}

To recover a functional from~$\mathcal M$, we integrate along a ray on which~$s+t z$ tends uniformly to~$+\infty$. For smooth~$s$ and~$\epsilon\ge0$ set
\begin{equation}\label{eq:sphB}
     B(s)=\int_0^\infty\int_{S^n}z\,\mathcal M[s+t z]\,dV_g\,dt\,,
          \qquad B_\epsilon(s)=B(s)+\epsilon\int_{S^n}s\,dV_g\,.
\end{equation}
Since~$\min z>0$, $d_{s+t z}$ is comparable to~$t$ uniformly on~$S^n$ for large~$t$. By homogeneity the density and all variations of any fixed order in fixed smooth directions are~$O(t^{-n-1})$. We may therefore differentiate under the integral. Lemma~\ref{lem:div} lets us interchange~$k$ and~$z$, turning the variation into a derivative along the ray,
\begin{align}
 DB(s)[k]&=\int_0^\infty\int_{S^n}z\,\mathcal M'_{s+t z}[k]\,dV_g\,dt\notag\\
   &=\int_0^\infty\int_{S^n}k\,\partial_t\mathcal M[s+t z]\,dV_g\,dt
              =-\int_{S^n}k\,\mathcal M[s]\,dV_g\,.\label{eq:sphDB}
\end{align}
Thus the negative first variation of~$B_\epsilon$ has density~$\mathcal M-\epsilon$. In particular, a lower bound~$\mathcal M\ge\epsilon$ will give the sign needed to compare ordered heights.

\subsection{Spherical area from ambient heights}\label{sub:primitive}

We now determine exactly how much each set of normals contributes to~$B(z_w)$ for~$w\in\mathbb H^{n+1}$. The local formula matters because in Section~\ref{sub:cost} we shall change the height only near the directions left uncovered by the initial caps.

Use polar coordinates about~$e_0$ to write the unit normal as
\begin{equation}\label{eq:normal}
 N=e_0\cosh\rho+\omega\sinh\rho,\qquad
         \rho>0,\quad \omega\in e_0^\perp,\quad \langle\omega,\omega\rangle=1\,.
\end{equation}
These coordinates are defined everywhere on the parameter sphere since~$\cosh\rho=L_{e_0}>1$. The Lorentz product is Euclidean on both~$e_0^\perp$ and~$w^\perp$. To identify the same direction at infinity as seen from~$e_0$ and from~$w$, choose the point on the ray through~$e_0+\omega$ whose inner product with~$w$ equals~$-1$. Subtracting~$w$ gives
\begin{equation}\label{eq:ideal}
     \Omega_w=\frac{e_0+\omega}{-\langle w,e_0+\omega\rangle}-w\,.
\end{equation}
The denominator is positive because~$e_0+\omega$ is a future null vector. Since~$w+\Omega_w$ is null and~$\langle w,w+\Omega_w\rangle=-1$, $\Omega_w$ is a unit vector in~$w^\perp$. Interchanging~$w$ and~$e_0$ inverts the change of directions.

\begin{lemma}\label{lem:primitive}
The map~$\theta\mapsto\Omega_w$ is a diffeomorphism between unit spheres, and
\begin{equation}\label{eq:normalmass}
   \left(\int_0^\infty z\,\mathcal M[z_w+t z]\,dt\right)dV_g
                      =\frac{d\Omega_w}{|S^n|}\,.
\end{equation}
Here~$d\Omega_w$ is the pullback of the area element on the unit sphere in~$w^\perp$. In particular, $B(z_w)=1$.
\end{lemma}

\begin{proof}
We compute the area element of the direction map and then recover the same density from the integral along~$z_w+t z$.

\emph{The direction map.}
By~\eqref{eq:II} the area element of~$N$ is~$\det_g\mathrm{II}\,dV_g$. The hyperbolic metric in~\eqref{eq:normal} is~$d\rho^2+\sinh^2\rho\,|d\omega|^2$. To obtain the differential of~$\theta\mapsto\omega$, first project the tangent plane of~$N$ orthogonally onto the tangent plane of the sphere of constant~$\rho$. The area factor is the absolute inner product of the unit normals,
\begin{equation*}
       |\langle b,\partial_\rho N\rangle|
          =\left|\left\langle b,\frac{N\cosh\rho-e_0}{\sinh\rho}\right\rangle\right|
          =z/\sinh\rho\,.
\end{equation*}
Indeed, the projection fixes the common subspace, and in the remaining dimension its length factor is the cosine of the angle between the normal lines. For coincident hyperplanes the factor is one. Dividing by~$\sinh^n\rho$ now gives the area element of~$\omega$. In~\eqref{eq:ideal} the terms from differentiating the denominator contribute nothing to the squared length, since~$e_0+\omega$ is null and orthogonal to~$d\omega$. Thus the map from~$\omega$ to~$\Omega_w$ multiplies lengths by~$(-\langle w,e_0+\omega\rangle)^{-1}$, and
\begin{equation}\label{eq:Jac}
      d\Omega_w=\frac{z\det_g\mathrm{II}\,dV_g}
      {\sinh^{n+1}\rho\,(-\langle w,e_0+\omega\rangle)^n}\,.
\end{equation}
The positive Jacobian makes~$\theta\mapsto\Omega_w$ a local diffeomorphism. The domain is compact, so the image is closed as well as open. As the target is connected, the map is surjective and proper, hence a covering. The domain is connected, and the target is simply connected since~$n\ge2$, so the covering is a diffeomorphism.

\emph{The integral along the ray.}
Write~$d=L_w$ and~$l=-\langle\partial_\rho N,w\rangle$. Decompose~$w$ along~$N$, $\partial_\rho N$ and their positive definite orthogonal complement. Since~$\langle w,w\rangle=-1$, we have~$d^2-l^2\ge1$, hence~$d>|l|$. Apply~\eqref{eq:ambient} to the fixed vector~$w+t e_0$. Only after computing the derivatives of the height do we substitute~$\tau=t\sinh\rho$ at each point. The matrix~$T$ and the scalar~$d_{z_w+t z}$ become, respectively,
\begin{equation*}
       (d+\tau\coth\rho)I,\qquad
               d_\tau=\sqrt{d^2+2l\tau+\tau^2}\,.
\end{equation*}
Indeed, the square of the scalar is~$1+\langle w+t e_0,w+t e_0\rangle+(d+t\cosh\rho)^2$, and~$l\sinh\rho=d\cosh\rho+\langle e_0,w\rangle$.

To integrate the degree~$n$ polynomial, we recover the numerator by repeated differentiation of a single reciprocal square root. Hold~$\rho$ fixed and regard~$d,l$ as independent. Start with
\begin{equation}\label{eq:intstart}
    \int_0^\infty \frac{d+\tau\coth\rho}{d_\tau^3}\,d\tau
                             =\frac{1+\coth\rho}{d+l}\,.
\end{equation}
The substitution~$\tau\mapsto d^2/\tau$ equates the integrals of~$d/d_\tau^3$ and~$\tau/d_\tau^3$. Their sum is~$2/(d+l)$, since the derivative of~$(\tau-d)/d_\tau$ is~$(d+l)(d+\tau)/d_\tau^3$. This proves~\eqref{eq:intstart}.

The integrand in~\eqref{eq:intstart} is~$-(\partial_d+\coth\rho\,\partial_l)d_\tau^{-1}$. More generally,
\begin{equation*}
 (\partial_d+\coth\rho\,\partial_l)^n d_\tau^{-1}
   =(-1)^n(2n-1)!!\,
      \frac{\mathcal P_n((d+\tau\coth\rho)I,d_\tau)}{d_\tau^{2n+1}}\,.
\end{equation*}
Indeed, take the coefficient of~$v^n$ in~$(d_\tau^2+2(d+\tau\coth\rho)v+v^2)^{-1/2}$ and multiply by~$n!$. Choosing~$k$ quadratic terms and~$n-2k$ linear terms gives the numerical coefficient
\begin{equation*}
       (-1)^{n-k}\frac{n!(2n-2k-1)!!}{2^k k!(n-2k)!}
                     =(-1)^n(2n-1)!!\binom n{2k}c_k\,,
\end{equation*}
where the double factorial denotes the product of positive integers of the indicated parity up to its argument. Differentiating~\eqref{eq:intstart} another~$n-1$ times in the same direction yields
\begin{equation*}
 \int_0^\infty \frac{\mathcal P_n((d+\tau\coth\rho)I,d_\tau)}
                         {d_\tau^{2n+1}}\,d\tau
   =\frac{(n-1)!}{(2n-1)!!}
                   \left(\frac{1+\coth\rho}{d+l}\right)^n\,.
\end{equation*}
Differentiation under the integral is valid on compact subsets of~$d>|l|$. For~$d,l$ in any such compact set the denominator stays positive, and the integrand in~\eqref{eq:intstart} and its derivatives of each fixed order are uniformly~$O(\tau^{-2})$ at infinity.

Since~$N+\partial_\rho N=e^\rho(e_0+\omega)$,
\begin{equation*}
       \frac{1+\coth\rho}{d+l}
           =\frac{1}{\sinh\rho\,(-\langle w,e_0+\omega\rangle)}\,.
\end{equation*}
The factor from~$dt$ is~$1/\sinh\rho$. For the constant, the half-integer gamma values give
\begin{equation*}
 \frac{C_n(n-1)!}{(2n-1)!!}
   =\frac{\Gamma((n+1)/2)}{2\pi^{(n+1)/2}}=\frac{1}{|S^n|}\,.
\end{equation*}
Thus integrating~\eqref{eq:sphmass} against~$z\,dt\,dV_g$ gives~\eqref{eq:Jac} divided by~$|S^n|$, proving~\eqref{eq:normalmass}.
\end{proof}

\section{Admissible heights}\label{sec:branch}

We need a class of heights on which~$\mathcal A$ in~\eqref{eq:div} is positive definite and the density has a prescribed lower bound. The case of interest is~$\mathcal M\ge0$. We also allow a positive lower bound~$\epsilon$ because the argument in Section~\ref{sec:lower} requires compactness at fixed~$\epsilon>0$ before passing to zero.

From here through Section~\ref{sec:lower}, $p$ denotes a point of the sphere or its local coordinates. The original interior point is already encoded in~$e_0$. In Sections~\ref{sec:branch}--\ref{sec:obstacle} write~$h$ for the height, $H$ for~$\nabla_g^2h$, and set~$s=h$ and~$d=d_h$ in~\eqref{eq:intr}--\eqref{eq:sphmass}. We call the data~$(h,dh,H)$ \emph{admissible with density lower bound~$\epsilon$} if
\begin{equation}\label{eq:branch}
        (T,d)\in\Gamma_n,\qquad
             \mathcal P_n(T,d)\ge\frac{\epsilon}{\gamma}d^{2n+1}\,.
\end{equation}
An unspecified lower bound means~$\epsilon=0$. We call admissible data \emph{strictly admissible} when the inequality in~\eqref{eq:branch} is strict. Then~$\mathcal P_n>0$, so~$(T,d)\in\Gamma_n^\circ$. For example, each~$z_w$ with~$w\in\mathbb H^{n+1}$ is strictly admissible for lower bound zero by~\eqref{eq:ambient} and~$\alpha<1$.

In dimension three, \eqref{eq:branch} is equivalent to~$T>0$ and~$\det T-(d^2/5)\tr T\ge(\epsilon/\gamma)d^7$. Necessity follows from Lemma~\ref{lem:strict}. Conversely, divide~$\det T\ge(d^2/5)\tr T$ by any one eigenvalue. Since the trace exceeds that eigenvalue, the product of the other two exceeds~$d^2/5$. Thus
\begin{equation*}
   \mathcal P_3(T+tI,d)=t^3+(\tr T)t^2+
            \big(\sigma_2(T)-3d^2/5\big)t+\det T-(d^2/5)\tr T
\end{equation*}
is strictly positive for every~$t>0$, which puts~$(T,d)$ in~$\Gamma_3$ by~\eqref{eq:cone}.

\subsection{Convexity and strict inequalities}

\begin{lemma}\label{lem:branch}
At each point, \eqref{eq:branch} is a closed convex condition on~$(h,dh,H)$. If two admissible triples have different first-order data~$(h,dh)$, every point of the open segment between them is strictly admissible. Adding any nonzero positive semidefinite matrix to an admissible Hessian also gives strict admissibility. At admissible triples the derivative of the density with respect to the Hessian is positive definite, and
\begin{equation}\label{eq:detup}
   0\le\mathcal M\le\frac{\gamma\det T}{d^{2n+1}}\,.
\end{equation}
\end{lemma}

\begin{proof}
First treat~$d>0$ as an independent variable. Take the~$n$th root on both sides of the inequality in~\eqref{eq:branch}. The left side is concave by Lemma~\ref{lem:cone} and the right side is a nonnegative multiple of~$d^{2+1/n}$. Thus the constraint is jointly convex in~$(T,d)$ and relatively closed for~$d>0$. Reducing~$d$ to a smaller positive value gives a strict inequality by Section~\ref{sub:rollback}. The comparison~$\mathcal P_n(T,d)\le\mathcal P_n(T,0)=\det T$ gives~\eqref{eq:detup}.

Now~$d_h$ is the length of~$(1,h,\nabla_g h)$. Since the first component is fixed at one, distinct first-order data cannot give positively proportional vectors. Thus~$d_h$ is strictly convex in~$(h,dh)$. Along a segment of triples, $T$ varies linearly in~$(h,H)$ and~$d_h$ is at most the linear interpolation of the endpoint values, strictly less for distinct first-order data in the open segment. Joint convexity followed by reduction of~$d$ gives both segment assertions. Closedness follows by continuity.

At fixed first-order data, adding a nonzero positive semidefinite matrix to~$H$ adds a nonzero positive semidefinite matrix to~$T$. Paired with zero, every such increment belongs to~$\Gamma_n$, so the whole segment remains in the cone. Lemma~\ref{lem:strict} and the matrix derivative formula following its proof give~$\mathcal A>0$ along the segment. The density therefore increases strictly.
\end{proof}

For lower bound zero we also have a positive direction in the space of functions. Along~$h+t z$, $t>0$, the matrix increases by~$tL_{e_0}I$ by~\eqref{eq:ambient}, while the triangle inequality gives~$d_{h+t z}\le d_h+tL_{e_0}$. Lemma~\ref{lem:shift} therefore makes~$h+t z$ strictly admissible whenever~$h$ is admissible. In particular, $B(h)\ge0$ for smooth admissible~$h$ by the sign of the integrand in~\eqref{eq:sphB}.

\subsection{Inequalities linear in the Hessian}\label{sub:control}

We will take maxima, smooth heights and vary an upper obstacle, all without a uniform upper Hessian bound. We can pass the constraint through these operations more easily if every nonlinear term involves only first-order data. For this purpose we describe the set of admissible Hessians as an intersection of half-spaces.

At each~$p$, call a symmetric contravariant tensor~$C\ge0$ of order two with~$C:g=1$ a \emph{control}. The colon denotes full contraction. The controls form a compact set which includes singular matrices. For each control set
\begin{equation}\label{eq:phi}
       \phi(p,h,dh,C)=\inf\{C:H\mid H\text{ satisfies }\eqref{eq:branch}\}\,.
\end{equation}
The specified lower bound~$\epsilon$ is understood in~$\phi$. We say the constraint holds \emph{with relaxation~$t$}, $t\ge0$, if~$H+t g$ satisfies~\eqref{eq:branch} in place of~$H$. Equivalently,
\begin{equation}\label{eq:control}
              C:H\ge\phi(p,h,dh,C)-t\qquad\text{for every control }C\,.
\end{equation}
Indeed, $T>0$ bounds the admissible Hessians below by~$-h g$, and a sufficiently large positive multiple of~$g$ is admissible. Thus~$\phi$ is finite. The set of admissible Hessians is closed, convex and stable under addition of positive semidefinite matrices. Every nonzero linear functional separating a point from below must therefore be nonnegative on positive semidefinite matrices, and we can normalize the functional by~$C:g=1$. Separation gives~\eqref{eq:control}. We say the inequalities have \emph{margin~$\eta$} if they still hold after adding~$\eta>0$ to the right side.

\emph{Continuity even for singular controls.}
The function~$\phi$ is convex in~$(h,dh)$. Take nearly minimizing Hessians at both endpoints and use their convex combination in Lemma~\ref{lem:branch}. We claim that~$\phi$ is jointly continuous in position, first-order data, control and~$\epsilon\ge0$. For upper semicontinuity, add a small positive multiple of~$g$ to a nearly minimizing Hessian for the limit data. Strict admissibility persists for nearby data.

For lower semicontinuity the difficulty is that a control can lose rank, and the infimum need not be attained. In an orthonormal frame write
\begin{equation*}
   C:H=\tr(\mathrm{II}^{1/2} C\mathrm{II}^{1/2}T)-h\,.
\end{equation*}
Diagonalize~$\mathrm{II}^{1/2} C\mathrm{II}^{1/2}$. Replacing~$T$ by its diagonal part in this basis leaves the trace pairing unchanged. The replacement also preserves admissibility, since the diagonal part is the average of the conjugates by the diagonal sign matrices and the constraint on~$T$ is convex and orthogonally invariant. It suffices to minimize a weighted sum of~$n$ positive diagonal entries subject to~\eqref{eq:branch}. The weights are the ordered nonnegative eigenvalues of~$\mathrm{II}^{1/2} C\mathrm{II}^{1/2}$.

Index a convergent sequence of data by~$j$, leaving the limit unindexed. For each positive limiting weight the ratio of the corresponding weight to its limit tends to one. The remaining weights are nonnegative. Hence each weight is at least~$1-o(1)$ times its limit, with a common error for all~$n$ weights. To compare feasible diagonal entries without bounding them above, choose~$\beta_j\ge1$ tending to one such that
\begin{equation*}
        \beta_j d_j\ge d,\qquad
        \beta_j^n(\epsilon_j/\gamma_j)d_j^{2n+1}
                                  \ge(\epsilon/\gamma)d^{2n+1}\,.
\end{equation*}
The second inequality is automatic for~$\epsilon=0$. For~$\epsilon>0$ the two sides before rescaling have the same positive limit, so we can meet both inequalities for all large~$j$. Multiplying all diagonal entries feasible for the~$j$th data by~$\beta_j$ makes them feasible for the limit data. Indeed, apply homogeneity with scalar~$\beta_j d_j$ and then reduce~$\beta_j d_j$ to~$d$ if necessary. Thus each weighted sum for the~$j$th data is at least~$(1-o(1))/\beta_j$ times the infimum of the trace pairing for the limit data. Restoring the term~$-h$ proves lower semicontinuity.

\emph{Margins and equality.}
For fixed relaxation~$t$, a positive margin at a point is equivalent to strict admissibility of~$H+t g$. Under strict admissibility one may subtract a small positive multiple of~$g$ and retain admissibility. Conversely, if the smaller Hessian is admissible, adding back the positive multiple gives strict admissibility by Lemma~\ref{lem:branch}. Continuity and compactness of the controls give a uniform positive margin on compact sets for a smooth strictly admissible height at~$t=0$. If~\eqref{eq:control} holds for every control and equality holds for at least one, $H+t g$ lies on the boundary of the admissible set and the density computed with~$H+t g$ equals~$\epsilon$.

\subsection{The sign after removing the relaxation}\label{sub:relax}

When one of the inequalities in~\eqref{eq:control} is tight, we know the density at~$H+t g$. The variation of~$B_\epsilon$ involves the density at~$H$ itself. To compare the two densities, fix the geometry on our compact sphere and choose~$t_*>0$ so that, everywhere,
\begin{equation}\label{eq:tstar}
      t_*\|\mathrm{II}^{-1}\|\le\delta\,,
\end{equation}
with~$\delta$ from Lemma~\ref{lem:shift}. The choice is independent of the height, its first-order data and~$\epsilon$. Suppose~\eqref{eq:control} holds for some~$0\le t\le t_*$. Passing from~$H+t g$ back to~$H$ subtracts~$t\mathrm{II}^{-1}$ from the matrix in~\eqref{eq:Ts}. This positive semidefinite decrement has norm at most~$\delta d$ since~$d\ge1$.

If equality holds for one control, then the density computed with the original~$H$ satisfies
\begin{equation}\label{eq:relaxsign}
                                  \mathcal M-\epsilon\le0\,.
\end{equation}
At~$t=0$ we already have equality. For~$t>0$, suppose the original density were at least~$\epsilon$. The original polynomial value would be nonnegative, and~\eqref{eq:rollback} would put the original~$(T,d)$ in~$\Gamma_n$. The Hessian~$H$ would then be admissible. Adding~$t g$ would give strict admissibility by Lemma~\ref{lem:branch}, contrary to equality for a control. Thus~\eqref{eq:relaxsign} is strict for~$t>0$.

\section{Variation measures for semiconvex heights}\label{sec:weak}

Taking maxima can create corners, where Hessian minors may charge sets of volume zero. This matters in Section~\ref{sec:obstacle}. At zero relaxation we must show that the \emph{entire} measure representing the negative first variation of~$B_\epsilon$ vanishes wherever the greatest admissible height lies strictly below the obstacle.

\subsection{Local semiconvexity and second-order expansions}

A function is locally semiconvex if on each small coordinate ball it becomes convex after addition of a positive multiple of~$|p|^2$. For uniform local semiconvexity, on each such ball one multiple must work for the whole family. With common local bounds on values and semiconvexity, secant slopes give uniform Lipschitz bounds on interior compact sets.

These bounds persist locally under smooth changes of coordinates. Mollify first on a slightly larger ball. The gradients are uniformly bounded and the Hessians have a common lower bound. By the chain rule the new Hessian is a congruence of the old one plus terms linear in the first derivatives. On compact subsets this gives a common lower bound that passes to the limit.

By Alexandrov's theorem~\cite[Theorem~2.2]{PR}, locally semiconvex functions admit second-order Taylor expansions almost everywhere. With the factor~$1/2$ in the quadratic term, its matrix is the ordinary Hessian. The usual connection correction gives the covariant Hessian.

\subsection{Weighted Hessian minors}

A simple example explains why the weight and the minor must be treated together. For~$h(p)=|p_1|$, the distribution~$\partial_1^2h$ is twice area measure on~$p_1=0$. Weighting by~$(\partial_1 h)^2$ before passage to the limit gives a different factor. Indeed, for a smooth mollification in place of~$h$ the identity
\begin{equation*}
 (\partial_1 h)^2\partial_1^2 h=\partial_1\big((\partial_1 h)^3/3\big)
\end{equation*}
gives in the limit~$2/3$ times the same area measure, by the jump of the cubed derivative divided by three. For example, assigning the value zero to~$\partial_1h$ on~$\{p_1=0\}$ before multiplying would give the zero measure. Lemma~\ref{lem:weak} defines the weighted minor by continuity from smooth functions.

\begin{lemma}\label{lem:weak}
Let~$h$ be locally semiconvex, let~$a(p,h,\nabla h)$ be continuous in its arguments, and let~$I,J\subset\{1,\ldots,n\}$ be row and column sets of equal cardinality. There is a unique continuous extension from smooth heights of the locally finite signed measure
\begin{equation}\label{eq:minors}
          a(p,h,\nabla h)\det\big((\nabla^2h)_{I,J}\big)\,dp\,.
\end{equation}
We take the minor of order zero to be one. Here continuity means weak convergence against continuous compactly supported functions under locally uniform convergence of uniformly locally semiconvex heights, with locally uniform bounds on total variation. The weights may also vary, converging uniformly on compact sets.

The density of the absolutely continuous part is given almost everywhere by substitution of the second-order expansion in~\eqref{eq:minors}. For~$h$ locally of class~$C^{1,1}$ the entire measure is absolutely continuous. The same conclusions hold for minors of the covariant Hessian in smooth frames with the corresponding volume element.
\end{lemma}

\begin{proof}
We want a parametrization of the gradient graphs with uniformly bounded first derivatives even when the Hessians are unbounded above. A lower Hessian bound makes~$p\mapsto p+\delta\nabla h(p)$ strongly monotone in the smooth case for small~$\delta>0$. Using the image as parameter will bound the derivatives of \emph{both} coordinates of the graph.

\emph{Parametrizing the graph.}
First let~$h_j$ be smooth, uniformly locally semiconvex and converging locally uniformly to~$h$. Take a small closed ball inside the coordinate domain and a continuous test function~$\varphi$ supported in its interior. Fix~$\delta>0$ such that~$I+\delta\nabla^2 h_j\ge I/2$ on the ball, where~$I$ in the matrix inequality is the identity. For~$v\in\mathbb R^n$ put
\begin{equation}\label{eq:prox}
     P_j(v)=\argmin_p\left(\tfrac12|p|^2+\delta h_j(p)-v\cdot p\right)\,,
               \qquad Q_j(v)=\frac{v-P_j(v)}{\delta}\,,
\end{equation}
where we minimize over the closed ball. Strong convexity gives uniqueness and the estimate
\begin{equation*}
           (v-v')\cdot(P_j(v)-P_j(v'))\ge\tfrac12|P_j(v)-P_j(v')|^2\,.
\end{equation*}
Indeed, compare the objective for~$v$ at its minimizer and at the minimizer for~$v'$, then interchange the roles and add the two strong convexity inequalities. The argument uses only the segment between the minimizers, so also covers boundary points. Thus~$P_j$ is~$2$-Lipschitz and the~$Q_j$ have a common Lipschitz bound. By uniform convergence of the objectives on the ball for each~$v$ and uniqueness of the minimum, $P_j,Q_j$ converge to the corresponding~$P,Q$ for~$h$. The common Lipschitz bounds make convergence uniform on compact sets.

When~$P_j(v)$ is interior, $p=P_j(v)$ is the orientation-preserving inverse of~$v=p+\delta\nabla h_j(p)$ and~$Q_j(v)=\nabla h_j(p)$. Test~\eqref{eq:minors} against~$\varphi$ and change variables to~$v$. Up to the sign of the permutation that puts~$J$ followed by its complement in natural order, we obtain the integral of the~$n$-form
\begin{equation}\label{eq:wedge}
     a(P_j,h_j(P_j),Q_j)\,\varphi(P_j)
            \bigwedge_{i\in I}d(Q_j)_i\wedge
            \bigwedge_{k\notin J}d(P_j)_k\,.
\end{equation}
Within each wedge we use increasing index order. In~$p$ coordinates the factors~$dp_k$ occupy all columns outside~$J$, leaving precisely the desired minor. We can integrate over all~$v$ since~$\varphi(P_j)=0$ at boundary minimizers. The gradient bound on the support of~$\varphi$ confines the integral to a common bounded set of parameters~$v$. The common Lipschitz bounds for~$P_j,Q_j$ give a uniform~$L^\infty$ bound for the coefficients of the wedge product in~\eqref{eq:wedge}. With the support of~$\varphi$ in any fixed interior compact set, the resulting estimate by a constant times~$\|\varphi\|_\infty$ gives the local total variation bound.

\emph{Continuity of the wedge products.}
For functions converging locally uniformly with common local Lipschitz bounds, the wedge products of their differentials converge in distributions to the corresponding wedge products for the limits. Induct on the number of factors using
\begin{equation*}
          df_1\wedge\cdots\wedge df_k
                  =d\big(f_1\,df_2\wedge\cdots\wedge df_k\big)\,.
\end{equation*}
Move the exterior derivative to a smooth test form and use uniform convergence of the first factor and weak convergence for the shorter wedge. The local uniform~$L^\infty$ bounds at each order allow continuous test coefficients by approximation. The differential identity itself holds for Lipschitz functions by mollification, since the mollified weak first derivatives converge locally in every finite~$L^p$ norm.

The integrals in~\eqref{eq:wedge} therefore converge to the integral with~$P,Q$, also when the weights converge uniformly on compact sets. The limit depends only on~$h$ for a given weight. Every locally semiconvex function admits smooth approximations with a common semiconvexity bound by convolution on a smaller ball. The same approximations on overlaps show independence of the ball and~$\delta$, giving existence and uniqueness of the measure.

For a sequence of semiconvex heights one can now use~\eqref{eq:prox} and the limiting wedge formula directly. Whenever~$P_j(v)$ lies in the support of~$\varphi$, compare the objective there with its value after a short displacement in any unit direction. Taking difference quotients shows that~$|Q_j(v)|$ is bounded by the local Lipschitz bound for~$h_j$. Thus the support and convergence arguments apply without smoothness.

\emph{Identifying the density.}
At a point~$p_0$ of second-order expansion we have, uniformly for~$v$ in every fixed ball,
\begin{equation*}
 \frac{h(p_0+\rho v)-h(p_0)-\rho\nabla h(p_0)\cdot v}{\rho^2}
           \ \longrightarrow\ \tfrac12 v^{\mathsf T}\nabla^2h(p_0)v
                           \qquad(\rho\downarrow0)\,.
\end{equation*}
The rescaled functions have a common semiconvexity bound. Pull the measure back under~$p=p_0+\rho v$ and divide by~$\rho^n$. The minor becomes exactly the Hessian minor of the function on the left. In the weight, the position is~$p_0+\rho v$, the value is the original height there, and the gradient is~$\nabla h(p_0)$ plus~$\rho$ times the gradient of the rescaled function. This change of variables holds first for smooth heights and then by smooth approximation at fixed~$\rho$, keeping the affine subtraction fixed.

On compact sets of~$v$ and of the rescaled first-order data, the weights converge uniformly to~$a(p_0,h(p_0),\nabla h(p_0))$. By the continuity just proved, the rescaled measures converge weakly to the constant density measure given by the quadratic limit. The Lebesgue differentiation theorem for measures now identifies the absolutely continuous part almost everywhere. If~$h$ is locally~$C^{1,1}$, the Hessians of its mollifications are locally uniformly bounded and converge almost everywhere, so there is no singular part.

In a smooth frame, the covariant Hessian is a congruence of the ordinary Hessian plus a smooth function of position and first-order data. Determinant expansion and the Cauchy--Binet formula reduce each minor with its volume element to a finite sum of terms of the form~\eqref{eq:minors}. The change of coordinates formula for smooth functions passes to the limit by continuity.
\end{proof}

With weight one, the minors of order one are the components of the distributional Hessian. Its singular part is a positive semidefinite matrix measure. Indeed, adding a suitable quadratic makes the function convex locally, and convex mollifications give a nonnegative distributional Hessian. Subtracting the quadratic leaves the singular part unchanged. Henceforth~\eqref{eq:minors} denotes the full measure, including its singular part, even when written as a density times a volume element.

\subsection{Extending the functional and differentiating in parameters}\label{sub:parameters}

The later variation arguments require two kinds of comparison. An affine change of height with smooth parameter dependence allows repeated differentiation. Between two nonsmooth heights we will use an integral along the segment joining them.

\begin{lemma}\label{lem:parameters}
Under uniform convergence on~$S^n$ with uniform local semiconvexity, $B_\epsilon$ extends continuously to locally semiconvex heights. The expressions~$\mathcal M[h]\,dV_g$, $\mathcal A\,dV_g$ and, for fixed smooth~$k$, $\mathcal M'_h[k]\,dV_g$ extend to measures continuous for weak convergence against test functions. If we multiply the height by a positive scalar and add a smooth function, both depending smoothly on finitely many parameters, the resulting value of~$B_\epsilon$ is smooth in the parameters. Under the same convergence of heights, parameter derivatives of every fixed order converge locally uniformly.

For any two locally semiconvex heights~$h,k$,
\begin{equation}\label{eq:line}
 B_\epsilon(k)-B_\epsilon(h)
    =-\int_0^1\int(k-h)\big(\mathcal M[(1-t)h+t k]-\epsilon\big)\,dV_g\,dt\,.
\end{equation}
\end{lemma}

\begin{proof}
Expand the densities, the second-order coefficients and the linearization in a smooth direction in Hessian minors. For example, to form~$\det_g(\mathrm{II})\mathcal P_n(T,d_h)$, take the coefficient of~$t^{2k}$ in~$\det_g(W_h+t\,\mathrm{II})$, multiply by~$c_k d_h^{2k}$ and sum over~$k$ as in~\eqref{eq:pol}. Expanding by the rows and columns taken from the Hessian in~$W_h$ leaves coefficients depending only on position and first-order data. Differentiation in the Hessian lowers the order of the minors by one. Thus Lemma~\ref{lem:weak} applies to each term.

For~\eqref{eq:sphB} we may integrate in~$t$ in each coefficient before applying Lemma~\ref{lem:weak}. On bounded sets of first-order data the denominator is bounded away from zero for bounded~$t$. At infinity the matrix entries grow at most linearly, the numerator coefficients are~$O(t^n)$ and the denominator is comparable to~$t^{2n+1}$. The bound~$O((1+t)^{-n-1})$ is uniform in position and on bounded sets of first-order data. It persists after any fixed number of differentiations in those data. The integrated coefficients are therefore smooth.

The scalar multiplier is independent of position, so the transformed Hessian is a positive multiple of the original Hessian plus a smooth matrix. After expansion in minors of the original Hessian, only the coefficients depend on the parameters. For a semiconvex height we may differentiate those coefficients in the integral of~\eqref{eq:wedge}. The same bounds and Lemma~\ref{lem:weak} apply to the differentiated coefficients. Allowing the parameters to vary along any convergent sequence gives uniform convergence on compact parameter sets.

For~\eqref{eq:line}, approximate both endpoints by smooth heights. On the compact sphere, mollify in finitely many charts and combine the approximations by a smooth partition of unity. The differentiated partition functions multiply bounded values and first derivatives, so the semiconvexity bounds are uniform. Integrate~\eqref{eq:sphDB} with the linear correction from~\eqref{eq:sphB} along the segment between the smooth endpoints. Convex combinations retain a common semiconvexity bound. By Lemma~\ref{lem:weak} the inner integral in~\eqref{eq:line} is continuous in~$t$ and the approximating integrals converge uniformly for~$0\le t\le1$, as one sees by letting~$t$ vary along any convergent sequence. Passing to the limit proves~\eqref{eq:line}.
\end{proof}

In~\eqref{eq:line} all gradient-dependent weights belong inside the extension of Lemma~\ref{lem:weak}. The additional factor~$k-h$ is continuous and can be paired directly with the extended measure.

\section{The greatest height below an obstacle}\label{sec:obstacle}

Suppose a proposed height~$v$ satisfies the second-order constraint only after a small relaxation. We would like to replace~$v$ by an admissible height below~$v$ without increasing~$B_\epsilon$. Why might lowering a height help, given the minus sign in~\eqref{eq:sphDB}?

For each relaxation~$t$ consider the pointwise greatest height~$h_t$ below~$v$. As~$t$ grows, $h_t$ can only rise. Where~$h_t=v$, no further rise is possible. Where~$h_t<v$, maximality suggests that some control must be tight, giving~$\mathcal M[h_t]-\epsilon\le0$ by~\eqref{eq:relaxsign}. Thus an increase in~$t$ should increase~$B_\epsilon(h_t)$ or leave the value unchanged. We must justify this reasoning for the singular part of the variation measure as well, while the contact set itself varies.

Fix~$\epsilon\ge0$. For locally semiconvex heights we impose~\eqref{eq:control} at almost every point of second-order expansion, with a common null exceptional set for all controls. Choose~$t_*$ as in~\eqref{eq:tstar}.

\begin{proposition}\label{prop:obstacle}
Suppose~$0\le t_0\le t_1\le t_*$ and the obstacle~$v$ is locally semiconvex. Suppose there is a locally semiconvex~$k\le v$ satisfying~\eqref{eq:control} with a uniform positive margin at relaxation~$t_0$. For every~$t\in[t_0,t_1]$ there exists a greatest locally semiconvex height~$h_t\le v$ satisfying the constraint at relaxation~$t$. Moreover,
\begin{equation}\label{eq:obcomp}
                        B_\epsilon(h_{t_0})\le B_\epsilon(h_{t_1})\,.
\end{equation}
If~$v$ itself satisfies the constraint at relaxation~$t_1$, the right side equals~$B_\epsilon(v)$. If~$t_0=0$, we also have the measure identity
\begin{equation}\label{eq:support}
                \big(\mathcal M[h_0]-\epsilon\big)\,dV_g=0
                               \quad\text{on }\{h_0<v\}\,.
\end{equation}
\end{proposition}

The lower height~$k$ may touch~$v$. We need a strict margin in the second-order inequalities. After constructing~$h_t$ we will use the graph coordinates of Lemma~\ref{lem:weak} to locate the variation measure and estimate the right difference quotients.

\subsection{Smoothing, compactness and maxima}\label{sub:compact}

\begin{lemma}\label{lem:compact}
The following properties hold for locally semiconvex heights satisfying~\eqref{eq:control}.
\begin{enumerate}
 \item If~\eqref{eq:control} holds with~$\eta\ge0$ added to the right side, there are smooth uniform approximations on the sphere for which the inequalities hold with~$\eta-o(1)$ added, uniformly in position and control.
 \item Common upper bounds on~$|h|$ and~$t$ give a common Lipschitz bound and uniform local semiconvexity. Under locally uniform convergence of the heights and convergence of the relaxations, the limit satisfies the corresponding constraint. A smooth function touching such a height from above satisfies the constraint at the point of contact.
 \item Given a continuous obstacle~$v$, if some~$k\le v$ satisfies the constraint, there is a greatest such height below~$v$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Smoothing without an upper Hessian bound.}
To average heights in a chart, fix a nonzero positive semidefinite matrix~$C$ with constant components. Apply~\eqref{eq:control} to~$C/(C:g)$, multiply by~$C:g$ and move the connection term to the right. With~$\Gamma$ denoting the connection coefficients in the chart, the ordinary Hessian now has constant coefficients in the inequality
\begin{equation}\label{eq:constant}
 C:\nabla^2h\ge
    (C:g)\big(\phi(p,h,dh,C/(C:g))-t\big)+dh(C:\Gamma)\,.
\end{equation}
The singular part of the ordinary Hessian is positive semidefinite by the discussion after Lemma~\ref{lem:weak}, so~\eqref{eq:constant} holds in distributions. Its right side is convex in~$(h,dh)$. Thus for heights satisfying a common inequality with bounded first derivatives, we can average the left side in distributions and use Jensen's inequality on the right.

For a global approximation average~$h\circ F$ over rotations~$F$ of the round sphere. The volume induced on the rotation group by the matrix space, normalized to mass one, is invariant under left and right multiplication. Use smooth nonnegative probability kernels with supports shrinking to the identity. The averages converge uniformly to~$h$ and are smooth. Indeed, locally we can write a variable point as a rotation of a fixed point, with the rotation depending smoothly on the variable point. A change of variables on the group transfers differentiation to the kernel.

The rotations need not preserve~$g$. To see why the error is small, start with any control~$C$ at~$p$. In the covariant Hessian of~$h\circ F$, the part containing the Hessian of~$h$ pairs that Hessian at~$F(p)$ with~$dF\,C\,dF^{\mathsf T}$. Normalize by the~$g$-trace at~$F(p)$ and use~\eqref{eq:control} there. As~$F$ tends to the identity the trace tends uniformly to one, and in local frames the normalized control differs from~$C$ by~$o(1)$ uniformly over all controls. The remaining term pairs~$dh$ with the covariant second derivative of~$F$ and tends uniformly to zero. Bounded first-order data and continuity of~$\phi$ now give~\eqref{eq:control} for~$h\circ F$ with loss of margin tending to zero. The exceptional set pulls back to a null set for each~$F$, so we may average the distributional inequalities~\eqref{eq:constant} and use convexity. The averages are uniformly locally semiconvex since the rotations and their inverses tend smoothly to the identity.

\emph{Bounds in terms of the height.}
For a smooth height, the matrix~$T$ computed with relaxation~$t$ is positive definite. Hence~$\nabla_g^2 h\ge-(h+t)g$. Along any unit-speed~$g$-geodesic from time zero to time one,
\begin{equation*}
    h(1)\ge h(0)+h'(0)-\tfrac12(\|h\|_\infty+t)\,.
\end{equation*}
The compact manifold is complete. Choosing the initial direction along the gradient bounds~$|\nabla_g h|$ in terms of~$\|h\|_\infty$ and~$t$. Returning to the covariant Hessian bound now gives uniform local semiconvexity in ordinary coordinates. For a semiconvex height use the smooth approximations with loss of margin less than one, increasing the relaxation by at most one. The smooth estimates are independent of the original Lipschitz constant and pass to the limit.

\emph{Limits and contact from above.}
After adding a common quadratic locally we have locally uniform convergence of convex functions. At points of differentiability of all the functions and the limit, the gradients converge by the upper and lower secant slope bounds. Pass to the limit on the right of~\eqref{eq:constant} by bounded convergence and on the left in distributions. Taking the absolutely continuous part gives the inequality almost everywhere. A countable dense family of constant matrices, followed by normalization and continuity in the control, gives the assertion outside one null set.

For a smooth function touching from above, add a small positive multiple of the squared coordinate distance from the contact point to make the contact strict. On a small closed ball maximize each smooth approximation of the height minus the modified test function. The maximizers converge to the contact point and eventually lie in the interior. There the gradients agree and the test Hessian dominates the approximating Hessian. Use~$C\ge0$ and continuity of the right side of~\eqref{eq:control}, first passing to the limit in the approximations and then removing the added quadratic.

\emph{Taking maxima.}
The maximum of two heights satisfying the constraint also satisfies the constraint. Adding a common quadratic gives semiconvexity. At almost every point of the equality set both second-order expansions exist and the set has density one. A nonzero leading linear or quadratic term in the difference of the expansions would give a cone of directions in which the heights differ at all sufficiently small positive distances, contradicting density one. Thus the expansions agree there. Taking the maximum of the two remainders preserves the common expansion.

We can thus replace any competitor by its maximum with~$k$ and restrict attention to heights between~$k$ and~$v$. The bounds and closure just proved give compactness in the uniform norm by Arzel\`a--Ascoli. Choose a height maximizing the integral against~$dV_g$. If another competitor were larger somewhere, the maximum of the two would give a strictly larger integral, a contradiction.
\end{proof}

\subsection{The measure off the contact set}\label{sub:project}

\begin{proof}[Proof of Proposition~\ref{prop:obstacle}]
Lemma~\ref{lem:compact} gives the greatest height~$h_t$. Increasing~$t$ enlarges the class of competitors, so~$h_t$ is nondecreasing. We will also need a bound on how fast~$h_t$ can rise. Let~$\eta>0$ be the margin for~$k$ at~$t_0$. For~$t'>t$, mixing~$h_{t'}$ with~$k$ offsets the excess relaxation~$t'-t$. Convexity in~\eqref{eq:control} gives
\begin{equation}\label{eq:timebound}
    \frac{\eta h_{t'}+(t'-t)k}{\eta+t'-t}\le h_t,\qquad
     0\le h_{t'}-h_t\le(t'-t)\|v-k\|_\infty/\eta\,.
\end{equation}
Indeed, the combination on the left satisfies the constraint at relaxation~$t$ and lies below~$v$. The second inequality follows by rearranging and using~$k\le h_t\le v$. Lemma~\ref{lem:compact}(2) gives common local semiconvexity and first derivative bounds for the heights~$h_t$ and their convex combinations, uniformly over~$t\in[t_0,t_1]$.

\emph{Representing the full measure on the graph.}
We will show that the density computed with the relaxed Hessian equals~$\epsilon$ off the contact set, in the sense of measures. The ordinary Hessian at almost every point sees only the absolutely continuous part. In the graph coordinates from Lemma~\ref{lem:weak}, even mass concentrated on a set of zero volume can be represented by a bounded density.

Work on a small closed coordinate ball as in~\eqref{eq:prox}. Choose~$\delta$ there for the common semiconvexity bound from Lemma~\ref{lem:compact}(2) with~$|h|\le1+\|k\|_\infty+\|v\|_\infty$ and relaxation at most~$t_*$. We have allowed an extra unit in the height bound to include the smooth approximations below. Use~$y$ as the graph parameter and~$P,Q$ as the minimizing point and gradient coordinate for a height~$h$. We work where~$p=P(y)$ is interior. Taking the supremum over the closed ball gives the convex function
\begin{equation*}
          y\longmapsto\sup_{p'}\big(y\cdot p'-|p'|^2/2-\delta h(p')\big)\,.
\end{equation*}
The gradient of the supremum is~$P(y)$. Indeed, evaluating at the old maximizer gives a lower bound for the increment from~$y$ to~$y+\xi$, and evaluating at the new maximizer gives an upper bound. The two bounds are~$P(y)\cdot\xi$ and~$P(y+\xi)\cdot\xi$. Continuity of~$P$ gives differentiability. The Lipschitz map~$P$ is differentiable almost everywhere by Rademacher's theorem~\cite[Theorem~1.19]{PR}. Its derivative~$DP$ represents the distributional Hessian of the convex function and is symmetric positive semidefinite almost everywhere.

Write~$\mathcal M[h,H+a g]$ for the density obtained by adding~$a g$ to the covariant Hessian only. We need a formula for the measure
\begin{equation}\label{eq:shiftedmeasure}
             \big(\mathcal M[h,H+a g]-\epsilon\big)\,dV_g
\end{equation}
that survives even when~$DP$ is singular. Fix~$p=P(y)$ and use~$h(p),Q(y)$ as first-order data. In the slots for the coordinate derivatives we use~$Q(y)$ even when~$h$ is not differentiable at~$P(y)$. For a positive definite matrix~$U$, form the two expressions
\begin{equation}\label{eq:graphdensity}
  H=\frac{U^{-1}-I}{\delta}-\sum_i Q_i(y)\Gamma^i(p),\qquad
   \det U\sqrt{\det g(p)}\big(\mathcal M[h,H+a g]-\epsilon\big)\,,
\end{equation}
where~$\Gamma^i$ are the matrices of connection coefficients. For smooth~$h$, taking~$U=DP=(I+\delta\nabla^2 h)^{-1}$ gives the covariant Hessian in the first expression and the density with respect to~$dy$ in the second. The factor~$\det U$ is the Jacobian from graph parameter to base point.

The second expression in~\eqref{eq:graphdensity} is a polynomial in~$U$ and~$a$. In fact, each minor of~$U^{-1}$ multiplied by~$\det U$ is a signed complementary minor of~$U$. Thus we can evaluate the polynomial at~$U=DP(y)$ even if we cannot form the inverse in the first expression. We call the result the graph density. Its product with~$dy$, pushed forward by~$P$, gives~\eqref{eq:shiftedmeasure} in the interior of the ball.

To justify the pushforward and the convergence we will use below, expand the polynomial as a linear combination of minors of~$U$. For heights converging locally uniformly with a common semiconvexity bound and with converging~$a$, the coefficients converge uniformly on compact parameter sets. After substitution of~$DP$, the wedge argument for~\eqref{eq:wedge} gives a common local~$L^\infty$ bound and convergence against smooth compactly supported tests. The common~$L^\infty$ bound on each compact set extends convergence by approximation to every compactly supported~$L^1(dy)$ test. For a test~$\varphi$ supported in the interior of the coordinate ball, the factors~$\varphi(P(y))$ converge uniformly and have common bounded support, as in Lemma~\ref{lem:weak}. Smooth approximation now proves the pushforward assertion.

\emph{Signs on the graph.}
For each~$t\in[t_0,t_1]$ consider any locally semiconvex height~$h$ with~$k\le h\le v$ satisfying the constraint at relaxation~$t$. This includes every height on the segment from~$h_{t'}$ to~$h_t$ for~$t_0\le t'\le t$. The graph density has the following properties almost everywhere.
\begin{enumerate}
 \item For~$a\ge t$ the density is nonnegative and nondecreasing in~$a$.
 \item The graph density at~$a=0$ is at most the graph density at~$a=t$.
\end{enumerate}
For smooth heights the first assertion follows from Lemma~\ref{lem:branch}. For the second we need only consider~$\mathcal M[h]\ge\epsilon$. As in Section~\ref{sub:relax}, \eqref{eq:rollback} then puts the original matrix on the admissible branch, where increasing the Hessian can only increase the density.

To carry the signs through smooth approximation, we must retain the same relaxation~$t$. Since~$t\ge t_0$, $k$ still has margin~$\eta$ at~$t$. For~$0<\lambda<1$, convexity gives~$(1-\lambda)h+\lambda k$ margin~$\lambda\eta$ at~$t$. Use Lemma~\ref{lem:compact} to smooth the combination with loss less than~$\lambda\eta/2$ and uniform error less than~$\lambda$. Let~$\lambda\downarrow0$. To prove the two sign properties we need only preserve the constraint at~$t$. The approximations may exceed~$v$. Their values and relaxations obey the bounds used in choosing~$\delta$, so the same graph parameter works throughout. Convergence against nonnegative tests passes both assertions to the limit. Use a common exceptional set for~$a=0,t$ and for~$a$ equal to~$t$ plus a nonnegative rational, then use polynomial continuity in~$a$.

\emph{Why the graph density vanishes away from contact.}
Take~$h=h_t$ and fix~$y$ where~$P$ is differentiable with~$DP(y)$ symmetric positive semidefinite, both sign properties hold, and~$p=P(y)$ is interior with~$h_t(p)<v(p)$. If the graph density were positive at~$a=t$, we would like to touch~$h_t$ from below at~$p$ with a quadratic strictly admissible at relaxation~$t$. We could then raise that quadratic slightly, contradicting maximality of~$h_t$.

For the quadratic we need an invertible matrix in~\eqref{eq:graphdensity}. Put
\begin{equation*}
                 U=DP(y)+\sigma I,\qquad \sigma>0\,.
\end{equation*}
To show that the resulting~$H+t g$ is strictly admissible, we need to locate the branch as well as check the density. We will start at a large shift where the branch is known and keep the density above~$\epsilon$ all the way down to~$t$. Positivity of~$U^{-1}$ gives a lower bound independent of~$\sigma$,
\begin{equation*}
               H\ge -\frac{I}{\delta}-\sum_i Q_i(y)\Gamma^i(p)\,.
\end{equation*}
Keep~$p,h_t(p),Q(y)$ fixed. Choose~$a_0>t$ so that the right side of this lower bound plus~$a_0g$ is strictly admissible. Such a choice is possible since sufficiently large multiples of~$g$ are strictly admissible for fixed first-order data and adding a positive semidefinite matrix preserves strict admissibility. Thus~$H+a_0g$ is strictly admissible for \emph{every}~$\sigma>0$.

At~$U=DP(y)$ the polynomial in the second expression of~\eqref{eq:graphdensity} is bounded below on~$[t,a_0]$ by its positive value at~$t$, by the first sign property. As~$\sigma\downarrow0$ the polynomials for~$DP(y)+\sigma I$ converge uniformly on this fixed interval. Now fix~$\sigma>0$ so small that positivity holds throughout the interval. Dividing by~$\det U\sqrt{\det g(p)}>0$ gives
\begin{equation*}
             \mathcal M[h_t,H+a g]>\epsilon
                          \qquad(t\le a\le a_0)\,.
\end{equation*}
In particular~$\mathcal P_n$ stays positive as~$a$ decreases from~$a_0$ to~$t$. At~$a_0$ we already know the branch. The component characterization in Section~\ref{sub:cone} keeps the pair in~$\Gamma_n^\circ$ all the way to~$t$. This proves strict admissibility of~$H+t g$.

\emph{Constructing the lower quadratic.}
The same~$U$ gives an upper quadratic bound for the supremum function with gradient~$P$. Integrate that gradient from~$y$ to~$y+\xi$. By differentiability at~$y$, for all sufficiently small~$\xi$ the increment satisfies
\begin{equation*}
 \begin{aligned}
   \int_0^1 P(y+\lambda\xi)\cdot\xi\,d\lambda
     &=p\cdot\xi+\tfrac12\xi^{\mathsf T}DP(y)\xi+o(|\xi|^2)\\
     &\le p\cdot\xi+\tfrac12\xi^{\mathsf T}U\xi\,.
 \end{aligned}
\end{equation*}
Here~$U-DP(y)=\sigma I$ absorbs the remainder once its absolute value is at most~$\sigma|\xi|^2/2$. In the supremum at~$y+\xi$ insert~$p'$ and at~$y$ use the maximizer~$p$. Subtraction gives
\begin{equation*}
 \delta\big(h_t(p')-h_t(p)\big)
 \ge (y-p)\cdot(p'-p)-\tfrac12|p'-p|^2
           +\xi\cdot(p'-p)-\tfrac12\xi^{\mathsf T}U\xi\,.
\end{equation*}
Only now shrink the neighborhood of~$p$ so that~$\xi=U^{-1}(p'-p)$ lies in the range of the expansion. With~$\xi=U^{-1}(p'-p)$ the last two terms combine into~$(p'-p)^{\mathsf T}U^{-1}(p'-p)/2$. Using~$y-p=\delta Q(y)$ gives
\begin{equation*}
 h_t(p')\ge h_t(p)+Q(y)\cdot(p'-p)
             +\frac{(p'-p)^{\mathsf T}(U^{-1}-I)(p'-p)}{2\delta}\,.
\end{equation*}
At~$p$ the quadratic on the right has covariant Hessian~$H$ from~\eqref{eq:graphdensity}. Subtract a sufficiently small positive multiple of~$|p'-p|^2$ to retain strict admissibility at~$p$ with relaxation~$t$ and to separate the quadratic from~$h_t$ away from~$p$. By continuity in~\eqref{eq:control} and compactness of the controls there is a small closed ball about~$p$ on which the margin stays positive and~$h_t<v$. The modified quadratic is strictly below~$h_t$ on the boundary and strictly below~$v$ throughout the ball. Raise the quadratic by a small constant preserving both strict gaps and the positive margin. Taking the maximum with~$h_t$ inside the ball gives a height equal to~$h_t$ near the boundary and strictly greater at~$p$, contradicting maximality by Lemma~\ref{lem:compact} and its proof.

The graph density for~$h=h_t$ and~$a=t$ therefore vanishes almost everywhere on the part of the graph where~$h_t(P(y))<v(P(y))$ and~$P(y)$ is interior. If~$t_0=0$, take~$t=0$ and push forward by~$P$ to obtain~\eqref{eq:support}.

\emph{Contact points in the right difference quotient.}
Fix~$t_0\le t<t_1$ and let~$0<\sigma\le t_1-t$. Every height~$h$ on the segment from~$h_t$ to~$h_{t+\sigma}$ satisfies the constraint at relaxation~$t+\sigma$. Apply~\eqref{eq:line} along that segment. The second sign property and~$h_{t+\sigma}\ge h_t$ give
\begin{equation*}
 \frac{B_\epsilon(h_{t+\sigma})-B_\epsilon(h_t)}{\sigma}
 \ \ge\
 -\sup_h\int\frac{h_{t+\sigma}-h_t}{\sigma}
      \big(\mathcal M[h,H+(t+\sigma)g]-\epsilon\big)\,dV_g\,,
\end{equation*}
where the supremum is over the segment and the integral is over the sphere. The measure on the right is nonnegative by the first sign property, and~\eqref{eq:timebound} bounds the nonnegative height quotient uniformly. We claim that the integral on the right tends to zero uniformly for~$h$ on the segment from~$h_t$ to~$h_{t+\sigma}$.

The quotient~$(h_{t+\sigma}-h_t)/\sigma$ vanishes on~$\{h_t=v\}$, but the measure in the integral depends on~$h$. To use weak convergence we need a \emph{fixed} set in graph coordinates where the quotient vanishes for every~$h$ on the segment. Localize with a finite nonnegative partition of unity. Fix a cutoff~$\varphi$ supported in the interior of a coordinate ball. Let~$P_t$ be the minimizer map for~$h_t$ and~$P$ the one for~$h$. On the graph for~$h$ consider the set
\begin{equation*}
          \{y:\ P_t(y)\text{ is interior},\
                       h_t(P_t(y))=v(P_t(y))\}\,.
\end{equation*}
The displayed set depends only on~$h_t$ and~$v$. For each such~$y$, all inequalities in~$h_t\le h\le h_{t+\sigma}\le v$ are equalities at~$P_t(y)$. Replacing~$h_t$ by~$h$ in~\eqref{eq:prox} cannot decrease the objective anywhere, and leaves its value unchanged at the old minimizer. Thus~$P(y)=P_t(y)$ and the quotient at~$P(y)$ is identically zero. On the complement of the fixed set, replace the quotient by its upper bound~$\|v-k\|_\infty/\eta$, using nonnegativity of the graph density.

It remains to replace~$\varphi(P(y))$ by the fixed cutoff~$\varphi(P_t(y))$. For the two objectives in~\eqref{eq:prox} at~$h$ and~$h_t$, compare each minimum with the value at the other minimizer. Strong convexity bounds each increase below by~$|P(y)-P_t(y)|^2/4$. Adding cancels the common quadratic and linear terms and gives
\begin{equation*}
 \tfrac12|P(y)-P_t(y)|^2
 \le\delta\big((h-h_t)(P_t(y))-(h-h_t)(P(y))\big)\,.
\end{equation*}
By~\eqref{eq:timebound}, uniformly over the segment,
\begin{equation*}
 \sup_y|P(y)-P_t(y)|^2
     \le 4\delta\|h-h_t\|_\infty
     \le 4\delta\sigma\,\|v-k\|_\infty/\eta\,.
\end{equation*}
If either~$P(y)$ or~$P_t(y)$ lies in the support of~$\varphi$, the common local Lipschitz bound in the proof of Lemma~\ref{lem:weak} and~\eqref{eq:prox} confine~$y$ to a fixed bounded set. For small~$\sigma$, the distance of~$P_t(y)$ from the boundary is then at least half the distance of the support of~$\varphi$ from the boundary. Thus the supports of both cutoffs lie in a common compact set on which~$P_t$ takes interior values.

Let~$\sigma\downarrow0$, choosing an arbitrary~$h$ on the segment each time. The distance estimate gives uniform convergence of~$\varphi(P)$ to~$\varphi(P_t)$. The common essential bound on the graph densities over the compact set makes the resulting integral error tend to zero. We can now test with the fixed~$L^1(dy)$ function equal to~$\varphi(P_t(y))$ times the indicator of the complement of the displayed contact set. By the convergence proved after~\eqref{eq:graphdensity}, the limiting density is the one for~$h_t$ at~$a=t$. The graph density at~$h_t,a=t$ vanishes almost everywhere off contact. The limiting upper bound is therefore zero. Since we could choose any~$h$ on the segment for each~$\sigma$, convergence is uniform over the segment.

Finally, \eqref{eq:timebound}, \eqref{eq:line} and the local total variation bounds make~$t\mapsto B_\epsilon(h_t)$ Lipschitz. The right difference quotients have nonnegative lower limit, so the derivative is nonnegative almost everywhere. Integration proves~\eqref{eq:obcomp}. If~$v$ satisfies the constraint at~$t_1$, maximality gives~$h_{t_1}=v$.
\end{proof}

\subsection{Approximation and strict monotonicity}\label{sub:positive}

For the admissible heights used below we assume
\begin{equation}\label{eq:eps}
                         0\le\epsilon<\min_{S^n}\mathcal M[z]\,.
\end{equation}
The upper endpoint is positive because~$z$ is smooth and strictly admissible for lower bound zero. The restriction in~\eqref{eq:eps} lets us use~$z$ to create a margin before smoothing.

\begin{lemma}\label{lem:positive}
Every semiconvex height~$h$ satisfying~\eqref{eq:branch} admits smooth strictly admissible approximations converging as in Lemma~\ref{lem:parameters}. We have
\begin{equation}\label{eq:signs}
       \big(\mathcal M[h]-\epsilon\big)\,dV_g\ge0,\qquad
                 \mathcal A\,dV_g\ge0,\qquad B(h)\ge0\,.
\end{equation}
If~$h\le k$ are two such heights for the same lower bound and~$h\not\equiv k$, then
\begin{equation}\label{eq:order}
                             B_\epsilon(h)>B_\epsilon(k)\,.
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{eq:eps} and Section~\ref{sub:control}, $z$ has a uniform margin~$\eta>0$ with zero relaxation. Fix~$0<\lambda<1$. By convexity of~$\phi$ in the first-order data we have almost everywhere for every control~$C$,
\begin{equation*}
 C:\nabla_g^2\big((1-\lambda)h+\lambda z\big)
 \ge \phi\big(p,(1-\lambda)h+\lambda z,(1-\lambda)dh+\lambda\,dz,C\big)
                       +\lambda\eta\,.
\end{equation*}
For fixed~$\lambda$ the margin~$\lambda\eta$ is uniform in position and control, but tends to zero as~$\lambda\downarrow0$. First smooth by Lemma~\ref{lem:compact} with loss of margin less than~$\lambda\eta/2$ and uniform approximation error less than~$\lambda$. Then let~$\lambda\downarrow0$. The smooth heights are strictly admissible and converge uniformly to~$h$. Lemma~\ref{lem:compact} supplies uniform local semiconvexity. For smooth heights, Lemma~\ref{lem:branch} and the positive shift following its proof give~\eqref{eq:signs}. Lemma~\ref{lem:parameters} passes all three inequalities to the limit.

The inequalities in~\eqref{eq:signs} hold along the entire segment from~$h$ to~$k$. At almost every point of~$\{h<k\}$ both endpoints have second-order expansions and satisfy the constraint. The first-order data differ there already in their values. Lemma~\ref{lem:branch} therefore gives a density strictly greater than~$\epsilon$ at those points for each height on the open segment. By Lemma~\ref{lem:weak} this is the density of the absolutely continuous part. The open set~$\{h<k\}$ is nonempty, so the right side of~\eqref{eq:line} is strictly negative, proving~\eqref{eq:order}.
\end{proof}

\subsection{Two estimates for the second-order coefficient}\label{sub:weight}

Changing the cap thresholds will introduce an error involving the nonnegative measure~$(\mathcal A:\mathrm{II})\,dV_g$. We need two estimates for~$(\mathcal A:\mathrm{II})\,dV_g$. The first bounds the integral against a weight depending only on the height and the fixed geometry. The second is a measure inequality, so we can multiply by the continuous nonnegative gap between the obstacle and the height. We will combine the two estimates in Section~\ref{sec:interior}.

\begin{lemma}\label{lem:weight}
Let~$s$ be semiconvex and admissible with lower bound zero. Evaluate~$\mathcal A$ at~$s$. Then
\begin{equation}\label{eq:weight}
  \int_{S^n}\frac{z}{L_{e_0}}(1+s^2)\,(\mathcal A:\mathrm{II})\,dV_g
                                                        \le \frac{2^{2n+2}}{1-\alpha} B(s)\,.
\end{equation}
If a smooth function~$a$ satisfies~$W_a\ge\beta d_a\,\mathrm{II}$ with~$\alpha<\beta<1$, then we have the measure inequality
\begin{equation}\label{eq:positive}
 \mathcal M'_s[a]\,dV_g
  \ \ge\ \big((\beta-\alpha)d_a(\mathcal A:\mathrm{II})
                        -(2n+1)d_a\mathcal M[s]\big)\,dV_g\,.
\end{equation}
\end{lemma}

\begin{proof}
First take~$s$ smooth. By~\eqref{eq:div},
\begin{equation*}
          \mathcal A:\mathrm{II}=\frac{\gamma}{d_s^{2n+1}}
                                  \,\partial_I\mathcal P_n(T,d_s)\,.
\end{equation*}
To estimate the weighted integral of~$\mathcal A:\mathrm{II}$ by~$B(s)$, use the part of the ray~$s+t z$ on which~$d_{s+t z}$ is at most twice~$d_s$. The matrix increases by~$tL_{e_0}I$, while the change in the scalar has absolute value at most~$tL_{e_0}$. Already~$(\alpha tL_{e_0}I,d_{s+t z}-d_s)$ belongs to~$\Gamma_n$ by the proof of Lemma~\ref{lem:shift}. Addition of a cone element cannot decrease the polynomial, so for~$t\ge0$,
\begin{equation*}
 \begin{aligned}
 \mathcal P_n(T+tL_{e_0}I,d_{s+t z})
   &\ge \mathcal P_n(T+(1-\alpha)tL_{e_0}I,d_s)\\
   &\ge (1-\alpha)tL_{e_0}\partial_I\mathcal P_n(T,d_s)\,.
 \end{aligned}
\end{equation*}
The last inequality keeps the linear term in~$\mathcal P_n(T+\tau I,d_s)$, whose coefficients are nonnegative since all roots are nonpositive. For~$0\le t\le d_s/L_{e_0}$ we have~$d_{s+t z}\le2d_s$. Restrict the integral in~\eqref{eq:sphB} at each point to~$0\le t\le d_s/L_{e_0}$. The integrand is nonnegative, so
\begin{equation*}
    B(s)\ge\frac{1-\alpha}{2^{2n+2}}
         \int_{S^n}\frac{z}{L_{e_0}}d_s^2(\mathcal A:\mathrm{II})\,dV_g\,.
\end{equation*}
Since~$d_s^2\ge1+s^2$, we obtain~\eqref{eq:weight}.

For the second estimate differentiate along~$s+\tau a$ at~$\tau=0$. By the assumption on~$W_a$ the derivative of~$T$ along~$s+\tau a$ is at least~$\beta d_a I$. For the absolute value of the scalar derivative we only have the larger bound~$d_a$. Thus in~\eqref{eq:dir} take
\begin{equation*}
   L=d_a,\qquad
   \rho=\left.\frac{d}{d\tau}d_{s+\tau a}\right|_{\tau=0}
       =\frac{sa+\nabla_g s\cdot\nabla_g a}{d_s}\,.
\end{equation*}
Cauchy--Schwarz gives~$|\rho|\le\sqrt{a^2+|\nabla_g a|_g^2}\le d_a$. Apply~\eqref{eq:dir} with matrix direction~$d_a I$ and subtract the excess derivative along~$(1-\beta)d_a I$. This gives
\begin{equation*}
 \begin{aligned}
   \beta d_a\partial_I\mathcal P_n+\rho\,\partial_d\mathcal P_n
    &=(d_a\partial_I\mathcal P_n+\rho\,\partial_d\mathcal P_n)
                        -(1-\beta)d_a\partial_I\mathcal P_n\\
    &\ge(\beta-\alpha)d_a\partial_I\mathcal P_n\,.
 \end{aligned}
\end{equation*}
Since~$\partial_T\mathcal P_n$ is positive definite, the same lower bound holds for the actual derivative of~$\mathcal P_n(T,d_s)$ along~$a$. The quotient rule in~\eqref{eq:sphmass} and the expression for~$\mathcal A:\mathrm{II}$ give
\begin{equation*}
 \mathcal M'_s[a]\ge
   (\beta-\alpha)d_a(\mathcal A:\mathrm{II})
       -(2n+1)\frac{\rho}{d_s}\mathcal M[s]\,.
\end{equation*}
Use~$d_s\ge1$, $\rho\le d_a$ and~$\mathcal M[s]\ge0$ to obtain~\eqref{eq:positive}.

For semiconvex~$s$, use the smooth admissible approximations of Lemma~\ref{lem:positive}. We have removed the gradient from the weight in~\eqref{eq:weight}, and~$d_a$ in~\eqref{eq:positive} is smooth and fixed. Thus Lemma~\ref{lem:parameters} allows passage to the limit in both estimates.
\end{proof}

\section{The area bound from a single point}\label{sec:mass}

Take the density lower bound to be zero. If~$s$ tends to~$-\infty$ at a single point, we would like a lower bound for~$B(s)$ that tends to one. The value of a height at a single point need not determine an integral. We will keep the height fixed at the prescribed point and raise it elsewhere. The comparison~\eqref{eq:order} then gives a lower bound for~$B(s)$, and the shift concentrates enough of the integral near the prescribed point to compute that bound.

\begin{lemma}\label{lem:mass}
For any semiconvex admissible height~$s$ and any~$p_0\in S^n$,
\begin{equation}\label{eq:pointcap}
 B(s)\ \ge\
      \frac{\displaystyle\int_{s(p_0)}^\infty (1+t^2)^{-(n+1)/2}\,dt}
           {\displaystyle\int_{\mathbb R} (1+t^2)^{-(n+1)/2}\,dt}\,.
\end{equation}
\end{lemma}

With~$t=\cot\theta$, the right side of~\eqref{eq:pointcap} is the fraction of the area of~$S^n$ occupied by a cap of angular radius~$\operatorname{arccot}s(p_0)\in(0,\pi)$. Since~$p_0$ is arbitrary, we can take the largest of these lower bounds over any finite set of points.

\begin{proof}
First take~$s$ smooth. To keep~$s(p_0)$ fixed, choose the ambient height associated with the point of contact at~$p_0$, namely~$\psi=z_{N(p_0)}$. By~\eqref{eq:b} and~\eqref{eq:supportgap},
\begin{equation*}
   \psi(\theta)=\frac{u(\theta)-x(p_0)\cdot\theta}{r(\theta)\sqrt{R(p_0)}}\ge0\,.
\end{equation*}
At~$p_0$ we have~$\psi=0$, $d\psi=0$ and~$\nabla_g^2\psi=\mathrm{II}>0$ by~\eqref{eq:ambient}, since~$L_{N(p_0)}(p_0)=1$. As~$N(p_0)\in\mathbb H^{n+1}$, the positive shift argument after Lemma~\ref{lem:branch} applies with~$\psi$ in place of~$z$. Thus~\eqref{eq:order} gives
\begin{equation*}
   B(s)\ge B(s+\lambda\psi)
         =\int_0^\infty\int_{S^n}z\mathcal M[s+\lambda\psi+t z]\,dV_g\,dt
                      \qquad(\lambda>0)\,.
\end{equation*}

To retain a finite change in the gradient as~$\lambda\to\infty$, use coordinates centered at~$p_0$ with metric~$I$ at the origin and evaluate at~$v/\lambda$. Let~$H$ be the Hessian of~$\psi$ at the origin. For fixed~$v,t$ we have
\begin{equation*}
  \lambda\psi\longrightarrow0,\qquad
  \lambda\nabla_g\psi\longrightarrow Hv,\qquad
  \lambda^{-1} W_{s+\lambda\psi+t z}\longrightarrow H\,.
\end{equation*}
The Jacobian of the rescaling contributes~$\lambda^{-n}$ to~$z\mathcal M[s+\lambda\psi+t z]\,dV_g\,dt$. The first-order data have finite limits, so only the degree~$n$ determinant term of~\eqref{eq:sphmass} survives. The factor~$\det_g\mathrm{II}$ cancels the determinant from the two copies of~$\mathrm{II}^{-1/2}$. The limiting integrand is
\begin{equation*}
    \frac{C_n z\det H\,dv\,dt}
    {\big(1+(s+t z)^2+|\nabla_g s+Hv+t\nabla_g z|^2\big)^{(2n+1)/2}}\,,
\end{equation*}
where~$s,z$ and their gradients are evaluated at~$p_0$. Rescale a fixed small coordinate ball and extend the integrand by zero outside its image. Nonnegativity and Fatou's lemma on~$\mathbb R^n\times[0,\infty)$ bound~$B(s)$ below by the integral of the displayed density over~$v,t$.

Change variables from~$v,t$ to~$\nabla_g s+Hv+t\nabla_g z,\ s+t z$. The Jacobian is~$z\det H$, and the image consists of all points with last coordinate at least~$s(p_0)$. In the full space, polar coordinates and the beta integral give
\begin{equation*}
       C_n\int_{\mathbb R^{n+1}}(1+|v|^2)^{-(2n+1)/2}\,dv=1\,.
\end{equation*}
Integrating in the first~$n$ variables leaves a density proportional to~$(1+t^2)^{-(n+1)/2}$ in the last coordinate~$t$, by rescaling the first variables by~$\sqrt{1+t^2}$. The mass above~$s(p_0)$ is therefore the quotient in~\eqref{eq:pointcap}. Apply the smooth result to the approximations of Lemma~\ref{lem:positive} and pass to the limit by Lemma~\ref{lem:parameters} to obtain the assertion for semiconvex~$s$.
\end{proof}

\subsection{A uniform bound after one fixed shift}

A second use of~\eqref{eq:pointcap} concerns heights on one fixed sphere. When~$|\min(s/z)|$ stays bounded, the single-cap estimate gives a positive lower bound for~$B(s)$, an integral over all shifts~$t\ge0$. In Section~\ref{sec:lower} we will need a lower bound for~$\int_{S^n}z\,\mathcal M[s+t z]\,dV_g$ at \emph{one} value of~$t$ common to all such heights.

\begin{lemma}\label{lem:spheremass}
For semiconvex admissible heights on the fixed sphere,
\begin{align}
 &\min(s/z)\longrightarrow-\infty
                             \quad\Longrightarrow\quad\liminf B(s)\ge1\,,
                                                    \label{eq:deep}\\
 &|\min(s/z)|\le K\quad\Longrightarrow\quad
                  \int_{S^n}z\,\mathcal M[s+t z]\,dV_g\ge c\,,
                                                    \label{eq:shallow}
\end{align}
where in~\eqref{eq:shallow} the constants~$t>0$ and~$c>0$ depend only on~$K$ and the fixed geometric data.
\end{lemma}

\begin{proof}
Apply~\eqref{eq:pointcap} at a minimum of~$s/z$. Since~$z$ has positive lower and upper bounds, we obtain~\eqref{eq:deep} and, under the hypothesis of~\eqref{eq:shallow}, a bound~$B(s)\ge c_0>0$. Also~$s\ge-Kz$. Thus for~$t>K+1$, both shifted heights below are admissible by the positive shift property, and~\eqref{eq:order} gives
\begin{equation*}
               B(s+t z)\le B((t-K)z)\longrightarrow0\,.
\end{equation*}
The integral for~$B((t-K)z)$ is the tail of the integral defining~$B(z)$ starting at~$t-K-1$. Fix~$t$ large enough that~$B((t-K)z)\le c_0/2$. By~\eqref{eq:line},
\begin{equation*}
           \int_0^t\int_{S^n}z\,\mathcal M[s+\tau z]\,dV_g\,d\tau
                                         \ge c_0/2\,.
\end{equation*}
To pass from the time integral to its endpoint, take~$s$ smooth for now. On~$0\le\tau\le t$ the numerator of~\eqref{eq:sphmass} for~$s+\tau z$ is nondecreasing by~\eqref{eq:dir}, since the matrix increases at rate~$L_{e_0}I$ and the scalar changes at absolute rate at most~$L_{e_0}$.

For the denominator we have~$d_{s+t z}\le (1+t\max L_{e_0})d_{s+\tau z}$ since~$d_{s+\tau z}\ge1$. Hence the measure at each~$\tau$ is bounded above by~$(1+t\max L_{e_0})^{2n+1}$ times the endpoint measure. Smooth admissible approximation and Lemma~\ref{lem:parameters} pass the same comparison to semiconvex~$s$. The time integral is therefore at most~$t(1+t\max L_{e_0})^{2n+1}\int_{S^n}z\,\mathcal M[s+t z]\,dV_g$. Comparison with~$c_0/2$ proves~\eqref{eq:shallow}.
\end{proof}

\section{Lowering a height when the value is below one}\label{sec:lower}

The comparison in Proposition~\ref{prop:obstacle} needs a lower competitor with a strict margin. When the obstacle moves, we need the same competitor to stay below all nearby obstacles. We therefore seek a strictly admissible height that lies \emph{strictly below} the given one at every point. In this section we fix the sphere, the immersion and~$e_0$ of Section~\ref{sec:variation}. Constants may depend on those data.

\begin{proposition}\label{prop:lower}
Let~$s$ be a semiconvex admissible height on~$S^n$ with density lower bound zero. If~$B(s)<1$, there exists a smooth strictly admissible height~$k$ such that~$k<s$ everywhere on~$S^n$.
\end{proposition}

What would prevent a height from being lowered? Consider the semiconvex admissible heights that have no other semiconvex admissible height strictly below them everywhere. We want to show that every such height has value at least one. To obtain a minimum, we first impose a small positive density lower bound~$\epsilon$ and minimize~$B_\epsilon$ on the corresponding class. If a given admissible~$s$ cannot be lowered at lower bound zero, small upward shifts of~$s$ will reach boundary obstacles for the positive lower bounds. The boundary comparison in Lemma~\ref{lem:boundary} will bound the corresponding minima from above by the values at these obstacles. Thus a lower limit of at least one for these minima will imply~$B(s)\ge1$.

At a minimizing height~$s$ we will compare~$B_\epsilon(s)$ with values at nearby heights under a slightly relaxed constraint. This gives two conclusions. The first variation of~$B_\epsilon$ vanishes, so~$\mathcal M[s]\,dV_g=\epsilon\,dV_g$. In the translation and scaling parameters, the negative second variation cannot be positive definite on a plane containing~$e_0$, the direction of translation by~$z$.

Suppose the minima stayed below some fixed number less than one along a sequence~$\epsilon\downarrow0$. The measure identity and the height bound in Lemma~\ref{lem:boundary} would make a signed trace of the negative second variation tend to zero. At one fixed positive shift, however, Lemma~\ref{lem:spheremass} would keep the integral of~$z$ against the shifted measure bounded away from zero. Comparing the shifted and unshifted measures will yield a uniform positive lower bound for the mixed variations in~\eqref{eq:rowpos}. Combined with the small trace, the mixed estimate forces precisely the plane that minimality excludes.

\subsection{A signed trace and a mixed second variation}\label{sub:trace}

We can vary the height by adding~$z_w=-\langle b,w\rangle$ with~$w\in\mathbb R^{n+1,1}$. We also allow a change of scale. The reason for this extra direction is that the signed sum over translations alone will give the function~$\langle b(p),b(\cdot)\rangle$ at each~$p$. Adding the scale term~$s(p)s(\cdot)$ will turn the resulting change of the two arguments of~$\mathcal M$ into a common dilation, so that homogeneity computes the trace.

For parameters~$(w,\lambda)\in\mathbb R^{n+1,1}\times\mathbb R$ near the origin, consider the function
\begin{equation}\label{eq:M}
                    (w,\lambda)\longmapsto
                           -B\big((1+\lambda)s+z_w\big)\,.
\end{equation}
Let~$M$ be the Hessian of~\eqref{eq:M} at the origin, viewed as a symmetric bilinear form. Lemma~\ref{lem:parameters} defines~$M$ even for locally semiconvex~$s$. Replacing~$B$ by~$B_\epsilon$ leaves~$M$ unchanged because the correction is affine in the parameters. Give the~$(n+3)$-dimensional parameter space the Lorentz product with one additional positive axis. Continue to write~$e_0$ for~$(e_0,0)$. Choose an orthonormal basis~$e_1,\ldots,e_{n+1}$ of~$e_0^\perp$ in the original ambient space and take~$e_{n+2}$ along the positive unit scaling direction.

In addition to the trace, we need to control the mixed entries~$M(e_0,e_i)$. The directions in~\eqref{eq:causal} below have time component one, and their remaining components fill the unit ball. A lower bound for the mixed variation over all those directions will control the full row of~$M$ at~$e_0$.

\begin{lemma}\label{lem:sphere}
For every locally semiconvex height~$s$,
\begin{equation}\label{eq:trace}
         -M(e_0,e_0)+\sum_{i=1}^{n+2} M(e_i,e_i)
                       =-(n+1)\int_{S^n}s\,\mathcal M[s]\,dV_g\,.
\end{equation}
If~$s$ is admissible with lower bound zero and~$t>0$, then for every direction~$(w,\lambda)$ satisfying
\begin{equation}\label{eq:causal}
                -\langle w,e_0\rangle=1,\qquad
                              -\langle w,w\rangle\ge\lambda^2
\end{equation}
we have
\begin{equation}\label{eq:timelike}
       M(e_0,(w,\lambda))\ \ge\
                c_t\int_{S^n}z\,\mathcal M[s+t z]\,dV_g
                      -C_t\int_{S^n}z\,\mathcal M[s]\,dV_g\,,
\end{equation}
where~$c_t>0$ and~$C_t<\infty$ are independent of~$s$ and of the direction.
\end{lemma}

\begin{proof}
\emph{The trace.}
Take~$s$ smooth. By~\eqref{eq:sphDB} the negative second variation of~$B$ along~$k_1,k_2$ equals~$\int_{S^n} k_1\mathcal M'_s[k_2]\,dV_g$. At a point~$p$, sum over the directions on the left of~\eqref{eq:trace}, putting the first factor inside the linearization as a constant evaluated at~$p$. The Lorentz signs combine the~$n+2$ translation terms into the inner product of the two copies of~$b$. Including the scale term, the function to insert in~$\mathcal M'_s$ is
\begin{equation*}
                     \langle b(p),b(\cdot)\rangle+s(p)s(\cdot)\,.
\end{equation*}
At~$p$ the function inside the linearization has value~$1+s^2$ and differential~$s\,ds$. By~\eqref{eq:II} the Hessian of~$\langle b(p),b(\cdot)\rangle$ at~$p$ equals~$-g$. Thus the change in~$W_s$ is~$-g+s\nabla_g^2 s+(1+s^2)g=s W_s$, and the change in~$d_s$ is~$(s(1+s^2)+s|\nabla_g s|_g^2)/d_s=s d_s$. Homogeneity of degree~$-(n+1)$ gives
\begin{equation*}
  \left.\mathcal M'_s\big[\langle b(p),b(\cdot)\rangle+s(p)s(\cdot)\big]\right|_p
                                  =-(n+1)s(p)\mathcal M[s](p)\,.
\end{equation*}
Integration proves~\eqref{eq:trace}. Smooth approximation and Lemma~\ref{lem:parameters} extend the integral identity to semiconvex heights.

\emph{The mixed variation.}
Now let~$s$ be smooth and admissible. We will compare~$\mathcal M'_s[z_w+\lambda s]$ with the density after the fixed shift~$t z$. We need a lower bound for the derivative and an upper bound for the shifted density. Both estimates will involve~$d_s^{-2n-1}\partial_I\mathcal P_n(T,d_s)$ and an error controlled by~$\mathcal M[s]$.

In the frame with time axis~$e_0$, \eqref{eq:causal} says that the time component of~$w$ is one and the sum of the squares of its spatial components and~$\lambda$ is at most one. Consequently~$L_w=-\langle N,w\rangle$ has uniform positive lower and upper bounds. Indeed, the time component of~$N$ exceeds the length of its spatial part by a positive minimum on the fixed compact sphere. Along~$z_w+\lambda s$ we have
\begin{equation*}
 T'=L_wI+\lambda T,\qquad d_s'=\lambda d_s+\rho,\qquad
       \rho=\frac{s z_w+\nabla_g s\cdot\nabla_g z_w-\lambda}{d_s}\,.
\end{equation*}
By Cauchy--Schwarz, \eqref{eq:ambient} and~\eqref{eq:causal},
\begin{equation*}
            |\rho|\le\sqrt{z_w^2+|\nabla_g z_w|_g^2+\lambda^2}\le L_w\,.
\end{equation*}
Separate the common dilation~$(\lambda T,\lambda d_s)$ using homogeneity. Differentiating~\eqref{eq:sphmass} in the remaining direction gives
\begin{equation}\label{eq:direction}
 \begin{aligned}
   \mathcal M'_s[z_w+\lambda s]
    ={}&\big(-(n+1)\lambda-(2n+1)\rho/d_s\big)\mathcal M[s]\\
       &+\frac{\gamma}{d_s^{2n+1}}\big[
          L_w\partial_I\mathcal P_n(T,d_s)
                      +\rho\partial_d\mathcal P_n(T,d_s)\big]\,.
 \end{aligned}
\end{equation}
Since~$|\rho|\le L_w$, \eqref{eq:dir} bounds the bracket below by~$(1-\alpha)L_w\partial_I\mathcal P_n(T,d_s)$. Also~$\gamma$ has a positive lower bound and~$d_s\ge1$. Thus
\begin{equation}\label{eq:dirbound}
         \mathcal M'_s[z_w+\lambda s]\ge
              c\,d_s^{-2n-1}\partial_I\mathcal P_n(T,d_s)-C\mathcal M[s]\,,
                         \qquad c>0\,.
\end{equation}
For fixed~$t>0$ we also have
\begin{equation}\label{eq:shiftbound}
                \mathcal M[s+t z]\le
               C_t'\big(\mathcal M[s]+d_s^{-2n-1}\partial_I\mathcal P_n(T,d_s)\big)\,.
\end{equation}
Indeed, $d_{s+t z}$ and~$d_s$ are at least one and differ by at most~$t\max L_{e_0}$, so their ratio has upper and positive lower bounds. Replacing~$T$ by~$T+tL_{e_0}I$ and~$d_s$ by~$d_{s+t z}$ changes the polynomial by at most a constant times~$\partial_I\mathcal P_n(T,d_s)$ by~\eqref{eq:shift}. This proves~\eqref{eq:shiftbound}.

Combine~\eqref{eq:dirbound} and~\eqref{eq:shiftbound}, multiply by~$z>0$ and integrate. Since~$M(e_0,(w,\lambda))=\int_{S^n}z\mathcal M'_s[z_w+\lambda s]\,dV_g$, we obtain~\eqref{eq:timelike}. For semiconvex~$s$, approximate as in Lemma~\ref{lem:positive}. Lemma~\ref{lem:parameters} gives convergence of both integrals and of the mixed derivative in~\eqref{eq:timelike}. We thus avoid pointwise operations on singular measures.
\end{proof}

\subsection{Obstacles at a positive density lower bound}\label{sub:criticalset}

Fix~$0<\epsilon<\min_{S^n}\mathcal M[z]$ and let~$\mathcal C_\epsilon$ consist of all locally semiconvex heights satisfying~\eqref{eq:branch}. To express the obstruction to lowering a height, consider all continuous obstacles admitting a competitor, with the uniform norm on the space of continuous functions. Set
\begin{equation}\label{eq:K}
     \mathcal K=\{v\mid\text{there exists }k\in\mathcal C_\epsilon
                         \text{ with }k\le v\},\qquad
                  \mathcal F_\epsilon=\mathcal C_\epsilon\cap\partial\mathcal K\,.
\end{equation}
The dependence of~$\mathcal K$ on~$\epsilon$ is understood. We will see that~$\mathcal F_\epsilon$ consists exactly of the heights in~$\mathcal C_\epsilon$ which admit no member of~$\mathcal C_\epsilon$ strictly below them everywhere.

\begin{lemma}\label{lem:boundary}
Both~$\mathcal C_\epsilon$ and~$\mathcal F_\epsilon$ are nonempty and compact. The set~$\mathcal K$ is closed, and~$v\in\operatorname{int}\mathcal K$ if and only if some~$k\in\mathcal C_\epsilon$ satisfies~$k<v$ everywhere. We have
\begin{equation}\label{eq:epsnorm}
             \|s\|_\infty\le C\epsilon^{-1/(n+1)}
                              \qquad(s\in\mathcal C_\epsilon)\,,
\end{equation}
where~$C$ is independent of~$\epsilon$.

Take~$t_*$ as in~\eqref{eq:tstar}. If~$v\in\partial\mathcal K$ is locally semiconvex and satisfies the constraint for density lower bound~$\epsilon$ with some relaxation~$t<t_*$, then there is a~$k_0\in\mathcal F_\epsilon$ such that
\begin{equation}\label{eq:edgeproj}
                       k_0\le v,\qquad B_\epsilon(k_0)\le B_\epsilon(v)\,.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Bounding the heights.}
We have~$z\in\mathcal C_\epsilon$. At a maximum of~$s\in\mathcal C_\epsilon$, use the constant~$\max s$ as a test from above. By Lemma~\ref{lem:compact}(2), at the contact point the constraint holds for the data of the constant test height. In particular, we may use~$W_{\max s}=(\max s)g$ and~$d_{\max s}=\sqrt{1+(\max s)^2}$ without assuming differentiability of~$s$ at its maximum. Positive definiteness of the test matrix gives~$\max s>0$. By~\eqref{eq:detup} and~\eqref{eq:Ts},
\begin{equation*}
             \epsilon\le C_n
                    \frac{(\max s)^n}{(1+(\max s)^2)^{(2n+1)/2}}
                          \le \frac{C_n}{(\max s)^{n+1}}\,.
\end{equation*}
It remains to bound the negative part by proving~$\min s\ge-\max s$. First take a smooth admissible height. Along a unit-speed~$g$-geodesic we have~$s''+s\ge0$ and hence
\begin{equation*}
                 s(\pi)+s(0)=\int_0^\pi\sin t\,(s''+s)(t)\,dt\ge0\,.
\end{equation*}
Completeness gives a geodesic of length~$\pi$ starting at a minimum. We only need~$\max s\ge s(\pi)\ge-s(0)=-\min s$, so the geodesic need not minimize distance. Lemma~\ref{lem:positive} passes the inequality to semiconvex heights, proving~\eqref{eq:epsnorm}.

Lemma~\ref{lem:compact} now gives compactness of~$\mathcal C_\epsilon$. In particular, for any convergent sequence of obstacles in~$\mathcal K$ we may extract a uniformly convergent subsequence of the corresponding competitors. Thus~$\mathcal K$ is closed. For an interior point~$v$, subtracting a small positive constant preserves membership in~$\mathcal K$, giving a competitor strictly below~$v$. Conversely, strict separation gives a uniform gap by compactness of the sphere, so~$v$ is interior. Thus~$\mathcal F_\epsilon=\mathcal C_\epsilon\cap\partial\mathcal K$ consists of the heights that cannot be lowered everywhere in~$\mathcal C_\epsilon$. To see that~$\mathcal F_\epsilon$ is nonempty, minimize the value at one fixed point over~$\mathcal C_\epsilon$. No member of~$\mathcal C_\epsilon$ can lie strictly below the minimizer everywhere.

\emph{Comparison on the boundary.}
To prove~\eqref{eq:edgeproj}, take~$k\in\mathcal C_\epsilon$ with~$k\le v$. We cannot assume that~$k$ has a positive margin. Raise the obstacle to~$v+\delta$, with~$\delta>0$ small. Since~$t<t_*$, uniform continuity of~$\phi$ on the bounded first-order data of~$v$ and all controls gives the constraint at relaxation~$t_*$ for~$v+\delta$. Mixing a sufficiently small positive proportion of~$z$ into~$k$ gives a height still below~$v+\delta$ with a uniform positive margin at zero relaxation. Proposition~\ref{prop:obstacle} with obstacle~$v+\delta$ and~$t_0=0,\ t_1=t_*$ gives
\begin{equation*}
     k_\delta\in\mathcal C_\epsilon,\qquad k_\delta\le v+\delta,\qquad
                      B_\epsilon(k_\delta)\le B_\epsilon(v+\delta)\,.
\end{equation*}
Keep~$\epsilon$ fixed and let~$\delta\downarrow0$. By compactness and Lemma~\ref{lem:parameters}, a subsequential limit~$k_0$ satisfies~\eqref{eq:edgeproj}. Any member of~$\mathcal C_\epsilon$ strictly below~$k_0$ everywhere would also lie strictly below~$v$, contrary to~$v\in\partial\mathcal K$. Hence~$k_0\in\mathcal F_\epsilon$.
\end{proof}

\subsection{Necessary conditions at a minimizing height}\label{sub:critical}

We can now compare a minimizer on~$\mathcal F_\epsilon$ with nearby boundary obstacles that satisfy only a relaxed constraint. The freedom to leave~$\mathcal C_\epsilon$ temporarily is essential for testing both the first and second variations.

\begin{lemma}\label{lem:critical}
Let~$s$ be any minimizer of~$B_\epsilon$ on~$\mathcal F_\epsilon$. Then, as measures on the entire sphere,
\begin{equation}\label{eq:criticalmass}
                          \mathcal M[s]\,dV_g=\epsilon\,dV_g\,.
\end{equation}
Moreover, the form~$M$ of~\eqref{eq:M} cannot be positive definite on a two-dimensional plane containing~$e_0$.
\end{lemma}

\begin{proof}
A minimizer exists by Lemma~\ref{lem:boundary} and continuity. All relaxations in this proof refer to density lower bound~$\epsilon$. If a locally semiconvex~$v\in\partial\mathcal K$ satisfies the constraint for some relaxation~$t<t_*$, then~\eqref{eq:edgeproj} gives
\begin{equation}\label{eq:bmin}
                  B_\epsilon(v)\ge B_\epsilon(s)\,.
\end{equation}
The inequality is strict for~$v\le s$ with~$v\ne s$. Indeed, $k_0\le v\le s$ with~$k_0\ne s$, so~\eqref{eq:order} applies to~$k_0,s\in\mathcal C_\epsilon$.

\emph{From residual mass to a strict local minimum.}
By~\eqref{eq:signs} the measure~$(\mathcal M[s]-\epsilon)\,dV_g$ is nonnegative. If~$(\mathcal M[s]-\epsilon)\,dV_g$ had positive mass, $z>0$ would give
\begin{equation}\label{eq:decrease}
       DB_\epsilon(s)[z]=-\int_{S^n}z\big(\mathcal M[s]-\epsilon\big)\,dV_g<0\,.
\end{equation}
We will derive a contradiction from~\eqref{eq:decrease}. First we show that moving slightly below~$s$ increases~$B_\epsilon$ even if we relax the constraint. We can then minimize under a slightly lower obstacle and use variations at the new minimum to remove the relaxation. This will produce a member of~$\mathcal C_\epsilon$ strictly below~$s$ everywhere, contrary to~$s\in\mathcal F_\epsilon$.

Fix~$0<2a<t_*$. The derivative along~$z$ remains negative at all heights sufficiently close to~$s$ in the uniform norm that satisfy the constraint at relaxation~$2a$. Otherwise, a sequence of counterexamples converging to~$s$ would have uniform local semiconvexity by Lemma~\ref{lem:compact}. Lemma~\ref{lem:parameters} would force the derivatives to converge to the negative derivative in~\eqref{eq:decrease}.

Consequently~$s$ is a strict local minimizer of~$B_\epsilon$ among the heights below~$s$ satisfying the constraint at relaxation~$a$. To prove this, take such a~$v\ne s$ sufficiently close to~$s$. Since~$v\le s$ and~$s\in\partial\mathcal K$, a competitor strictly below~$v$ everywhere is impossible. Thus~$v\notin\operatorname{int}\mathcal K$. On the boundary we have already proved strictness in~\eqref{eq:bmin}.

If~$v$ lies outside~$\mathcal K$, move from~$v$ along~$z$ until the parameter reaches~$2\|v-s\|_\infty/\min z$. The endpoint then lies strictly above~$s$ and hence inside~$\mathcal K$. For~$v$ sufficiently close to~$s$ the entire segment satisfies the constraint at relaxation~$2a$. Indeed, Lemma~\ref{lem:compact} supplies common first-order bounds for~$v$, the added smooth functions tend uniformly to zero in~$C^2$, and~$\phi$ is uniformly continuous on the resulting bounded data and controls. The functional decreases strictly along the segment. At first entry into~$\mathcal K$, \eqref{eq:bmin} gives a value at least~$B_\epsilon(s)$, so the starting value is strictly larger.

\emph{A lower minimizer with room for variations.}
We now put the obstacle strictly below~$s$ and minimize again. If a minimizer there permits every smooth downward perturbation of sufficiently small size, its first variation will force the density to be at least~$\epsilon$. We can then use~\eqref{eq:rollback} to remove the relaxation and obtain the forbidden lower height.

Choose~$\rho>0$ so that the strict local minimality just proved holds in the closed uniform ball of radius~$\rho$ about~$s$. For small~$\tau>0$, minimize~$B_\epsilon(v)$ subject to
\begin{equation}\label{eq:lowermax}
       \|v-s\|_\infty\le\rho,\qquad v\le s-\tau z,\qquad
                     v\text{ satisfies the constraint at relaxation }a\,.
\end{equation}
The obstacle~$s-\tau z$ itself qualifies for small~$\tau$ by continuity in~\eqref{eq:control}. Compactness gives a minimizer~$v_\tau$, and~$v_\tau\to s$ uniformly. Indeed, every subsequential limit is at most~$s$, satisfies the constraint at relaxation~$a$ and has value at most~$\lim_{\tau\downarrow0}B_\epsilon(s-\tau z)=B_\epsilon(s)$. The strict minimality of~$s$ in the closed ball forces every such limit to equal~$s$.

We want to perturb a minimizer in every smooth downward direction. The constraint in~\eqref{eq:lowermax} may already be tight at~$v_\tau$. We can obtain the necessary margin by reducing the relaxation from~$a$ to~$a/2$ without increasing the value. Use~$v_\tau$ as the new obstacle in Proposition~\ref{prop:obstacle} and take as lower height
\begin{equation*}
                            k=s-\|v_\tau-s\|_\infty\,.
\end{equation*}
By construction~$k\le v_\tau$, with equality allowed. The difference from~$s$ is a constant tending to zero, so~$dk=ds$ and the covariant Hessians agree. Since~$s\in\mathcal C_\epsilon$ and~$\phi$ is uniformly continuous on bounded first-order data and all controls, for small~$\tau$ we have almost everywhere for every~$C$,
\begin{equation*}
   C:\nabla_g^2 k=C:\nabla_g^2s\ge\phi(p,s,ds,C)
                 \ge\phi(p,k,dk,C)-a/4\,.
\end{equation*}
Thus~$k$ has margin at least~$a/4$ at relaxation~$a/2$. The obstacle~$v_\tau$ satisfies the constraint at relaxation~$a$. Proposition~\ref{prop:obstacle} with~$t_0=a/2,\ t_1=a$ now gives~$w_\tau$ with
\begin{equation*}
 \begin{gathered}
    k\le w_\tau\le v_\tau,\qquad B_\epsilon(w_\tau)\le B_\epsilon(v_\tau),\\
    w_\tau\text{ satisfies the constraint at relaxation }a/2\,.
 \end{gathered}
\end{equation*}
Since~$k\le w_\tau\le v_\tau\le s-\tau z$,
\begin{equation*}
        \|w_\tau-s\|_\infty\le\|v_\tau-s\|_\infty\longrightarrow0\,.
\end{equation*}
For all sufficiently small~$\tau>0$, $w_\tau$ satisfies every condition of~\eqref{eq:lowermax} and lies in the interior of the uniform ball. As~$B_\epsilon(w_\tau)\le B_\epsilon(v_\tau)$, the height~$w_\tau$ is also a minimizer of~\eqref{eq:lowermax}.

\emph{Removing the relaxation.}
Fix such a~$\tau$ and take any smooth~$\psi\ge0$. The bound~$k\le w_\tau$ served to construct~$w_\tau$ and control its distance from~$s$. The minimization problem~\eqref{eq:lowermax} has no lower obstacle, so the perturbed height may dip below~$k$. Since~$\psi\ge0$, we have~$w_\tau-\sigma\psi\le s-\tau z$ for every~$\sigma>0$.

Choose~$\sigma>0$ small enough that, at all points and for all controls,
\begin{equation*}
  \sigma\|\psi\|_\infty<\rho-\|w_\tau-s\|_\infty,\qquad
  \sigma\,|C:\nabla_g^2\psi|\le a/4\,.
\end{equation*}
Decrease~$\sigma$ further so that uniform continuity of~$\phi$ gives almost everywhere for every control
\begin{equation*}
 \big|\phi(p,w_\tau-\sigma\psi,dw_\tau-\sigma\,d\psi,C)
                   -\phi(p,w_\tau,dw_\tau,C)\big|\le a/4\,.
\end{equation*}
The constraint at relaxation~$a/2$ for~$w_\tau$ then gives
\begin{equation*}
 \begin{aligned}
 C:\nabla_g^2(w_\tau-\sigma\psi)
   &\ge\phi(p,w_\tau,dw_\tau,C)-a/2-a/4\\
   &\ge\phi(p,w_\tau-\sigma\psi,dw_\tau-\sigma\,d\psi,C)-a\,.
 \end{aligned}
\end{equation*}
Subtracting a smooth function preserves local semiconvexity. Thus~$w_\tau-\sigma\psi$ satisfies all the conditions of~\eqref{eq:lowermax}. The upper bound on~$\sigma$ may depend on the fixed~$\tau$ and on~$\psi$. Minimality, \eqref{eq:line} and measure continuity in Lemma~\ref{lem:parameters} give
\begin{equation*}
 0\le\lim_{\sigma\downarrow0}
       \frac{B_\epsilon(w_\tau-\sigma\psi)-B_\epsilon(w_\tau)}{\sigma}
    =\int_{S^n}\psi\big(\mathcal M[w_\tau]-\epsilon\big)\,dV_g\,.
\end{equation*}
Since~$\psi$ was arbitrary, the full measure~$(\mathcal M[w_\tau]-\epsilon)\,dV_g$ is nonnegative. Taking the absolutely continuous part and using Lemma~\ref{lem:weak}, we obtain a density at least~$\epsilon$ at almost every point of second-order expansion.

At those points let~$T$ be the matrix computed with the original Hessian of~$w_\tau$. The constraint at relaxation~$a/2$ and the new density bound, respectively, give
\begin{equation*}
 \big(T+(a/2)\mathrm{II}^{-1},d_{w_\tau}\big)\in\Gamma_n,\qquad
 \mathcal P_n(T,d_{w_\tau})\ge
                   \frac{\epsilon}{\gamma}d_{w_\tau}^{2n+1}>0\,.
\end{equation*}
Since~$a/2<t_*$ and~$d_{w_\tau}\ge1$, \eqref{eq:tstar} gives~$0\le(a/2)\mathrm{II}^{-1}\le\delta d_{w_\tau}I$. We can therefore subtract~$(a/2)\mathrm{II}^{-1}$ by~\eqref{eq:rollback} to conclude that~$(T,d_{w_\tau})\in\Gamma_n$. This proves~$w_\tau\in\mathcal C_\epsilon$. But~$w_\tau\le s-\tau z<s$ everywhere, contradicting~$s\in\mathcal F_\epsilon$. Hence~\eqref{eq:decrease} is impossible. Even a purely singular nonzero residual measure at~$s$ would have implied~\eqref{eq:decrease} since~$\min z>0$. We have proved~\eqref{eq:criticalmass} as an identity of measures on the entire sphere.

\emph{Excluding a positive plane.}
By~\eqref{eq:criticalmass} all first derivatives of~$B_\epsilon((1+\lambda)s+z_w)$ vanish at the parameter origin. For the scaling direction this follows as well from~\eqref{eq:line}, using continuity along the segment. Suppose~$M$ were positive definite on a plane containing~$e_0$. We want to join a height above~$s$ to a height below~$s$ without passing through the parameter origin, so that a boundary crossing occurs at a strictly smaller value. Choose an auxiliary Euclidean metric on the plane and a small semicircle centered at the origin with endpoints in directions~$\pm e_0$. On the unit circle in the plane the quadratic form~$M$ has a strictly positive minimum. Since~$M$ is the Hessian of~$-B_\epsilon((1+\lambda)s+z_w)$ at zero, Taylor's formula makes~$B_\epsilon$ strictly smaller than~$B_\epsilon(s)$ on the entire semicircle for sufficiently small radius.

Fix~$0<a<t_*/2$. When the radius is small, every height on the semicircle satisfies the constraint at relaxation~$a$. Indeed, the heights have the form~$(1+\lambda)s+z_w$, with~$1+\lambda>0$ tending to one and~$z_w$ tending to zero in~$C^2$. Multiply both sides of~\eqref{eq:control} for~$s$ by~$1+\lambda$ before comparing the right sides by uniform continuity of~$\phi$ on bounded first-order data and all controls. This uses no upper bound on the Hessian of~$s$.

The endpoint heights are~$s$ plus and minus a positive multiple of~$z$. The higher one lies in the interior of~$\mathcal K$ and the lower one lies outside~$\mathcal K$, since otherwise a member of~$\mathcal C_\epsilon$ would lie strictly below~$s$ everywhere. Continuity gives a height on the semicircle in~$\partial\mathcal K$, contradicting~\eqref{eq:bmin}.
\end{proof}

\subsection{The threshold and the passage to zero lower bound}\label{sub:limit}

\begin{proof}[Proof of Proposition~\ref{prop:lower}]
\emph{The least value on the boundary.}
We first prove
\begin{equation}\label{eq:threshold}
           \liminf_{\epsilon\downarrow0}
                    \min_{s\in\mathcal F_\epsilon} B_\epsilon(s)\ge1\,.
\end{equation}
If the inequality failed, we could choose minimizers~$s$ along a sequence~$\epsilon\downarrow0$ with~$B_\epsilon(s)\le b<1$. By~\eqref{eq:epsnorm},
\begin{equation*}
                    \epsilon\int_{S^n}s\,dV_g=O(\epsilon^{n/(n+1)})\,,
                                 \qquad\limsup B(s)<1\,.
\end{equation*}
The minimum of~$s/z$ is therefore bounded below uniformly along the sequence, since otherwise~\eqref{eq:deep} would apply on a subsequence. Also~$\min(s/z)\le1$ because~$z\in\mathcal C_\epsilon$ and~$s\in\mathcal F_\epsilon$. Now~\eqref{eq:shallow} gives a single~$t>0$ for which~$\int_{S^n}z\mathcal M[s+t z]\,dV_g$ has a uniform positive lower bound. At the unshifted height, \eqref{eq:criticalmass} gives~$\int_{S^n}z\mathcal M[s]\,dV_g=\epsilon\int_{S^n}z\,dV_g$. Thus by~\eqref{eq:timelike}, for all sufficiently late terms in the sequence,
\begin{equation}\label{eq:rowpos}
          M(e_0,(w,\lambda))\ge c>0\qquad
                         \text{for all directions satisfying }\eqref{eq:causal}\,,
\end{equation}
where~$c$ is independent of the term. At the same time, \eqref{eq:trace} gives
\begin{equation}\label{eq:smalltrace}
             -M(e_0,e_0)+\sum_{i=1}^{n+2} M(e_i,e_i)
                          =-(n+1)\epsilon\int_{S^n}s\,dV_g=o(1)\,.
\end{equation}

We show that~\eqref{eq:rowpos} and~\eqref{eq:smalltrace} force~$M$ to be positive definite on a plane containing~$e_0$. In~\eqref{eq:rowpos} the~$n+2$ components along the positive axes range over the closed unit ball. Minimizing the linear expression over that ball gives
\begin{equation*}
                       M(e_0,e_0)-\sqrt{\sum_{i=1}^{n+2} M(e_0,e_i)^2}\ge c\,.
\end{equation*}
In particular~$M(e_0,e_0)>0$. Replace each~$e_i$, $1\le i\le n+2$, by~$e_i-M(e_0,e_i)e_0/M(e_0,e_0)$ to make the new vector orthogonal to~$e_0$ with respect to~$M$. By~\eqref{eq:smalltrace}, the sum of the quadratic form on these vectors is
\begin{equation*}
 \begin{aligned}
  &\sum_{i=1}^{n+2}\left(M(e_i,e_i)-\frac{M(e_0,e_i)^2}{M(e_0,e_0)}\right)
    \\ &\quad=M(e_0,e_0)-\frac{\sum_{i=1}^{n+2} M(e_0,e_i)^2}{M(e_0,e_0)}
                           +o(1)\ge c+o(1)>0\,.
 \end{aligned}
\end{equation*}
For the last inequality, factor the difference of squares in the numerator. The smaller factor is at least~$c$ and the larger is at least~$M(e_0,e_0)$, so no upper bound on~$M(e_0,e_0)$ is needed. The quadratic form is therefore positive on at least one of the new vectors. That vector is~$M$-orthogonal to~$e_0$ and~$M(e_0,e_0)>0$, so the two span a plane excluded by Lemma~\ref{lem:critical}. This proves~\eqref{eq:threshold}.

\emph{Approaching the given height by boundary obstacles.}
Now fix the semiconvex admissible height~$s$ in Proposition~\ref{prop:lower}, with density lower bound zero and~$B(s)<1$. Suppose no smooth strictly admissible height lies strictly below~$s$ everywhere. Then no semiconvex admissible height does either, since a uniform gap would survive the approximations of Lemma~\ref{lem:positive}. Thus for each sufficiently small~$\epsilon>0$ the height~$s$ lies outside the interior of~$\mathcal K$ in~\eqref{eq:K}.

Fix~$\delta>0$. We will show that the segment from~$s$ to~$s+\delta z$ meets~$\partial\mathcal K$ for all sufficiently small~$\epsilon>0$. By Lemma~\ref{lem:positive} at lower bound zero, choose a smooth strictly admissible~$k$ with
\begin{equation*}
            \|k-s\|_\infty<\tfrac{\delta}{2}\min_{S^n}z\,.
\end{equation*}
Then~$k<s+\delta z$ everywhere. Strict admissibility and compactness give~$\min_{S^n}\mathcal M[k]>0$. For every
\begin{equation*}
        0<\epsilon<\min\big\{\min_{S^n}\mathcal M[k]\,,
                                   \min_{S^n}\mathcal M[z]\big\}\,,
\end{equation*}
we have~$k\in\mathcal C_\epsilon$, so~$s+\delta z\in\operatorname{int}\mathcal K$ by Lemma~\ref{lem:boundary}. Here~$k$ depends on~$\delta$, and the upper bound for~$\epsilon$ may tend to zero as~$\delta\downarrow0$.

Taking~$\delta=1$ first ensures entry into~$\mathcal K$ for all sufficiently small~$\epsilon$. Since~$\mathcal K$ is closed and~$s$ is not interior, we have
\begin{equation*}
 \delta_\epsilon=\min\{\lambda\ge0:s+\lambda z\in\mathcal K\}\,,
 \qquad v_\epsilon=s+\delta_\epsilon z\in\partial\mathcal K\,.
\end{equation*}
If~$s$ is already on the boundary, $\delta_\epsilon=0$. For each fixed~$\delta>0$ the preceding construction gives~$0\le\delta_\epsilon\le\delta$ for all sufficiently small~$\epsilon$. Thus~$\delta_\epsilon\to0$.

By the positive shift property after Lemma~\ref{lem:branch}, $v_\epsilon$ is admissible at lower bound zero. The heights have common first-order and local semiconvexity bounds because~$s$ is fixed, $z$ is smooth and~$0\le\delta_\epsilon\le1$. We need a constraint at the \emph{positive} lower bound to apply~\eqref{eq:edgeproj}. Section~\ref{sub:control} gives joint continuity of~$\phi$ even at lower bound zero, and~$t_*$ in~\eqref{eq:tstar} depends only on the fixed geometry. For small~$\epsilon$ changing the lower bound from zero to~$\epsilon$ therefore changes~$\phi$ by at most~$t_*/2$ uniformly on the bounded first-order data and all controls. Thus~$v_\epsilon$ satisfies the constraint for lower bound~$\epsilon$ at relaxation~$t_*/2<t_*$. By Lemma~\ref{lem:parameters}, $B(v_\epsilon)\to B(s)$, and~$\epsilon\int_{S^n}v_\epsilon\,dV_g\to0$. Consequently~\eqref{eq:edgeproj} gives
\begin{equation*}
         \min_{k\in\mathcal F_\epsilon}B_\epsilon(k)
                          \le B_\epsilon(v_\epsilon)\longrightarrow B(s)<1\,,
\end{equation*}
contradicting~\eqref{eq:threshold}.
\end{proof}

\section{Viewing the caps from hyperbolic space}\label{sec:interior}

We now let the center and threshold of a cap vary smoothly with~$\theta\in S^n$. We want to average the single-cap bound in~\eqref{eq:pointcap} over directions of observation. The contraction of the centers will enter the second variation through a comparison of quadratic forms. In Section~\ref{sec:reduction} we will change the thresholds near the uncovered set. The change introduces an error in the comparison of quadratic forms. We must control the spherical mean uniformly over the approximating geometries as the error tends to zero.

Fix~$\alpha<\beta<1$. Let~$a:S^n\to\mathbb R$ and~$Q:S^n\to\mathbb R^{n+1}$ be smooth and suppose that, for some~$\delta\ge0$,
\begin{align}
 W_a&\ge\beta d_a\,\mathrm{II},\qquad |Q|^2=1+a^2,\label{eq:Qa}\\
 |dQ|^2-da\otimes da&\le g+\delta\,\frac{z}{L_{e_0}}(1+a^2)\,\mathrm{II}\,.
                                                        \label{eq:metric}
\end{align}
In~\eqref{eq:metric}, $|dQ|^2$ denotes the quadratic form with value~$|dQ(\xi)|^2$ on~$\xi$. We take the density lower bound to be zero. By~\eqref{eq:Qa} the height~$a$ is strictly admissible, since~$(\beta I,1)$ is interior to~$\Gamma_n$.

Each~$\theta$ gives a cap~$Q(\theta)\cdot\omega>a(\theta)$, with center~$Q(\theta)/\sqrt{1+a(\theta)^2}$. For an observer~$w=(v,\kappa)\in\mathbb H^{n+1}$ define the obstacle
\begin{equation}\label{eq:X}
        X(w)=\kappa a-v\cdot Q,\qquad X(0,1)=a\,.
\end{equation}
As~$w=(\sinh\rho\,\omega,\cosh\rho)$ moves out along a ray, $X(w)(\theta)$ tends to~$-\infty$ whenever~$\omega$ lies in that open cap. The cap fraction in~\eqref{eq:pointcap} with lower integration limit~$X(w)(\theta)$ then tends to one. A maximum of such fractions detects coverage by at least one cap.

\begin{proposition}\label{prop:average}
Given~$\rho>0$, suppose
\begin{equation}\label{eq:allow}
      \delta\le\frac{\beta-\alpha}{e^\rho\cosh\rho},\qquad
      C_\rho=\frac{2^{2n+2}}{1-\alpha}(1+e^{2\rho}\cosh^2\rho)\,.
\end{equation}
Then for every nonempty finite family of points~$\theta_i$,
\begin{equation}\label{eq:soft}
 \frac{1}{|S^n|}\int_{S^n}
      \max_i\frac{\displaystyle
       \int_{X(\sinh\rho\,\omega,\cosh\rho)(\theta_i)}^\infty
                           (1+t^2)^{-(n+1)/2}\,dt}
           {\displaystyle\int_{\mathbb R}(1+t^2)^{-(n+1)/2}\,dt}\,d\omega
       \ \le\ B(a)+\frac{C_\rho\delta}{n+1}(\cosh\rho-1)\,.
\end{equation}
In particular, the condition on~$\delta$ and the coefficient of the error are independent of~$u,e_0,a,Q$ and the number of points.
\end{proposition}

\subsection{The value below a moving obstacle}

For~$w=(\sinh\rho\,\omega,\cosh\rho)$ and any admissible~$k\le X(w)$, Lemma~\ref{lem:mass} bounds the maximum in~\eqref{eq:soft} by~$B(k)$, since~$k(\theta_i)\le X(w)(\theta_i)$ for every~$i$ and the integrand is positive. We therefore seek the least such upper bound,
\begin{equation}\label{eq:E}
 E(w)=\inf\{B(k): k\text{ is semiconvex and admissible},\ k\le X(w)\}\,,
                   \qquad \inf\varnothing=+\infty\,.
\end{equation}
When there is a competitor, Lemma~\ref{lem:compact} gives a greatest height~$s$, and~\eqref{eq:order} gives~$E(w)=B(s)$. In particular~$E(0,1)=B(a)$. Since each fraction is at most one, the maximum at~$w=(\sinh\rho\,\omega,\cosh\rho)$ is bounded by~$\min(1,E(w))$, even if there is no competitor.

\emph{Continuity of the truncated value.}
Consider a sequence of observers converging to~$w$. If the lower limit of the truncated values is less than one, pass to a subsequence realizing that limit with all values less than one. The corresponding greatest heights have a common upper bound from the obstacles and a common lower bound by~$\min s\ge-\max s$. The geodesic proof of~$\min s\ge-\max s$ in Lemma~\ref{lem:boundary} uses only admissibility at density lower bound zero. Lemma~\ref{lem:compact} gives a uniformly convergent subsequence whose limit is admissible and at most~$X(w)$. The value of~$B$ at the limiting height is the lower limit of the truncated values by Lemma~\ref{lem:parameters}. Since the limiting height is a competitor at~$w$, the lower limit is at least~$\min(1,E(w))$. The same inequality holds trivially if the lower limit is one. This proves lower semicontinuity of~$\min(1,E)$.

Upper semicontinuity is automatic where the truncated value is one. If~$E(w)<1$, Proposition~\ref{prop:lower} gives a smooth strictly admissible~$k<s$. Mix an arbitrarily small positive proportion of~$k$ into~$s$. The resulting admissible height has a uniform gap below~$X(w)$, so remains a competitor for all nearby observers. Let the proportion tend to zero to obtain upper semicontinuity.

\emph{Moving the gap.}
To bound the spherical mean we will construct, at each observer in the ball of radius~$\rho$, a local smooth upper support for~$\min(1,E)$ with Laplacian at most~$C_\rho\delta$ at the point of contact. Where~$E(w)\ge1$, the constant one already suffices. Fix~$w$ where~$E(w)<1$ and retain the greatest height~$s$ and its strict lower competitor~$k$. With~$k$ as the lower height, Proposition~\ref{prop:obstacle} at zero relaxation gives
\begin{equation}\label{eq:Y}
        Y=X(w)-s\ge0,\qquad Y\mathcal M[s]\,dV_g=0\,.
\end{equation}
To avoid differentiating the greatest height as the observer moves, keep the gap~$Y$ fixed up to a positive factor. For~$(w',\lambda)$ near~$(w,1)$ we claim that
\begin{equation}\label{eq:trialcomp}
       s'=X(w')-\lambda Y,\qquad E(w')\le B(s')\,.
\end{equation}
Although~$s'$ need not be admissible, the uniform gap between~$k$ and~$s$ gives~$k<s'\le X(w')$ in a small neighborhood. Also~$s'=\lambda s+X(w')-\lambda X(w)$, a positive multiple of~$s$ plus a smooth function tending to zero in~$C^2$. As at the end of the proof of Lemma~\ref{lem:critical}, multiply~\eqref{eq:control} by~$\lambda$ and use uniform continuity of~$\phi$ to obtain the constraint for~$s'$ at relaxation~$t_*$. Apply Proposition~\ref{prop:obstacle} with obstacle~$s'$, lower height~$k$, $t_0=0$ and~$t_1=t_*$. The resulting admissible height lies below~$s'$ and hence below~$X(w')$, so it is a competitor at~$w'$. Its value is at most~$B(s')$, proving~\eqref{eq:trialcomp}.

There is a second use of the free factor~$\lambda$. Keep~$w'=w$ and take~$\lambda=1+\tau$. By~\eqref{eq:trialcomp}, $B(s-\tau Y)\ge E(w)=B(s)$ for small~$\tau$ of either sign. Parameter smoothness in Lemma~\ref{lem:parameters} gives
\begin{equation}\label{eq:minimum}
           \left.\frac{d^2}{d\tau^2}B(s-\tau Y)\right|_{\tau=0}\ge0\,.
\end{equation}

\subsection{The Laplacian of a smooth upper support}\label{sub:trial}

An ambient linear function on~$\mathbb H^{n+1}$ has Laplacian equal to~$n+1$ times the function. For such dependence on the observer, the first variation term in the Laplacian of~$B$ will cancel against the trace calculation of Lemma~\ref{lem:sphere}. We therefore choose the factor in~\eqref{eq:trialcomp} to make~$s'$ linear in the ambient coordinates of~$w'=(v',\kappa')$. The choice~$\lambda=\kappa'/\kappa$ changes only the last component of the vector paired with~$w'$,
\begin{equation}\label{eq:trial}
       s'=X(w')-\frac{\kappa'}{\kappa}Y
                      =-\langle w',(Q,a-Y/\kappa)\rangle\,.
\end{equation}
By Lemma~\ref{lem:parameters}, $B(s')$ is a smooth function of~$w'$. By~\eqref{eq:trialcomp}, $B(s')$ touches~$\min(1,E)$ from above at~$w$, meaning equality at~$w$ and domination in a neighborhood. In what follows~$\nabla_{\mathbb H},\Delta_{\mathbb H}$ act on~$w'$, and we evaluate at~$w'=w$.

\begin{lemma}\label{lem:lap}
With~$\mathcal A$ evaluated at~$s$, we have
\begin{equation}\label{eq:laplace}
 \begin{aligned}
  -\Delta_{\mathbb H} B(s')
      ={}&\int_{S^n}\mathcal A:(g+da\otimes da-|dQ|^2)\,dV_g\\
         &+\frac2\kappa\int_{S^n}Y\mathcal M'_s[a]\,dV_g
           +\frac1{\kappa^2}\left.\frac{d^2}{d\tau^2}B(s-\tau Y)\right|_{\tau=0}\,.
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
For a fixed vector~$V$, the hyperbolic gradient of~$-\langle w',V\rangle$ is~$-V-\langle w',V\rangle w'$. Differentiating and taking the tangential part gives the function itself times the hyperbolic metric as Hessian. Hence~$\Delta_{\mathbb H}s'=(n+1)s$. To compute the contribution of the first derivatives of~$s'$, we compare two kernels on the parameter sphere,
\begin{equation*}
 \begin{aligned}
   G(\theta,\theta')&=\langle b(\theta),b(\theta')\rangle,\\
   G_Q(\theta,\theta')&=Q(\theta)\cdot Q(\theta')-a(\theta)a(\theta')\,.
 \end{aligned}
\end{equation*}
In the gradient pairing, add and subtract~$G$. The copy of~$G$ supplies the term needed for the trace calculation. The difference~$G_Q-G$ will recover the metric comparison by differentiation along the diagonal. By~\eqref{eq:trial} and the gradient formula,
\begin{equation}\label{eq:polar}
 \begin{aligned}
 \nabla_{\mathbb H}s'(\theta)\cdot\nabla_{\mathbb H}s'(\theta')
    ={}&G(\theta,\theta')+s(\theta)s(\theta')+(G_Q-G)(\theta,\theta')\\
      &+\frac{Y(\theta)a(\theta')+a(\theta)Y(\theta')}{\kappa}
                       -\frac{Y(\theta)Y(\theta')}{\kappa^2}\,.
 \end{aligned}
\end{equation}
The two kernels~$G_Q,G$ equal one on the diagonal. By symmetry, each first derivative of their difference vanishes there. Differentiate the identity~$\left.d_{\theta'}(G_Q-G)\right|_{\theta'=\theta}=0$ along the diagonal. The derivative of the first argument contributes the mixed derivative, and the derivative of the second contributes the Hessian in~$\theta'$. The derivatives sum to zero. On the diagonal the mixed derivative of~$G_Q$ is~$|dQ|^2-da\otimes da$, and the mixed derivative of~$G$ is~$\langle db,db\rangle=g$. Thus
\begin{equation*}
       \left.\nabla^2_{g,\theta'}(G_Q-G)\right|_{\theta'=\theta}
                       =g+da\otimes da-|dQ|^2\,.
\end{equation*}

First suppose~$s$ is smooth. By~\eqref{eq:sphDB} and the chain rule for two derivatives,
\begin{equation*}
 -\Delta_{\mathbb H}B(s')=(n+1)\int_{S^n}s\mathcal M[s]\,dV_g
  +\int_{S^n}\left.\mathcal M'_s
     \big[\nabla_{\mathbb H}s'(\theta)\cdot\nabla_{\mathbb H}s'(\cdot)\big]
                \right|_{\theta}\,dV_g\,.
\end{equation*}
In the second integral hold~$\theta$ fixed, apply~$\mathcal M'_s$ in the second variable and then evaluate on the diagonal. By the homogeneity calculation in the proof of Lemma~\ref{lem:sphere}, the combination~$G(\theta,\theta')+s(\theta)s(\theta')$ contributes~$-(n+1)s\mathcal M[s]$, canceling the first integral. The value and first derivatives of~$G_Q-G$ vanish on the diagonal. Only the second-order coefficient~$\mathcal A$ in~\eqref{eq:div} therefore contributes, giving the first integral in~\eqref{eq:laplace}. The two terms involving both~$Y$ and~$a$ give equal integrals by Lemma~\ref{lem:div}. For the last term use
\begin{equation*}
  -\int_{S^n}Y\mathcal M'_s[Y]\,dV_g
             =\left.\frac{d^2}{d\tau^2}B(s-\tau Y)\right|_{\tau=0}\,.
\end{equation*}

For semiconvex~$s$ take smooth approximations with uniform local semiconvexity and replace~$s$ accordingly in~$Y=X(w)-s$. The identity for smooth heights did not require admissibility. By Lemma~\ref{lem:parameters}, both second parameter derivatives converge, the measures in the two integrals of~\eqref{eq:laplace} converge weakly and the factors approximating~$Y$ converge uniformly. We obtain~\eqref{eq:laplace} without applying the linearization directly to the nonsmooth gap.
\end{proof}

\subsection{Controlling the error and taking the spherical mean}

\begin{proof}[Proof of Proposition~\ref{prop:average}]
\emph{Combining the two weights.}
Fix~$\rho>0$. In the closed hyperbolic ball~$1\le\kappa\le\cosh\rho$, take first a point with~$E(w)<1$. The first term of~\eqref{eq:laplace} involves the metric comparison~\eqref{eq:metric} paired with the positive semidefinite measure~$\mathcal A\,dV_g$. For the second term, multiply~\eqref{eq:positive} by~$Y\ge0$. The potentially negative term vanishes because~$Y\mathcal M[s]\,dV_g=0$ by~\eqref{eq:Y}. The last term is nonnegative by~\eqref{eq:minimum}. Together we have
\begin{equation}\label{eq:joint}
  -\Delta_{\mathbb H}B(s')\ge
     \int_{S^n}\left(\frac{2(\beta-\alpha)}{\kappa}\,Yd_a
                    -\delta\frac{z}{L_{e_0}}(1+a^2)\right)
                              (\mathcal A:\mathrm{II})\,dV_g\,.
\end{equation}
The error carries the weight~$1+a^2$, whereas~\eqref{eq:weight} controls~$1+s^2$. We must retain the positive term with~$Yd_a$ to account for the difference. Since~$\kappa a-v\cdot Q=s+Y$ and~$|Q|=\sqrt{1+a^2}\le|a|+1$,
\begin{equation*}
     e^{-\rho}|a|\le(\kappa-|v|)|a|\le |s|+Y+\sinh\rho\,.
\end{equation*}
Multiply by~$2e^\rho |a|$. For the part without~$Y$, use
\begin{equation*}
    2 e^\rho |a|(|s|+\sinh\rho)
            \le a^2+e^{2\rho}(|s|+\sinh\rho)^2
            \le a^2+e^{2\rho}\cosh^2\rho\,(1+s^2)\,.
\end{equation*}
In the term containing~$Y$, use~$|a|Y\le d_aY$. Moving~$a^2$ back to the left gives
\begin{equation*}
    1+a^2\le(1+e^{2\rho}\cosh^2\rho)(1+s^2)+2e^\rho Yd_a\,.
\end{equation*}
After substitution in~\eqref{eq:joint}, the coefficient of~$Yd_a$ is at least~$2(\beta-\alpha)/\cosh\rho-2\delta e^\rho$, since~$z/L_{e_0}\le1$ and~$\kappa\le\cosh\rho$. Condition~\eqref{eq:allow} makes the coefficient nonnegative. Dropping the remaining term in~$Yd_a$ and using~\eqref{eq:weight}, we obtain
\begin{equation}\label{eq:almost}
 \begin{aligned}
 \Delta_{\mathbb H}B(s')
   &\le\delta(1+e^{2\rho}\cosh^2\rho)
     \int_{S^n}\frac{z}{L_{e_0}}(1+s^2)\,
                (\mathcal A:\mathrm{II})\,dV_g\\
   &\le C_\rho\delta B(s)\le C_\rho\delta\,.
 \end{aligned}
\end{equation}
The last inequality uses~$B(s)=E(w)<1$. Where the truncated value equals one, the constant one touches from above. Thus at each point of the closed ball there is a local smooth upper support for~$\min(1,E)$ whose hyperbolic Laplacian at the contact point is at most~$C_\rho\delta$.

\emph{From upper supports to a spherical mean.}
We want to compare the mean on the boundary sphere with the value at~$(0,1)$. Take a finite weighted average of spatial rotations of~$\min(1,E)$, with nonnegative weights summing to one. Rotations act by hyperbolic isometries, so by averaging the corresponding upper supports we retain exactly the same Laplacian bound at each point. The center value stays fixed. On the sphere of radius~$\rho$ we can make these finite averages converge uniformly to the constant
\begin{equation*}
       \frac1{|S^n|}\int_{S^n}
                 \min\big(1,E(\sinh\rho\,\omega,\cosh\rho)\big)\,d\omega\,.
\end{equation*}
Indeed, integrate the rotated functions against the invariant probability measure used in the proof of Lemma~\ref{lem:compact}. Right invariance and transitivity make the integral independent of~$\omega$. Averaging over~$\omega$ and using rotation invariance of area identifies the common value with the displayed mean. Partition the compact rotation group into finitely many measurable pieces of small diameter and choose one representative per piece, weighted by its measure. Uniform continuity gives the desired uniform approximation.

Subtract~$(C_\rho\delta/(n+1)+\eta)\kappa$ from each finite average, where~$\eta>0$. Since~$\Delta_{\mathbb H}\kappa=(n+1)\kappa$ and~$\kappa\ge1$, the corresponding upper support of the difference has strictly negative Laplacian at the contact point. The continuous difference cannot attain its minimum in the interior of the ball, since then the upper support would also have a local minimum there. Hence the boundary minimum is at most the value at the center. Pass to the uniform limit on the boundary and let~$\eta\downarrow0$. The spherical mean is at most
\begin{equation*}
       \min(1,E(0,1))+\frac{C_\rho\delta}{n+1}(\cosh\rho-1)\,.
\end{equation*}
The pointwise comparison after~\eqref{eq:E} and~$E(0,1)=B(a)$ now give~\eqref{eq:soft}.
\end{proof}

\section{Recovering the covered area from a support function}\label{sec:reduction}

\subsection{Moving the centers by one smooth map}\label{sec:cap}

We return to the finite family in Theorem~\ref{thm:sphere}. First suppose a single smooth nonexpansive map moves all the centers. On the unit sphere, a map is nonexpansive for chordal distance exactly when it is nonexpansive for spherical distance.

\begin{lemma}\label{lem:cap}
Let~$f:S^n\to S^n$ be smooth and nonexpansive. For any nonempty finite family of~$p_i\in S^n$ and~$-1<h_i<1$ we have
\begin{equation}\label{eq:funion}
 \left|\bigcup_i\{\omega\in S^n:f(p_i)\cdot\omega>h_i\}\right|
       \le\left|\bigcup_i\{\omega\in S^n:p_i\cdot\omega>h_i\}\right|\,.
\end{equation}
\end{lemma}

If the initial closed caps cover the sphere, the open union has full area because each cap boundary has area zero. Henceforth suppose a point lies outside the closed caps. Set
\begin{equation}\label{eq:body}
 K=\big\{\xi\in\mathbb R^{n+1}:|\xi|\le1,\ p_i\cdot\xi\le h_i\text{ for all }i\big\}\,,
      \qquad u_0(\theta)=\max_{\xi\in K}\theta\cdot\xi\,.
\end{equation}
Move the uncovered point slightly toward the origin to obtain a point~$p$ satisfying all the inequalities strictly. Then~$K$ contains a ball about~$p$, so~$u_0(\theta)-p\cdot\theta$ has a positive lower bound. Moreover,
\begin{equation}\label{eq:allcaps}
        \{u_0<1\}=\bigcup_i\{\theta:p_i\cdot\theta>h_i\},\qquad
                           u_0(p_i)\le h_i\,.
\end{equation}
Indeed, $u_0(\theta)=1$ precisely when~$\theta\in K$, since only~$\xi=\theta$ in the unit ball gives~$\theta\cdot\xi=1$. The second assertion follows from the defining inequalities even for redundant half-spaces.

After smoothing and slightly shrinking the body we could take~$a=Z$, the cotangent of the cap radius. Then every direction~$\theta$ belongs to the auxiliary cap with that same center before we apply~$f$, because~$u(\theta)<1$. Lemma~\ref{lem:primitive} gives~$B(Z)=1$ regardless of how much of the sphere the original finite family covered. We must remove the contribution of the uncovered directions. By~\eqref{eq:allcaps} these are exactly the directions where~$u_0=1$. The regularization below keeps the support function equal to one on most of the uncovered set before shrinking the body, producing very large values of~$Z$ there. We will raise the height still further there to make its contribution vanish, while retaining~\eqref{eq:Qa} and~\eqref{eq:metric} with~$\delta\to0$.

\subsection{Smoothing near the uncovered set}\label{sub:smooth}

For~$0<\eta<1$, choose a smooth nonnegative probability kernel~$\varphi_\eta$ on the rotation group supported in~$\|F-I\|\le\eta$. With the invariant probability measure from Section~\ref{sub:compact}, let
\begin{equation*}
     u_\eta(\theta)=(1-\eta)\int u_0(F\theta)\varphi_\eta(F)\,dF+\eta\,.
\end{equation*}
The rotational average smooths the support function, and the extra constant will give a strict lower bound for~$\nabla_\sigma^2 u_\eta+u_\eta\sigma$. We have~$-1<u_\eta\le1$ and~$u_\eta\to u_0$ uniformly. At each interior point of~$\{u_0=1\}$ the average equals one for all sufficiently small~$\eta$, so~$u_\eta=1$ there. The boundary of~$\{u_0=1\}$ lies in the union of finitely many cap boundaries of area zero. Thus~\eqref{eq:allcaps} and dominated convergence give
\begin{equation}\label{eq:uarea}
      |\{u_\eta<1\}|\longrightarrow
                  \left|\bigcup_i\{\theta:p_i\cdot\theta>h_i\}\right|\,.
\end{equation}

Extend~$u_0$ by homogeneity of degree one along rays. The extension is convex as a supremum of linear functions and~$1$-Lipschitz since~$K$ lies in the unit ball. Rotational averaging preserves both properties. For a smooth function~$u$ on the sphere, the Euclidean gradient of its degree-one extension at~$\theta$ is~$u\theta+\nabla_\sigma u$, and the Euclidean Hessian on the tangent space is~$\nabla_\sigma^2u+u\sigma$, by differentiation. The added constant in~$u_\eta$ extends as~$\eta|\xi|$, so
\begin{equation}\label{eq:smoothA}
    \nabla_\sigma^2u_\eta+u_\eta\sigma\ge\eta\sigma,\qquad
            |u_\eta\theta+\nabla_\sigma u_\eta|\le1\,.
\end{equation}

The metric and second fundamental form in~\eqref{eq:g} involve the first two derivatives of the support function, divided by factors that may tend to zero. We therefore examine the derivatives of~$u_\eta$ at points where~$u_\eta=1$. In fact, every derivative of~$1-u_\eta$ vanishes at each such point. Indeed, equality of the average to one forces~$u_0(F\theta)=1$ throughout the support of the kernel. For a nearby rotation~$F'$ we have
\begin{equation*}
  1-u_\eta(F'\theta)
       =(1-\eta)\int(1-u_0(F\theta))
                                  \varphi_\eta(F(F')^{-1})\,dF\,.
\end{equation*}
All derivatives of the translated kernel at~$F'=I$ are still supported in the original support. Thus every derivative in~$F'$ vanishes there after integration. Since we can choose~$F'$ locally and smoothly to take~$\theta$ to a nearby point, all the asserted derivatives vanish.

Fix~$\eta$ sufficiently small. In the rest of this section~$\epsilon>0$ is a shrinkage parameter and the density lower bound stays zero. Set
\begin{equation}\label{eq:shrink}
             u=(1-\epsilon)u_\eta,\qquad
                    e_0=(p,1)/\sqrt{1-|p|^2}\,.
\end{equation}
By~\eqref{eq:smoothA} all the inequalities in~\eqref{eq:source} are now strict. The positive lower bound on~$u_0(\theta)-p\cdot\theta$ ensures~$u(\theta)>p\cdot\theta$ throughout the sphere once we choose~$\eta$ small enough and then~$\epsilon$ small enough. We may now use the results of Sections~\ref{sec:variation}--\ref{sec:interior}.

\subsection{Raising the height near the uncovered directions}\label{sub:lift}

Recall~$Z=u/r$. With~$\eta$ fixed, let~$\epsilon\downarrow0$. At a point where~$u_\eta<1$, the value of~$Z$ stays bounded. Where~$u_\eta=1$, the height~$Z$ grows on the order of~$\epsilon^{-1/2}$. To separate these regimes take~$L=\epsilon^{-1/4}$. The integral per unit of round area will be bounded by a constant times~$(ra)^{-n}$ in the modified region, as we show in~\eqref{eq:decay}. Thus on~$\{u_\eta=1\}$ we want~$ra\to\infty$. There~$rZ=u\to1$, so we need~$a/Z\to\infty$. Adding a quadratic term for large~$Z$ makes this ratio grow like~$Z/L$ while keeping the first two derivatives under control.

Choose a smooth function~$0\le\chi\le1$ equal to zero on~$(-\infty,1]$ and to one on~$[2,\infty)$. Put
\begin{equation}\label{eq:lift}
 \begin{aligned}
       a&=\varphi(Z),\qquad
       \varphi(t)=t+\frac{t^2}{L}\chi(t/L),\\
       Q(\theta)&=\sqrt{1+a(\theta)^2}\,f(\theta)\,.
 \end{aligned}
\end{equation}
On~$Z\le L$ we have~$a=Z$, so the cap~$Q(\theta)\cdot\omega>a(\theta)$ is precisely~$f(\theta)\cdot\omega>u(\theta)$. Fix~$\alpha<\beta<1$. We verify~\eqref{eq:Qa} and~\eqref{eq:metric} for small~$\epsilon$ with~$\delta=O(L^{-2})$.

\paragraph{Geometry for large~\texorpdfstring{$Z$}{Z}.}
On~$\{Z\ge L\}$ both~$u$ and~$u_\eta$ tend uniformly to one. All limits in the following estimates are uniform on this varying set, which is eventually empty if~$\{u_\eta=1\}$ is empty. Since~$u_\eta$ is fixed and its Hessian vanishes at level one, we have
\begin{equation}\label{eq:flat}
      \nabla_\sigma^2u=o(1),\qquad |\nabla_\sigma u|_\sigma=o(r)\,.
\end{equation}
For the gradient estimate, fix~$\lambda>0$. On a neighborhood of~$\{u_\eta=1\}$ we have~$\|\nabla_\sigma^2u\|\le\lambda$. Start at a point of~$\{Z\ge L\}$ and follow the round geodesic with initial velocity~$\nabla_\sigma u/\lambda$ up to time one. Since the gradient tends to zero uniformly on~$\{Z\ge L\}$, the segment remains in that neighborhood for small~$\epsilon$. Taylor's inequality and~$u\le1$ at the endpoint give~$|\nabla_\sigma u|_\sigma^2\le2\lambda(1-u)$. Since~$r^2=(1-u)(1+u)$ and~$\lambda$ was arbitrary, we obtain~\eqref{eq:flat}.

Substitution in~\eqref{eq:source}, \eqref{eq:g} and~\eqref{eq:z} gives
\begin{equation}\label{eq:round}
  R/r^2\to1,\qquad r^2g\to\sigma,\qquad r^2\mathrm{II}\to\sigma,\qquad
                       z/L_{e_0}\to1\,.
\end{equation}
For the last limit use~$x-\theta\to0$ and~$1-p\cdot\theta\ge1-|p|>0$. In particular, $z$ and~$L_{e_0}$ are comparable to~$1/r$. Also
\begin{equation}\label{eq:Z}
 \frac{d_Z}{Z}=\frac{1}{\sqrt R\,Z}\longrightarrow1,\qquad
 \frac{|\nabla_g Z|_g}{Z}\longrightarrow0,\qquad W_Z=d_Z\,\mathrm{II}\,,
\end{equation}
since~$Z=z_{(0,1)}$ and~$L_{(0,1)}=1/\sqrt R$ in~\eqref{eq:ambient}.

\paragraph{The second-order constraint.}
On~$\{Z\ge L\}$ we have~$a\ge Z$ and~$|Z\varphi'(Z)|+|Z^2\varphi''(Z)|\le C a$. On~$[L,2L]$ this follows from the fixed derivative bounds of the cutoff, and above~$2L$ we can differentiate the quadratic formula directly. Since~$\nabla_g a=\varphi'(Z)\nabla_g Z$, \eqref{eq:Z} gives~$d_a/a\to1$. Moreover,
\begin{equation*}
 W_a=\varphi'(Z)W_Z+(a-Z\varphi'(Z))g+
                       \varphi''(Z)\,dZ\otimes dZ\,.
\end{equation*}
By~\eqref{eq:round} and~\eqref{eq:Z}, $W_Z/Z-g=o(1)$ in the~$g$-norm. The last term in the expression for~$W_a$ is~$o(a)$ in the same norm. Thus~$W_a/a=g+o(1)$ and~$\mathrm{II}=g+o(1)$, which give~$W_a\ge\beta d_a\,\mathrm{II}$ since~$\beta<1$. On~$\{Z\le L\}$ the same inequality follows from~$a=Z$ and~$W_Z=d_Z\mathrm{II}$. This proves~\eqref{eq:Qa}.

\paragraph{The metric comparison.}
Since~$|f|=1$ and~$|df|^2\le\sigma$, differentiation of~$Q$ and~$b=(\sqrt{1+Z^2}\,\theta,Z)$ gives
\begin{equation}\label{eq:formdiff}
 \begin{aligned}
   |dQ|^2-da\otimes da
        &=(1+a^2)|df|^2-\frac{da\otimes da}{1+a^2},\\
   g&=(1+Z^2)\sigma-\frac{dZ\otimes dZ}{1+Z^2}\,.
 \end{aligned}
\end{equation}
On~$\{Z\le L\}$ we may take zero error in~\eqref{eq:metric} by comparing the two lines with~$a=Z$. On~$\{Z\ge L\}$ the first line is at most~$(1+a^2)\sigma$. By~\eqref{eq:round} and~$r^2=1/(1+Z^2)$, for all sufficiently small~$\epsilon$,
\begin{equation*}
     \sigma\le 2r^2\mathrm{II}
              \le \frac{4}{L^2}\frac{z}{L_{e_0}}\mathrm{II}\,.
\end{equation*}
Thus we can take~$\delta=4/L^2$ in~\eqref{eq:metric} on the entire sphere. The estimate requires no uniform upper bound on~$a/Z$ in the modified region.

\subsection{The change in the integral}\label{sub:cost}

For fixed~$\eta$ we claim that
\begin{equation}\label{eq:cost}
              \lim_{\epsilon\downarrow0} B(a)
                   =\frac{|\{u_\eta<1\}|}{|S^n|}\,.
\end{equation}
Both heights agree where~$Z<L$, and~$B(Z)=1$. In the limit the region~$\{Z\ge L\}$ contributes zero to~$B(a)$ and the area fraction of~$\{u_\eta=1\}$ to~$B(Z)$. We will compute both contributions with~$\eta$ fixed.

\paragraph{The new contribution.}
On~$\{Z\ge L\}$ we have~$d_{a+t z}\ge a+t z$ for~$t\ge0$. In a~$g$-orthonormal frame the estimates just proved give~$\|W_{a+t z}\|=O(a+t z)$, since~$W_z=L_{e_0}\mathrm{II}$ and~$L_{e_0}$ is comparable to~$z$. Both~$\mathrm{II}$ and its inverse are uniformly bounded in that frame, and~$d_{a+t z}\le d_a+tL_{e_0}=O(a+t z)$. Write~$d\theta$ for round area. By~\eqref{eq:sphmass} and~\eqref{eq:round},
\begin{equation}\label{eq:decay}
 0\le\left(\int_0^\infty z\,\mathcal M[a+t z]\,dt\right)dV_g
    \le C r^{-n}\int_0^\infty\frac{z\,dt}{(a+t z)^{n+1}}\,d\theta
    \le C'(ra)^{-n}\,d\theta\,.
\end{equation}
The constants are independent of~$\epsilon$. Since~$ra\ge rZ=u\to1$ on~$\{Z\ge L\}$, the density on the right is uniformly bounded. Each fixed point with~$u_\eta<1$ eventually lies outside~$\{Z\ge L\}$. At each point with~$u_\eta=1$,
\begin{equation*}
    r=\sqrt{1-(1-\epsilon)^2},\qquad
    Z=(1-\epsilon)/r,\qquad Z/L\to\infty\,.
\end{equation*}
There, eventually~$ra=u(1+Z/L)\to\infty$. Multiply~\eqref{eq:decay} by the indicator of~$\{Z\ge L\}$ and use dominated convergence. The contribution of~$\{Z\ge L\}$ to~$B(a)$ tends to zero.

\paragraph{The original contribution.}
With~$Z$ in place of~$a$, \eqref{eq:decay} still gives a uniform bound for the density. To find the limit on~$\{u_\eta=1\}$ we use the local area identity~\eqref{eq:normalmass}. At such points the gradient and Hessian of~$u$ vanish, so
\begin{equation*}
      g=\sigma/r^2,\qquad \mathrm{II}=u g,\qquad
                                dV_g=r^{-n}\,d\theta\,.
\end{equation*}
In~\eqref{eq:normal} and~\eqref{eq:Jac} take~$w=(0,1)$. Here~$\rho$ is the polar radius of~$N$ about~$e_0$. Since~$N=e^{-\rho}e_0+\sinh\rho\,(e_0+\omega)$ and the time component of~$N$ is~$1/r$,
\begin{equation*}
   \sinh\rho\,(-\langle w,e_0+\omega\rangle)
                =1/r-e^{-\rho}/\sqrt{1-|p|^2}\,.
\end{equation*}
Also~$z/\sinh\rho\to1$ by~\eqref{eq:round} and~$\cosh\rho=L_{e_0}\to\infty$. Thus~\eqref{eq:Jac} gives on~$\{u_\eta=1\}$
\begin{equation*}
      \frac{d\Omega_{(0,1)}}{d\theta}
        =\frac{z}{\sinh\rho}
           \frac{u^n}{(1-r e^{-\rho}/\sqrt{1-|p|^2})^n}\longrightarrow1\,.
\end{equation*}
By~\eqref{eq:normalmass} and dominated convergence, the contribution of~$\{Z\ge L\}$ to~$B(Z)$ tends to~$|\{u_\eta=1\}|/|S^n|$. Subtracting this fraction from one proves~\eqref{eq:cost}.

\subsection{The order of the three limits}

\begin{proof}[Proof of Lemma~\ref{lem:cap}]
Keep~$\eta$ so small that~$u_\eta(p_i)<1$ for every index, possible by~\eqref{eq:allcaps} and~$h_i<1$. Apply Proposition~\ref{prop:average} at~$\theta_i=p_i$ to the data in~\eqref{eq:lift}. The admissible error in~\eqref{eq:allow} decreases as the observation radius grows, so fix~$\rho>0$ first. As~$\epsilon\downarrow0$, the error parameter~$\delta=4/L^2$ tends to zero and eventually satisfies~\eqref{eq:allow}. At each~$p_i$ the values of~$Z$ stay bounded, so eventually~$a=Z$ there. Hence
\begin{equation*}
  X(\sinh\rho\,\omega,\cosh\rho)(p_i)
       \longrightarrow
   \frac{\cosh\rho\,u_\eta(p_i)-\sinh\rho\,f(p_i)\cdot\omega}
                 {\sqrt{1-u_\eta(p_i)^2}}\,.
\end{equation*}
The integrand on the left of~\eqref{eq:soft} lies between zero and one. Dominated convergence allows us to use these limiting lower endpoints in~\eqref{eq:soft}. By~\eqref{eq:cost} the right side tends to~$|\{u_\eta<1\}|/|S^n|$.

Now let~$\rho\to\infty$. For any~$\omega$ with~$f(p_i)\cdot\omega>u_\eta(p_i)$ for some~$i$, the corresponding lower limit tends to~$-\infty$, so the maximum tends to one. By nonnegativity and Fatou's lemma,
\begin{equation*}
       \left|\bigcup_i\{\omega:f(p_i)\cdot\omega>u_\eta(p_i)\}\right|
                       \le|\{u_\eta<1\}|\,.
\end{equation*}
Finally let~$\eta\downarrow0$. If~$f(p_i)\cdot\omega>h_i$, the union on the left eventually contains~$\omega$ since~$u_\eta(p_i)\to u_0(p_i)\le h_i$. Another application of Fatou's lemma and~\eqref{eq:uarea} prove~\eqref{eq:funion}.
\end{proof}

\section{From smooth maps to finite contractions}\label{sec:finish}

\subsection{Unions and intersections of spherical caps}\label{sec:finite}

\begin{proof}[Proof of Theorem~\ref{thm:sphere}]
Given the initial and final unit vectors with
\begin{equation}\label{eq:gram}
                      q_i\cdot q_j\ge p_i\cdot p_j
                            \qquad\text{for all }i,j\,,
\end{equation}
we first approximate the prescribed images~$p_i\mapsto q_i$ by smooth nonexpansive maps of~$S^n$ to itself. Repeated initial vectors have the same image by~\eqref{eq:gram}, so we can treat them as a single point during the extension.

\emph{When no closed hemisphere contains the images.}
If the origin were outside or on the boundary of the convex hull of the~$q_i$, a separating hyperplane through the origin would place all the~$q_i$ in a closed hemisphere. Thus the origin is interior to the convex hull. We can therefore find weights~$\lambda_i>0$ for \emph{all} indices with~$\sum_i\lambda_i q_i=0$. Indeed, for each~$i$ express a small negative multiple~$-t q_i$ as a convex combination of the given vectors. Move~$tq_i$ to the same side as that combination and add the resulting relations over~$i$. By~\eqref{eq:gram},
\begin{equation*}
       0\le\left|\sum_i\lambda_i p_i\right|^2
             \le\left|\sum_i\lambda_i q_i\right|^2=0\,.
\end{equation*}
Every difference in~\eqref{eq:gram} has a positive weight in the difference of the squared norms, so equality holds for each pair. The two Gram matrices coincide. Matching linear combinations with the same coefficients gives a well-defined isometry of the spans, which extends to an orthogonal map of~$\mathbb R^{n+1}$.

\emph{Extension within a closed hemisphere.}
Now fix a unit vector~$e$ such that~$e\cdot q_i\ge0$ for all~$i$. For a new unit vector~$p$, first look for an image in the closed unit ball, where the constraints are convex. We seek~$|w|\le1$ such that
\begin{equation}\label{eq:extend}
                            w\cdot q_i\ge p\cdot p_i\quad\text{for all }i\,.
\end{equation}
Otherwise, the compact convex set~$\{(w\cdot q_i)_i:|w|\le1\}$ and the closed convex set~$\{(t_i)_i:t_i\ge p\cdot p_i\}$ are disjoint. Strictly separate them with the first on the lower side. Since the second set is unbounded in each positive coordinate direction, all components~$\lambda_i$ of the separating vector are nonnegative. Taking the supremum on the first set and the infimum on the second yields
\begin{equation*}
 \left|\sum_i\lambda_i q_i\right|
     <p\cdot\sum_i\lambda_i p_i
     \le\left|\sum_i\lambda_i p_i\right|
     \le\left|\sum_i\lambda_i q_i\right|\,,
\end{equation*}
where the last inequality follows by squaring and applying~\eqref{eq:gram}. This contradiction proves existence of~$w$.

To place the image on the unit sphere while preserving the inequalities, move along~$e$ to
\begin{equation*}
         q=w+\left(\sqrt{(e\cdot w)^2+1-|w|^2}-e\cdot w\right)e\,.
\end{equation*}
The coefficient of~$e$ is nonnegative, so~\eqref{eq:extend} still holds, and~$e\cdot q\ge0$. The enlarged family thus satisfies~\eqref{eq:gram} in the same hemisphere. Add a countable dense set one point at a time. The nonexpansive map on the dense set extends by continuity to a nonexpansive map~$f$ on the whole sphere with image in the closed hemisphere.

\emph{Smoothing without increasing distances.}
Convolution preserves a Lipschitz bound but may move values inside the unit ball. We will use the hemisphere direction to make all lengths at least one before normalization. Extend~$f$ by~$f(t\omega)=t f(\omega)$ for~$t\ge0$. The extension is nonexpansive in Euclidean distance since for~$s,t\ge0$,
\begin{equation}\label{eq:ray}
 |s f(\omega)-t f(\omega')|^2
     =(s-t)^2+st|f(\omega)-f(\omega')|^2
     \le |s\omega-t\omega'|^2\,.
\end{equation}
Convolving with a smooth nonnegative probability kernel supported in the ball of radius~$\eta$ gives a nonexpansive~$f_\eta$ with~$|f_\eta-f|\le\eta$. On the unit sphere, for~$\delta>0$,
\begin{equation*}
      |f_\eta(\omega)+\delta e|\ge |f(\omega)+\delta e|-\eta
                             \ge\sqrt{1+\delta^2}-\eta\,.
\end{equation*}
Choose~$0<\eta<\sqrt{1+\delta^2}-1$. Restrict~$f_\eta+\delta e$ to the unit sphere and divide each value by its length. The resulting map is smooth. It remains nonexpansive by the expansion of squared distance in~\eqref{eq:ray}. When both lengths are at least one, normalization eliminates the squared difference of lengths and reduces their product to one. As~$\delta\downarrow0$, the resulting maps converge uniformly to~$f$ on the sphere.

\emph{Passing to the caps.}
Each equality set~$p_i\cdot\omega=h_i$ or~$q_i\cdot\omega=h_i$ has area zero, so we may interchange open and closed caps throughout. For unions, we can discard thresholds at least one, and a threshold at most~$-1$ gives full area at both ends. If all caps have been discarded, both unions have zero area. For any remaining family, apply Lemma~\ref{lem:cap} to the smooth maps just constructed. Off the finitely many final cap boundaries the indicators of the unions converge pointwise. Dominated convergence gives the union inequality.

Replacing~$p_i,q_i,h_i$ by~$-p_i,-q_i,-h_i$ preserves~\eqref{eq:gram}. The new open caps are the complements of the original closed caps. Apply the union inequality to the complements and subtract from~$|S^n|$ to obtain the intersection inequality.
\end{proof}

\subsection{Euclidean balls as limits of small caps}\label{sec:euclid}

\begin{proof}[Proof of Theorem~\ref{thm:kp}]
We will put the two configurations into a shrinking chart on the sphere. A small distortion could spoil equality in a distance constraint. We first give every pair of distinct initial centers a strict distance inequality. Fix~$0<\lambda<1$ and replace the final centers by~$\lambda q_i$. For~$p_i\ne p_j$ we then have~$|\lambda q_i-\lambda q_j|\le\lambda|p_i-p_j|<|p_i-p_j|$. For small~$\epsilon>0$ map~$p_i$ and~$\lambda q_i$ into the sphere by
\begin{equation}\label{eq:chart}
                     x\longmapsto
        \left(\epsilon x,\sqrt{1-\epsilon^2|x|^2}\right)\in S^n\,.
\end{equation}
The chordal distance between the images of two points, divided by~$\epsilon$, tends to the original Euclidean distance. Indeed, the last component in~\eqref{eq:chart} is~$1+O(\epsilon^2)$ uniformly on bounded sets. Thus for distinct initial centers the strict inequalities persist for all sufficiently small~$\epsilon$. Coincident initial centers still have coincident images at the final configuration. Since the family is finite, we can choose a common range of~$\epsilon$ for which~\eqref{eq:gram} holds for every pair.

At both ends give cap~$i$ chordal radius~$\epsilon r_i$, equivalently threshold~$1-\epsilon^2r_i^2/2$. Apply Theorem~\ref{thm:sphere} to these closed caps. For small~$\epsilon$ all the caps lie in the upper hemisphere. If the image of~$x$ under~\eqref{eq:chart} is in the cap centered at the image of~$p_i$, the first~$n$ coordinates alone give~$|x-p_i|\le r_i$. At the other end we obtain~$|x-\lambda q_i|\le r_i$. Thus all the unions and intersections in~$x$ coordinates lie in one fixed bounded ball. Off the finitely many Euclidean ball boundaries the individual cap indicators converge to those of~$B(p_i,r_i)$ and~$B(\lambda q_i,r_i)$, and so do the indicators of the corresponding unions and intersections. This includes zero radii.

Differentiating~\eqref{eq:chart} gives the area element
\begin{equation*}
                   \frac{\epsilon^n}{\sqrt{1-\epsilon^2|x|^2}}\,dx\,.
\end{equation*}
Divide both spherical inequalities by~$\epsilon^n$. The remaining weight tends uniformly to one on the fixed bounded ball. Dominated convergence gives both volume comparisons for final centers~$\lambda q_i$. Finally let~$\lambda\uparrow1$. All balls remain in a common bounded set and their indicators converge off the limiting boundaries. Dominated convergence gives~\eqref{eq:kp}.
\end{proof}

\end{document}